\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,longtable,enumitem}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[authoryear,round]{natbib}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}\newcommand{\Gm}{\mathbb G_m}
\newcommand{\one}{\mathbf 1}\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\diag}{\operatorname{diag}}\newcommand{\rank}{\operatorname{rank}}
\newcommand{\SL}{\operatorname{SL}}\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\pind}{\mathsf p}\newcommand{\sind}{\mathsf s}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\height}{\operatorname{ht}}
\newcommand{\length}{\ell}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{nosep}
\title{Mulmuley's polynomial positivity and saturation bounds fail for cubic plethysm via Kempf--Ness theory and Luna's slice theorem}
\hypersetup{pdftitle={Mulmuley's polynomial positivity and saturation bounds fail for cubic plethysm via Kempf--Ness theory and Luna's slice theorem},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic), efforts high and max}}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\thanks{No human has checked this paper.}\\Claude Opus 5.5 (Anthropic), efforts high and max}
\date{9 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that Mulmuley's polynomial positivity and saturation bounds
fail on the determinant rays of symmetric cubic plethysm.
For $n\ge44$, both strict constituent indices exceed
$\max\{2^{n/8},2^{n/4}/(32n)\}$; Kempf--Ness theory and Luna's
slice theorem reduce the proof to residues at a unique grading-fixed curve.
Explicit odd dilations are positive at every positive stretch and retain
indices $2^{\Omega(B/\log B)}$ in binary input length $B$.
For three equal rectangular Kronecker labels, we prove denominator
exponents at least $2^{n-1}$ and, for $n\ge10000$, an alternative
between exponential strict indices and positive constituent-coefficient
norms of order $2^{\Omega(n^4)}$.
At a fixed ordinary plethysm embedding of dimension $N>n$, strict-saturation
exceptions have exponentially decreasing density on exact binary-length
shells; a fixed torus factor obstructs the broader density assertion
for ordered product specifications.
We also prove Mulmuley's suggested positivity implication for positive
rational forms and polynomial index bounds from generator degrees for
full-dimensional Cohen--Macaulay modules with negative $a$-invariant;
the latter are uniform on all positively supported rays of a fixed
semisimple branching homomorphism.
\end{abstract}

\section{The hypotheses and the results}

Mulmuley's proposed polynomial positivity and saturation bounds fail
already for symmetric cubic plethysm with varying dimension. We prove
exponential lower bounds on its determinant ray, identify the
root-of-unity poles responsible for them, and separate this obstruction
from density at one fixed embedding. The geometric inputs are the
Kempf--Ness criterion and Luna's slice theorem.
The upper bounds in
Section~\ref{sec-pi-upper-bounds} specify presentation hypotheses under
which polynomial control is recovered.

All representations are over $\C$. Write $S_\lambda V$ for the
Schur module of a partition $\lambda$. For an ordinary plethysm,
\[
 a_{\lambda,\mu}^{\pi}
 =\dim\Hom_{\GL_n}(S_\pi\C^n,S_\lambda(S_\mu\C^n)).
\]
Stretching multiplies $\lambda$ and $\pi$ by an integer $k$ and
keeps the inner partition $\mu$ fixed. For the rays considered
below, the resulting multiplicity is a global quasipolynomial in
$k$. Its values and the values of its
individual constituent polynomials are different tests of positivity.

\begin{definition}[Strict constituent indices]\label{def-sd-indices}\label{def-pi-indices}
Let $f:\Z_{\ge0}\to\R$ be a global quasipolynomial, with
$f(k)=P_r(k)$ for $k\equiv r\pmod L$. Its positivity index
$\pind(f)$ is the least integer $p\ge0$ such that every
$P_r(X+p)$ has nonnegative coefficients. Its strict saturation
index $\sind(f)$ is the least integer $s\ge0$ such that each
nonzero $P_r(X+s)$ is positive at every positive integer $X$.
An index is infinite if no such integer exists.
\end{definition}

These are the constituent conventions of
\citet[Definitions 1.2.2 and 1.2.4, pp.~13--14]{Mulmuley}.
The argument $X+s$ need not lie in the residue class associated
with $P_r$. Refining $L$ repeats polynomials and does not change
either index. Coefficientwise nonnegativity implies
$\sind(f)\le\pind(f)$.

\begin{definition}[Positive rational form and modular index]
\label{def-sd-positive-form}
For a nonzero quasipolynomial of degree $d$, a positive rational form
of its series is
\[
 \frac{h_0+h_1t+\cdots+h_et^e}
      {\prod_i(1-t^{a_i})^{d_i}},
 \qquad h_0=1,\quad h_j\in\Z_{\ge0},\quad
 a_i,d_i\in\Z_{>0},\quad \sum_i d_i=d+1.
\]
Its modular index is $\max_i a_i$. We allow arbitrary numerator
degree $e$; this enlarges the class printed in GCT VI.
\end{definition}

Mulmuley's PH2 and SH(a) ask for polynomial bounds on the positivity
and strict saturation indices. PH3 asks for such a bound on the
modular index of a positive form, with a more specific version for
a minimal positive form
\citep[Hypotheses 1.6.5--1.6.7 and 3.3.2--3.3.4,
pp.~24--25 and 51]{Mulmuley}.
The relaxed Kronecker versions appear in Mulmuley's appendix to
\citet[pp.~18--20]{BOR}. Our modular lower bounds apply to every
expression $P(t)/\prod_i(1-t^{a_i})^{b_i}$, without a positivity
condition on $P$; they therefore apply to the minimal positive form
as well.

The polynomial index hypotheses and the density hypotheses have
different quantifiers. Exceptional rays can refute a uniform index
bound while having density zero for every fixed embedding.
An encoding that permits a fixed product factor can instead
replicate an exception throughout its population.

Write $g(\lambda,\mu,\pi)$ for a Kronecker coefficient and set
\[
 k_n(s)=g((s^n),(s^n),(s^n)),\qquad
 K_n(t)=\sum_{s\ge0}k_n(s)t^s.
\]
For $n\ge1$, set $\nu=\gcd(n,3)$ and
\[
 f_n(s)=\dim\Hom_{\GL_n}
 \left(\det^{3s/\nu},\Sym^{ns/\nu}(\Sym^3\C^n)\right),
 \qquad H_n(t)=\sum_{s\ge0}f_n(s)t^s.
\]
These are the two natural families whose geometry is analyzed below.

\begin{theorem}[The cubic determinant ray]\label{thm-sd-cubic}
Let $n\ge44$, put $\nu=\gcd(n,3)$, and define
\[
 f_n(k)=\dim\Hom_{\GL_n}\!\left(
 \det^{3k/\nu},\Sym^{nk/\nu}(\Sym^3\C^n)\right).
\]
Then
\[
 \sind(f_n),\,\pind(f_n)>
 \max\left\{2^{n/8},\frac{2^{n/4}}{32n}\right\}.
\]
\end{theorem}

The bounds are exponential in $n$, while the input parameters
are polynomial in $n$, and hence
refute PH2 and SH(a) for this ordinary cubic ray. Their thresholds
are sufficient, with no optimality claim. Proposition~\ref{prop-sd-mass-rate} also bounds the full competing
residue mass by $5\cdot2^{-n^3/48}$ for $n\ge10{,}000$;
this stronger estimate is used in the tensor coefficient alternative.

Large strict indices also occur when every positive stretch is
nonzero. Theorem~\ref{thm-sd-positive-every-degree} constructs a
cubic with a nonvanishing invariant in every admissible degree
$d\ge(10n)^{200}$ for $n\ge33$.
Corollary~\ref{cor-sd-positive-input-large-indices} combines this
with an explicit odd sample, giving positive actual values at all
positive stretches and strict indices at least
$2^{\Omega(N/\log N)}$ in binary input length $N$.
For every fixed $0<c<1/4$, Theorem~\ref{thm-sd-cubic} also
gives both indices greater than $2^{cn}$ for all sufficiently large $n$,
since $2^{(1/4-c)n}/(32n)$ tends to infinity.

\begin{theorem}[Modular indices of the two families]
\label{thm-sd-modular-families}
For every $n\ge2$, there is an integer $r\ge0$ such that $K_n$
has a pole at every primitive root of unity of order $2^{n-1}3^r$.
For every $n\ge2$, $H_n$ has a simple pole at every primitive
$2^{n-1}$-th root and no other pole whose order has two-part at least
$2^{n-1}$. Every rational expression for either series with denominator
$\prod_i(1-t^{a_i})^{b_i}$ consequently has $\max_i a_i\ge2^{n-1}$.
The input rank for $k_n$ is $n^2+5n$; the plethysm parameter for $f_n$
is $\binom{n+2}{3}^{\!2}+n+1$. Thus PH3 fails on both families.
\end{theorem}

The complete proofs are Theorem~\ref{thm-sd-equal-rectangle-poles}
and Theorem~\ref{thm-sd-cubic-poles}, with the classical rank-two
and rank-three series in \eqref{eq-sd-small-classical-series}.
The argument allows a power of three in the Kronecker pole order;
it does not determine that power.

These lower bounds coexist with small indices in other rectangular
families. For $r\ge2$ and $d\ge A\ge1$, put
$\Lambda=(rd-A,A)$ and $R=(d^r)$. The ray $g(s\Lambda,sR,sR)$
has a positive numerator of
degree $O(r^2)$ and a polynomial bit-cost coefficient algorithm
(Section~\ref{sec-sd-two-row-rectangular}). Its least period can
still be exponential in $r$. The distinction is between the least
common period and the maximum exponent needed in a positive form.
For three equal rectangles, exponential strict-index bounds remain an
open question. Theorem~\ref{thm-sd-tensor-coefficient-alternative}
and Corollary~\ref{cor-sd-tensor-direct-norm} give explicit
alternatives between exponential indices and large positive
coefficient norms, with the two norms distinguished.

For a nonnegative integer $x$, let $\length(x)$ be its binary length,
with $\length(0)=0$ and $\length(x)=1+\lfloor\log_2x\rfloor$
for $x>0$. For a partition, $\length(\lambda)$ is the sum of the
lengths of its parts, including the convention for zero padding.

\begin{theorem}[Density for a fixed ordinary plethysm]
\label{thm-sd-fixed-density}
Fix $n\ge2$ and a polynomial highest weight $\mu$ of $\GL_n$.
Put $N=\dim S_\mu\C^n$, and suppose $N>n$.
For every sufficiently large integer $L$, there is an input
$(\lambda,\mu,\pi)$ satisfying
\[
 \height(\lambda)\le N,\quad \height(\pi)\le n,\quad
 a_{\lambda,\mu}^{\pi}>0,\quad
 \length(\lambda)+\length(\mu)+\length(\pi)=L.
\]
Among these inputs, the fraction for which
$\sind(k\mapsto a_{k\lambda,\mu}^{k\pi})>0$ is
\[
 O_{n,\mu}\!\left(L^{N+n-1}2^{-\eta_{n,\mu}L}\right).
\]
One may take
\[
 \eta_{n,\mu}=\frac1{N(N-1)(N+n)(N+n-1)}.
\]
\end{theorem}

The fixed embedding and the exact binary shell are essential to
the scope. All constants, chamber periods and the onset may depend
on $n$ and $\mu$. The theorem does not give a uniform estimate
when the inner representation varies. Its geometric inputs are
Meinrenken--Sjamaar's singular quantization theorem, in the explicit
branching formulation of Baldoni--Vergne, and Ressayre's criterion
for the interior of a branching cone. The new step converts the
algebraic exceptional set into a count on every exact length shell.

\begin{theorem}[The product specification obstruction]
\label{thm-sd-product-density}
Let $J$ be the polynomial torus specification
$\rho_0:(\C^*)^2\to\GL_4$ given by
$\rho_0(u,v)=\operatorname{diag}(uv,u,1,v^4)$, with outer
weight $(4)$ and target character $u^2v^5$.
Consider a class of subgroup-restriction specifications that contains
$J$, has finitely many specifications of bounded cost, and is closed
under adjoining $J$ as an ordered final direct-product factor.
Assume the cost of adjoining $J$ is at most a constant, and that the
number of specifications of cost at most $L$
is at most $\exp(O(L\log(L+2)))$.
The connected factors are reductive; a disconnected target has the
form $H_0\times F$, where $H_0$ is connected reductive and $F$ is
finite, with the symmetric-power convention below. Assume that
the stretching functions with positive initial multiplicity are
global quasipolynomials.
Let $A(L)$ count specifications of cost at most $L$ with positive
initial multiplicity, and $E(L)$ count those among them with nonzero strict
saturation index. For the standard Cartan stretching, including the
symmetric-power stretching of a finite-dimensional target module,
there is a constant $C$ such that
\[
 E(L+C)\ge A(L).
\]
Consequently $E(L)/A(L)$ is not eventually at most $L^{-c}$ for
every fixed $c>0$.
\end{theorem}

This applies to the product specification convention of GCT VI,
Sections~3.4.1--3.4.2, and refutes the broad density assertion in
Hypothesis~3.3.2(b) under that finite additive coding. It is not a
construction from one ordinary plethysm triple to another, and
therefore does not refute the narrower ordinary plethysm density
clause, Hypothesis~1.6.5(b). Both density statements condition on
positive initial multiplicity; dropping that condition changes
the question.

\subsection{Earlier results and the remaining scope}

Briand, Orellana and Rosas disproved the original strict saturation
and coefficient-positivity conjectures for Kronecker coefficients;
their examples have positivity index at most one
\citep[Theorem 2.4 and Sections 2.4--2.5, pp.~7--8]{BOR}.
Mulmuley's appendix replaced those assertions by the polynomial index
bounds considered here. The present equal-rectangle result disproves
the relaxed modular-index hypothesis; the determinant-ray result also
disproves the relaxed positivity and saturation bounds.

Ikenmeyer, Mulmuley and Walter proved NP-hardness of Kronecker
positivity and constructed many vanishing coefficients inside the
Kronecker cone
\citep[Theorems 1.3 and 1.7, pp.~7 and 11]{IMW}.
Fischer and Ikenmeyer proved the corresponding positivity and counting
hardness for plethysm with any fixed inner degree at least three
\citep[Theorems 3.1--3.2 of the preprint]{FI}.
These concern exact computational problems. Ikenmeyer and Panova's
rectangular stretching-factor and semigroup-saturation results concern
nonzero multiplicities rather than all constituent values
\citep[Sections 5(c)--5(d), p.~14]{IP}.
Kahle and Micha\l{}ek's obstruction to polytope counting concerns
the separate positive-formula hypothesis
\citep[Theorem~5 and Remark~6, pp.~3--4 of the preprint]{KM}.

Derksen and Makam proved exponential lower bounds for null-cone and
generator degrees for four copies of cubic forms and nine copies of the
three-tensor representation \citep[Theorems~1.6--1.7, pp.~3--4;
proofs in Sections~7--8]{DerksenMakam}. Their Grosshans restriction
argument transfers torus degree obstructions to those direct sums.
The single-copy fixed loci and residue estimates below produce poles
for both families and strict constituent-index bounds for the cubic
determinant family; degree lower bounds alone do not supply them.

In mixed human/AI work posted by Verity Nwabuisi, with mathematical
arguments primarily produced using OpenAI's GPT-6.2 at high reasoning
effort, the realization theorem, for every integer $r\ge1$,
gives Kronecker and rectangular cubic-plethysm rays with Hilbert series
\[
 \frac1{(1-z^{2^r})(1-z^{2^r+1})},
 \qquad \sind=\pind=2^{2r}-2^r-1,
\]
with polynomially controlled partition sizes
\citep[Corollary 8.4]{Nwabuisi}. Theorem~8.7 of the same paper also
realizes weighted polynomial rings with one full staircase label
and two strict labels. The construction following Corollary~8.4
also realizes the weights $1,2^r,2^r+1$ for $r\ge3$: every stretched coefficient
is positive, whereas both strict indices are at least
$2^{r-1}\sqrt{2^r+2}-2^r-2$
\citep[p.~31, paragraph following Corollary~8.4]{Nwabuisi}.
Thus positivity at every stretch together with large strict indices
is already known for these general rays; our positive-coefficient
result concerns the specific symmetric cubic determinant family.
These realizations give counterexamples to the general Kronecker index
hypotheses. The ordinary symmetric cubic determinant ray in
Theorem~\ref{thm-sd-cubic} and the exact density populations above
are more specific questions. A large root-of-unity pole for the
three-equal-rectangle family alone does not determine its strict
positivity or saturation index.

\paragraph{The main idea.}
The Kempf--Ness criterion gives a closed orbit for a chain cubic, and
Luna's slice theorem identifies its quotient tangent space.
A support classification shows that the largest dyadic grading subgroup
fixes exactly one nonzero grading orbit. A Koszul Euler characteristic
therefore gives simple poles and explicit residues. An energy estimate
separates one conjugate pair from all other primitive poles.
Shifting a constituent by half the pole period isolates the resulting
wave; its size exceeds the ambient representation dimension and forces
a negative value of another constituent. The cubic rate for the remaining
mass also controls the hook trace used in the tensor alternative.
The positive-stretch construction and the exact-shell density argument
use, respectively, a quantitative compact-group average and polynomial
sublevel estimates on the branching cone.

\section{Hilbert series and fixed points of the grading}\label{sec-sd-grading-fixed-points}

The link between a grading action and a Hilbert-series pole is an Euler characteristic of a Koszul complex. We first prove the local-to-global statement and the modular transfer that will carry it to tensor invariants.

Throughout, $R=\bigoplus_{d\ge0}R_d$ is a finitely generated positively graded
$\C$-algebra with $R_0=\C$, and $\Hilb_R(t)=\sum_d\dim R_d\,t^d$. It is a
rational function whose poles are roots of unity. For a root of unity $\eta$,
the grading element $\eta$ acts on $R_d$ by $\eta^d$; we write $X=\Spec R$ and
$X^\eta$ for the scheme-theoretic fixed locus. If $\eta$ has order $q$, then
$X^\eta=\Spec R/I_q$ with
\begin{equation}\label{eq-sd-pole-fixedideal}
 I_q=(R_d:\ q\nmid d),
\end{equation}
since a homogeneous element of degree $d$ is changed by the factor $\eta^d$.

\begin{lemma}\label{lem-sd-isolated-fixed-point}
If $X^\eta$ is supported at the graded origin, then $\Hilb_R(t)$ is regular at
every primitive root of unity of the order $q$ of $\eta$.
\end{lemma}

\begin{proof}
Choose homogeneous generators $a_1,\dots,a_l$ of $I_q$ with degrees $e_i$ not
divisible by $q$. As the support is the origin, $R/I_q$ is finite-dimensional.
The homology modules $N_j$ of the graded Koszul complex $K_R(a_1,\dots,a_l)$
are finitely generated over $R$ and annihilated by $I_q$, because
multiplication by each $a_i$ is null-homotopic on the Koszul complex; hence
they are finite-dimensional. The graded Euler characteristic gives
\[
 \Hilb_R(t)\prod_{i=1}^l(1-t^{e_i})=\sum_j(-1)^j\Hilb_{N_j}(t),
\]
whose right side is a polynomial. No factor $1-t^{e_i}$ vanishes at a
primitive $q$-th root of unity.
\end{proof}

\begin{proposition}\label{prop-sd-fixed-component-pole}
Let $R$ be a domain, $M\ge2$, $\zeta$ a primitive $M$-th root of unity. Suppose
$X^\zeta$ has a unique irreducible component $Y$ of maximal dimension
$\delta\ge1$, and $X$ is smooth at the generic point of $Y$. Give $Y$ its
reduced structure; its coordinate ring is concentrated in degrees divisible
by $M$; put $h_Y(z)=\sum_k\dim\C[Y]_{Mk}z^k$ and
$e_Y=\lim_{z\to1}(1-z)^\delta h_Y(z)>0$. Then the conormal space of $Y$ in $X$
at its generic point has no eigenvalue one under $\zeta$, and if
$\nu_1,\dots,\nu_c$ ($c=\dim X-\delta$) are its eigenvalues,
\begin{equation}\label{eq-sd-pole-residue}
 \lim_{t\to\zeta}(1-t^M)^\delta\Hilb_R(t)=\frac{e_Y}{\prod_{j=1}^c(1-\nu_j)}\ne0 .
\end{equation}
In particular $\Hilb_R$ has a pole of order exactly $\delta$ at $\zeta$, and
every expression $\Hilb_R(t)=P(t)/\prod_i(1-t^{a_i})^{b_i}$ with $P\in\C[t]$
has some $a_i$ divisible by $M$.
\end{proposition}

The proof separates the component's positive multiplicity from the normal
characters. A graded Koszul Euler characteristic isolates the leading
contribution of the unique largest fixed component; at its generic point,
the regular-embedding calculation cancels precisely the redundant
generators of the fixed-point ideal.

\begin{proof}
Choose homogeneous algebra generators of $R$ and list those of degree not
divisible by $M$ as $f_1,\dots,f_l$, $\deg f_i=w_i$. Their ideal $I$ is the
fixed-locus ideal: $f_i$ is a nonzero multiple of $\zeta\cdot f_i-f_i$, and
modulo the $f_i$ every remaining generator is fixed. Thus $X^\zeta=\Spec R/I$
and $(R/I)_d=0$ when $M\nmid d$. The ideal is homogeneous, so every component
of the fixed locus is stable under the connected grading torus, hence graded;
the coordinate ring of $Y$ lives in degrees divisible by $M$.

Let $K_\bullet$ be the graded Koszul complex on $f_1,\dots,f_l$, its $i$-th
exterior generator of degree $w_i$ and $\zeta$-character $\zeta^{w_i}$, and
$N_j$ its homology. As before, each $N_j$ is a finite graded $R/I$-module, and
\begin{equation}\label{eq-sd-pole-euler}
 \Hilb_R(t)\prod_{i=1}^l(1-t^{w_i})=\sum_{j=0}^l(-1)^j\Hilb_{N_j}(t).
\end{equation}
All factors $1-t^{w_i}$ are nonzero at $\zeta$.

Every finite graded $R/I$-module $N$ splits into its degree classes modulo
$M$; each class, regraded so that degree $M$ becomes degree one, has support
of dimension at most $\delta$, so $\Hilb_N$ has a pole of order at most
$\delta$ at $\zeta$. If the localization $N_\eta$ at the generic point $\eta$
of $Y$ is a $\C(Y)$-vector space, then
\begin{equation}\label{eq-sd-pole-leading}
 \lim_{t\to\zeta}(1-t^M)^\delta\Hilb_N(t)=e_Y\Tr(\zeta\mid N_\eta).
\end{equation}
Indeed, take a graded prime filtration of each degree class of $N$. Factors
supported in dimension less than $\delta$ contribute zero to the limit. Since
$Y$ is the unique component of dimension $\delta$, the remaining factors are
shifted copies of $\C[Y]$; one generated in degree $a$ contributes
$t^ah_Y(t^M)$, with leading coefficient $\zeta^ae_Y$. After localization
these factors give a filtration of $N_\eta$ by lines of character $\zeta^a$,
which gives the trace. That $e_Y>0$ is the positivity of the leading Hilbert
coefficient of the positively graded domain $\C[Y]$ regraded by $M$.

At a smooth closed point of $X$ on $Y$, diagonalize the finite-order action of
$\zeta$ on the cotangent space and lift eigenvectors to the maximal ideal by
the averaging projectors. They are formal coordinates, the completed local
ring is the power series ring in them with diagonal action, and the fixed
scheme is cut out by the coordinates with eigenvalue different from one. So
the fixed scheme is smooth and regularly embedded there, and its conormal
representation has no eigenvalue one. This applies at the generic point of
$Y$.

Put $K=\C(Y)$. In the regular local ring $R_\eta$, the ideal $I_\eta$ is the
maximal ideal, generated by a regular sequence of length $c$. There is an
exact sequence of $K$-representations of $\langle\zeta\rangle$
\[
 0\to L\to E=\bigoplus_{i=1}^lKe_i\to V=I_\eta/I_\eta^2\to0,\qquad
 e_i\mapsto f_i\bmod I_\eta^2 ,
\]
where $E$ has the characters $\zeta^{w_i}\ne1$ and $V$ the characters
$\nu_1,\dots,\nu_c\ne1$. Choosing among the $f_i$ a minimal generating set of
$I_\eta$, which is a regular sequence, and subtracting combinations of it from
the other generators changes the Koszul complex into the Koszul complex of a
regular sequence tensored with the Koszul complex on $l-c$ zeros; hence
$(N_j)_\eta\cong\bigwedge^j_KL$, naturally and therefore equivariantly. These
modules are vector spaces, so \eqref{eq-sd-pole-leading} applies, and
$\sum_j(-1)^j\Tr(\zeta\mid(N_j)_\eta)=\det(1-\zeta\mid L)$. Multiplying
\eqref{eq-sd-pole-euler} by $(1-t^M)^\delta$ and letting $t\to\zeta$,
\[
 \lim_{t\to\zeta}(1-t^M)^\delta\Hilb_R(t)
 =e_Y\frac{\det(1-\zeta\mid L)}{\prod_i(1-\zeta^{w_i})}
 =\frac{e_Y}{\det(1-\zeta\mid V)} ,
\]
which is \eqref{eq-sd-pole-residue}. The pole order is at most $\delta$ by the module
argument and exactly $\delta$ since the limit is not zero. Finally, if no
$a_i$ were divisible by $M$, the expression $P/\prod_i(1-t^{a_i})^{b_i}$
would be regular at $\zeta$.
\end{proof}

The Koszul lemmas used (change of generators, null-homotopy, vanishing of
higher Koszul homology for a regular sequence) are
\cite[Tags 0625, 0663 and 062F]{Stacks}. Nonreduced structure of $X^\zeta$ at the
origin does no harm: its contributions are finite-dimensional.

\begin{lemma}\label{lem-sd-grading-orbit-closure}
Let $p\in X$ be a closed point other than the origin, and suppose that its
stabilizer in the grading group $\Gm$ is exactly $\mu_M$. Let $Y$ be the
closure of its $\Gm$-orbit, with reduced structure. Then $\C[Y]$ is
concentrated in degrees divisible by $M$, the set $\{k:\C[Y]_{Mk}\ne0\}$ is a
numerical semigroup (cofinite in $\Z_{\ge0}$), each nonzero
$\C[Y]_{Mk}$ is a line, and $e_Y=1$ with $\delta=1$.
\end{lemma}

\begin{proof}
Restriction to the orbit is the homomorphism $R\to\C[u]$, $f\mapsto f(p)u^d$
for $f\in R_d$; its image is $\C[Y]$, spanned by the $u^d$ with $d\in S=\{d:
f(p)\ne0\text{ for some }f\in R_d\}$, a semigroup since products of functions
nonzero at $p$ are nonzero at $p$. An element $\lambda\in\Gm$ fixes $p$ if and
only if $f(\lambda\cdot p)=\lambda^df(p)=f(p)$ for all homogeneous $f$, since
homogeneous functions separate the points of $X$; that is, if and only if
$\lambda^d=1$ for all $d\in S$. So the stabilizer is $\mu_{\gcd S}$, and
$\gcd S=M$. A subsemigroup of $M\Z_{\ge0}$ whose elements have greatest
common divisor $M$ contains all sufficiently large multiples of $M$. Hence
$h_Y(z)=1/(1-z)-P(z)$ for a polynomial $P$, and $e_Y=1$.
\end{proof}

\begin{lemma}\label{lem-sd-two-primary-lift}
Let $\GL_n$ act linearly on a vector space $U$, let $R=\C[U]^{\SL_n}$ be graded
so that $R_0=\C$, and let $\gamma$ be an odd integer such that every
$B\in \GL_n$ acts on $X=\Spec R$ as the grading element $(\det B)^\gamma$. Let
$p\in X$ be a closed point other than the origin, fixed by a grading element
$\eta$ of order $2^a$, and let $y\in U$ lie in the closed $\SL_n$-orbit over
$p$. Then there is a diagonalizable $A\in \GL_n$ of finite two-power order with
$A\cdot y=y$ and $\ord(\det A)=2^a$.
\end{lemma}

We first lift a fixed quotient point to a stabilizer of its unique closed
orbit. Taking the semisimple part preserves that stabilizer and its
determinant; projection of its eigenvalue group onto two-primary torsion
then preserves every weight relation that fixes the chosen vector.

\begin{proof}
As $\gamma$ is odd, there is $\theta$ of order $2^a$ with $\theta^\gamma=\eta$.
Choose $B\in \GL_n$ with $\det B=\theta$. Then $B\cdot y$ lies in a closed orbit
over $\eta\cdot p=p$, and each fibre of the quotient map contains a unique
closed orbit \cite[Section I.1, p.~84]{Luna}; so $B\cdot y=S\cdot y$ with
$S\in \SL_n$, and $C=S^{-1}B$ fixes $y$ with $\det C=\theta$. The semisimple
part $C_s$ of $C$ also fixes $y$ (an eigenvector of $C_s$ for an eigenvalue
$\ne1$ cannot be fixed by $C=C_sC_u$, whose unipotent part preserves the
eigenspaces of $C_s$) and has the same determinant. Diagonalize $C_s$ and let
$\Gamma\subset\C^*$ be the group generated by its eigenvalues, a finitely
generated abelian group, the product of its finite cyclic torsion subgroup and
a free group. The projection of $\Gamma$ onto the two-primary part of its
torsion subgroup, trivial on the free factor, is a homomorphism
$\Gamma\to\C^*$; applied to every eigenvalue it preserves every multiplicative
relation among them, in particular the relations expressing $C_s\cdot y=y$
weight by weight, and it fixes $\theta$. The resulting diagonal matrix $A$
fixes $y$, has finite two-power order, and $\det A=\theta$.
\end{proof}

\begin{lemma}\label{lem-sd-cyclotomic-reduction}
Let $p$ be a prime and $d=p^re$ with $p\nmid e$. In $\F_p[t]$,
$\overline{\Phi_d}=\overline{\Phi_e}$ if $r=0$ and
$\overline{\Phi_d}=\overline{\Phi_e}^{\,p^{r-1}(p-1)}$ if $r\ge1$. The roots of
$\overline{\Phi_e}$ in $\overline\F_p$ are the elements of multiplicative order
$e$, each simple.
\end{lemma}

\begin{proof}
For $r\ge1$, $\Phi_{ep^r}(t)\Phi_e(t^{p^{r-1}})=\Phi_e(t^{p^r})$ in $\Z[t]$
(group the roots on the right by the $p$-part of their order). Modulo $p$,
$t\mapsto t^{p^j}$ becomes the $p^j$-th power; cancel
$\overline{\Phi_e}^{\,p^{r-1}}$. The factorization $t^e-1=\prod_{b\mid e}
\Phi_b(t)$ persists modulo $p$, $t^e-1$ is separable there, and induction on
$e$ assigns to $\overline{\Phi_e}$ exactly the roots of order $e$.
\end{proof}

\begin{theorem}\label{thm-sd-modular-pole-transfer}
Let $F,G\in\Q(t)\cap\Z[[t]]$ have all their poles at roots of unity, let $p$ be
a prime, $p\nmid M$, and suppose $F\equiv G\pmod{p\Z[[t]]}$. Suppose $G$ has a
pole of order $\delta\ge1$ at a primitive $M$-th root of unity $\zeta$, no pole
at any primitive $Mp^r$-th root of unity for $r\ge1$, and that
$C=\lim_{t\to\zeta}(1-t^M)^\delta G(t)$ is a unit in $\Z[\zeta]_{\mathfrak p}$
for some prime $\mathfrak p$ over $p$. Then $F$ has a pole at a primitive
$Mp^r$-th root of unity for some $r\ge0$, hence at all of them; and every
expression $F(t)=P(t)/\prod_i(1-t^{a_i})^{b_i}$ with $P\in\Q[t]$ and $a_i,b_i>0$
has some $a_i$ divisible by $Mp^r$, in particular $a_i\ge M$.
\end{theorem}

Reduction modulo the chosen prime detects the pole after all cyclotomic
factors with the same prime-free order have coalesced. The unit hypothesis
prevents cancellation in the reduced numerator, while the exclusion of
the other lifted poles controls the reduced denominator.

\begin{proof}
A reduced expression of $F$ has a denominator that is, up to sign, a product
of cyclotomic polynomials; normalize its constant term to $1$. The numerator is
then integral, being the product of the integral series $F$ with an integral
polynomial. So $F=N_F/D_F$ and $G=N_G/D_G$ with $N_\bullet,D_\bullet\in\Z[t]$,
$D_\bullet(0)=1$, coprime over $\Q$, the $D_\bullet$ signed products of
cyclotomic polynomials. Write $D_G=\varepsilon\Phi_M^\delta D_0$. By
Lemma~\ref{lem-sd-cyclotomic-reduction} and the hypothesis on poles of order $Mp^r$, the
reduction $\overline{D_0}$ does not vanish at $\alpha=\zeta\bmod\mathfrak p$,
which has exact order $M$. With $U_M=(1-t^M)/\Phi_M$, separability of
$t^M-1$ modulo $p$ gives $\overline{U_M}(\alpha)\ne0$. So $D_0(\zeta)$ and
$U_M(\zeta)$ are $\mathfrak p$-units, and
$C=U_M(\zeta)^\delta N_G(\zeta)/(\varepsilon D_0(\zeta))$ forces
$N_G(\zeta)$ to be a unit: $\overline{N_G}(\alpha)\ne0$ while
$\overline{D_G}$ vanishes at $\alpha$. So $\overline G\in\F_p(t)$ has a pole
at $\alpha$. Reduction of both fractions is defined in $\F_p(t)$ and in
$\F_p[[t]]$, and the map from such fractions to series is injective; the
congruence gives $\overline F=\overline G$ in $\F_p(t)$, so
$\overline{D_F}(\alpha)=0$. Some cyclotomic factor $\Phi_d$ of $D_F$ has
$\overline{\Phi_d}(\alpha)=0$, and by Lemma~\ref{lem-sd-cyclotomic-reduction} the prime-to-$p$
part of $d$ is $M$: $d=Mp^r$. As $N_F,D_F$ are coprime over $\Q$, $F$ has a
pole at a primitive $d$-th root of unity, and by rationality over $\Q$ at all
of them. A denominator $\prod_i(1-t^{a_i})^{b_i}$ must vanish there, so
$d\mid a_i$ for some $i$.
\end{proof}

\begin{remark}\label{rem-sd-modular-transfer-limits}
The hypothesis on the poles of order $Mp^r$ cannot be dropped: $G(t)=1+pt^{pM}/
(1-t^{pM})$ has integral nonnegative coefficients and $\lim_{t\to\zeta}
(1-t^M)G(t)=1$, but $\overline G=1$. Nor can the conclusion be improved to
$r=0$: for $p=3$, $M=2^a\ge4$ and $z=t^{M/2}$, the series
$F=(1+z)/(1-z+z^2)+2t/(1-t)^2$ and $G=1/(1+z)+2t/(1-t)^2$ have nonnegative
integral coefficients, $F-G=3z/(1+z^3)$, the residue of $G$ at the primitive
$M$-th roots is $2$, a $3$-adic unit, but $F$ has its poles there only at order
$3M$, since $1-z+z^2=\Phi_{3M}(t)$.
\end{remark}

\section{Cubic supports fixed by a two-power diagonal matrix}\label{sec-sd-cubic-support}

The fixed-locus arguments require a bound on the determinant of a diagonal symmetry. The equality case will identify the only orbit that can contribute at the largest two-power order.

Let $F\in\C[x_1,\dots,x_n]$ be a cubic form and $B$ the integer matrix whose
columns are the exponent vectors of its monomials with nonzero coefficient
(its \emph{support}). We say $F$ satisfies the \emph{span condition} if
$\one=(1,\dots,1)^t$ lies in the rational column span of $B$.

\begin{lemma}\label{lem-sd-cubic-span}
Every cubic form at which some $\SL_n$-invariant of positive degree does not
vanish satisfies the span condition, in every coordinate basis.
\end{lemma}

\begin{proof}
Some coefficient monomial of the invariant is nonzero at $F$ and so involves
only coefficients of supported monomials. Invariance under the diagonal torus
of $\SL_n$ makes the sum of the corresponding exponent vectors, counted with
multiplicity, a vector with all coordinates equal, and positive since the
degree is positive.
\end{proof}

If a diagonal matrix $A$ with eigenvalues $\alpha_1,\dots,\alpha_n$ of finite
two-power order fixes $F$, the character $\psi:\Z^n\to\C^*$,
$u\mapsto\prod_i\alpha_i^{u_i}$, kills the lattice generated by the support,
and $\psi(\one)=\det A$. If $K$ is a set of support columns forming a basis of
the rational support span, the equation $Kz=\one$ has a unique rational
solution; by Cramer's rule applied to a nonzero maximal minor $K_I$, the least
$d\ge1$ with $dz$ integral divides $\det K_I$, and $d\one=K(dz)$ is in the
support lattice. Hence
\begin{equation}\label{eq-sd-pole-cramer}
 \ord(\det A)\le2^{v_2(\det K_I)} .
\end{equation}

\paragraph{The support graph.}
A monomial $x_i^2x_j$ ($i\ne j$) gives an edge between $i$ and $j$ with
coefficient two at $i$ and one at $j$; a cube $x_i^3$ gives a loop with
coefficient three; all $n$ vertices are included. Every other monomial is of
the form $x_ix_jx_k$ with three distinct indices (a \emph{triple}). For a
spanning tree of a connected component with $v$ vertices, the $v\times(v-1)$
matrix $T$ of its columns has rank $v-1$ (remove a leaf: its row has a single
nonzero entry, one or two). So a graph component has rank $v$ or $v-1$ (an
isolated vertex has rank one if its cube occurs, zero otherwise). Deleting a
row $r$ of $T$ and removing leaves other than $r$ one at a time shows
\begin{equation}\label{eq-sd-pole-treeminor}
 \det T^{(r)}=\pm2^{e_r},\qquad 0\le e_r\le v-1 .
\end{equation}
The signed cofactor vector $u$ of $T$ spans the kernel of $T^t$; along an edge
with coefficients two and one it satisfies $2u_i+u_j=0$, so adjacent entries
differ in absolute value by a factor two and have opposite signs:
\begin{equation}\label{eq-sd-pole-cofactor}
 u=\varepsilon2^{e}\bigl((-2)^{h_v}\bigr)_v,\qquad
 \varepsilon=\pm1,\quad e\ge0,\quad h_v\ge0,\quad\min_vh_v=0 .
\end{equation}

\begin{proposition}\label{prop-sd-graph-support}
Suppose the support of $F$ consists of cubes and monomials $x_i^2x_j$ only, and
$F$ satisfies the span condition. If a diagonal matrix $A$ of finite two-power
order fixes $F$, then $\ord(\det A)\le2^{n-1}$. If equality holds, then after
a permutation of the variables the support is exactly
\begin{equation}\label{eq-sd-pole-chainsupport}
 x_1^2x_2,\ x_2^2x_3,\ \dots,\ x_{n-1}^2x_n,\ x_n^3,
\end{equation}
the eigenvalues of $A$ are $\xi,\xi^{-2},\xi^4,\dots,\xi^{(-2)^{n-1}}=1$ with
$\xi$ of order $2^{n-1}$, and a diagonal substitution turns $F$ into the chain
cubic $F_n=x_1^2x_2+\dots+x_{n-1}^2x_n+x_n^3$.
\end{proposition}

On each connected support component we compare a spanning tree with a
possible extra edge. Tree cofactors and the determinant of a unicyclic
subgraph bound the two-primary denominator. Equality forces all possible
depth into one directed chain, which also determines every fixed cubic
monomial.

\begin{proof}
The support lattice, the span condition and $\psi$ split over the connected
components of the support graph, and $\det A$ is the product of the values of
$\psi$ on the all-ones vectors $\one_v$ of the components. Each value has
two-power order; we show it is at most $2^{v-1}$ for a component with $v$
vertices, and at most $2^{v-2}$ if $v\ge2$ and the component is rank-deficient.
An isolated vertex must carry a cube (span condition), and $3e_i$ in the
lattice makes $\psi(e_i)$ trivial.

\emph{Rank $v-1$.} The span of the component is that of a spanning tree $T$,
and $Tc=\one_v$ has a unique rational solution. By Cramer's rule for every
$T^{(r)}$, the denominator $q$ of $c$ divides every $2^{e_r}$, and
$q\one_v=T(qc)$ lies in the lattice. By \eqref{eq-sd-pole-cofactor} adjacent $e_r$
differ by one; all are at most $v-1$, so their minimum is at most $v-2$, and
$q\le2^{v-2}$.

\emph{Rank $v$.} One further column extends $T$ to a nonsingular square
matrix $C$, whose graph is connected and unicyclic (the cycle may be a loop or
a double edge). The order of $\psi(\one_v)$ divides $|\det C|$, so it is at
most $2^{v_2(\det C)}$. Expanding along leaf rows contributes a factor one or
two for each of the $v-l$ tree edges off the cycle of length $l$. A loop
contributes the odd factor three, so $v_2(\det C)\le v-1$. A cycle of length
$l\ge2$ has determinant $\pm(2^a+(-1)^{l-1}2^{l-a})$ for some $0\le a\le l$;
it is nonzero, so $a\ne l-a$ when $l$ is even, and its valuation is
$\min(a,l-a)\le\lfloor(l-1)/2\rfloor$. Then $v_2(\det C)\le v-l+
\lfloor(l-1)/2\rfloor\le v-2$.

The product of two-power orders has order at most the largest one, and every
component has at most $n$ vertices; this gives $\ord(\det A)\le2^{n-1}$. In the
case of equality, some component has $n$ vertices, so the graph is connected,
of full rank, and the chosen unicyclic basis has a loop, at a vertex we call
the root; and every leaf-expansion factor is two. Rooting the tree at the
loop, each tree edge has coefficient two at its child and one at its parent,
and the eigenvalue relations are $\alpha_{\rm root}^3=1$ and
$\alpha_{\rm parent}=\alpha_{\rm child}^{-2}$. As the eigenvalues have two-power
order, $\alpha_{\rm root}=1$, and a vertex at depth $d$ has eigenvalue of order
at most $2^d$; if the depth of the tree is $h$, then $\det A$ has order at most
$2^h$. So $h\ge n-1$, and the tree is a path rooted at one end. The deepest
eigenvalue $\xi$ has order $2^{n-1}$, and the eigenvalues along the path are
$\xi,\xi^{-2},\dots,\xi^{(-2)^{n-1}}=1$. In particular $A$ has order $2^{n-1}$.

These eigenvalues fix no other cubic monomial. Indeed, the exponents
$(-2)^i\bmod2^{n-1}$, $0\le i\le n-2$, have distinct two-adic valuations and
the last exponent is $0$. In a sum of three of them that vanishes modulo
$2^{n-1}$, the least valuation among the nonzero ones cannot occur exactly
once, nor three times (three equal nonzero terms have the valuation of one of
them, since three is odd); so it occurs twice, at one index $i$, and the third
term is $-2(-2)^i$, the next chain exponent, or zero if $i=n-2$. Three zero
terms give $x_n^3$. So the monomials fixed by $A$ are exactly
\eqref{eq-sd-pole-chainsupport}, and they all occur, being the columns of the basis.
Rescale $x_n$ by a cube root and then each $x_i$, $i=n-1,\dots,1$, by a square
root to make all coefficients one.
\end{proof}

\begin{theorem}\label{thm-sd-cubic-support}
Let $F$ be a cubic form in $n\ge2$ variables satisfying the span condition, and
let a diagonal matrix $A$ of finite two-power order fix $F$. Then
$\ord(\det A)\le2^{n-1}$. If equality holds, then after a permutation of the
variables the support of $F$ is exactly \eqref{eq-sd-pole-chainsupport}, $A$ has order
$2^{n-1}$, and a diagonal substitution turns $F$ into $F_n$. The bound is
attained by $F_n$.
\end{theorem}

The graph monomials provide the initial component decomposition.
Projecting each remaining three-variable monomial against the tree
cofactors reduces the missing ranks to a smaller determinant. Its
Euclidean column bound, together with the divisibility by three in the
full-rank case, makes every nongraph completion strictly smaller than the
extremal two-primary order.

\begin{proof}
Let $G$ be the matrix of the graph columns (cubes and $x_i^2x_j$). By the
spanning-tree argument, if the graph has $f$ components of full rank and $c$
rank-deficient components, with $v_i$ vertices, then $\rank G=n-c$. In each
full component choose a square basis $C_i$ (a spanning tree and one more graph
column); the proof of Proposition~\ref{prop-sd-graph-support} gives
\begin{equation}\label{eq-sd-pole-fullcomp}
 v_2(\det C_i)\le v_i-1 .
\end{equation}
In each deficient component choose a spanning tree $T_i$; its signed cofactor
vector is $2^{e_i}u_i$ with $(u_i)_v=\varepsilon_i(-2)^{h_{iv}}$ as in
\eqref{eq-sd-pole-cofactor} (for an isolated vertex without cube, $e_i=h_{iv}=0$).
Put $b_i=v_i-1-e_i$ and $H_i=\max_vh_{iv}$. Since a tree minor is a product of
$v_i-1$ factors one or two, $0\le H_i\le b_i$; and if $H_i=b_i$, the vertex of
height $H_i$ is unique: rooting the tree there, its deleted-row minor has
absolute value $2^{v_i-1}$, so every factor is two, each edge has coefficient
two at its child and one at its parent, $h_{\rm parent}=h_{\rm child}+1$, and
heights decrease strictly away from the root.

Normalize the entries of $u_i$ by $2^{b_i}$. For sums over distinct vertices
$E$ of one deficient component,
\begin{equation}\label{eq-sd-pole-smallsums}
 \Bigl|\sum_{v\in E}\frac{(u_i)_v}{2^{b_i}}\Bigr|\le1,\ \tfrac54,\ \tfrac32
 \qquad\text{for }|E|=1,2,3 .
\end{equation}
If $H_i<b_i$, all entries have absolute value at most $1/2$. If $H_i=b_i$,
there is one entry of absolute value one, which we make positive; the entries
of absolute value $1/2$ are at height $H_i-1$ and so negative; all others have
absolute value at most $1/4$. A pair avoiding the top entry has sum at most one
in absolute value, a pair containing it at most $5/4$; a triple avoiding it at
most $3/2$; a triple containing it gives $0$ if both others are $-1/2$, at
most $3/4$ if one is, and at most $1+1/4+1/4$ otherwise.

The bases $C_i$ and trees $T_i$ form a rational basis of the graph columns.
Extend it by $q$ triple columns $\beta_1,\dots,\beta_q$ to a basis of all
support columns; then $0\le q\le c$ and the support rank is $r=n-c+q$. If
$q=0$, the graph part satisfies the span condition by itself, and
Proposition~\ref{prop-sd-graph-support} applies: it gives the bound, and in case
of equality the chain eigenvalues, which fix no triple monomial; so $F$ has no
triple monomials and the theorem holds. Assume $q>0$.

Define the $c\times q$ matrix $D_{ij}=u_i^t(\beta_j|_i)$, where $\beta_j|_i$ is
the restriction to the vertices of deficient component $i$. The map sending a
vector to its $c$ pairings with the $u_i$ is surjective with kernel the
rational span of the graph columns (on a full component the graph columns span
all coordinates; on a deficient one $\ker u_i^t$ is the tree span), so $D$ has
rank $q$; choose $q$ deficient components $J$ with $\det D_J\ne0$. Let $K$ be
the $n\times r$ basis matrix. Keep all rows of full components and of the
components in $J$; in every other deficient component delete one row at a
vertex of height zero. The resulting $r\times r$ minor satisfies
\begin{equation}\label{eq-sd-pole-minorfactor}
 \det K_I=\pm\Bigl(\prod_{\text{full }i}\det C_i\Bigr)
 2^{\sum_{\text{deficient }i}e_i}\det D_J .
\end{equation}
Indeed, in a full component eliminate the triple entries with its graph
columns and factor out $\det C_i$; in a deficient component outside $J$ the
retained tree block is square with determinant $\pm2^{e_i}$ (the deleted row
had height zero); eliminate and factor out. These operations stay inside
components. What remains are the tall tree blocks of $J$ and the $q$ triple
columns; expanding along maximal minors of each tree block leaves one row per
component, given by the cofactor vector $2^{e_i}u_i$, and the remaining
$q\times q$ determinant is $\det D_J$.

Divide row $i$ of $D_J$ by $2^{b_i}$. Each column then involves at most three
distinct vertices; by \eqref{eq-sd-pole-smallsums} its squared Euclidean norm is at
most $3$ (three components), $(5/4)^2+1=41/16$ (two and one) or $(3/2)^2$ (all
in one). Hadamard's inequality gives
\begin{equation}\label{eq-sd-pole-hadamard}
 0<|\det D_J|\le2^{\sum_{i\in J}b_i}3^{q/2} .
\end{equation}
If $q<c$, or $q=c$ and $f>0$, then by \eqref{eq-sd-pole-fullcomp},
\eqref{eq-sd-pole-minorfactor} and \eqref{eq-sd-pole-hadamard},
\[
 v_2(\det K_I)\le\sum_{\rm full}(v_i-1)+\sum_{\rm def}e_i+\sum_{i\in J}b_i
 +\tfrac q2\log_23
 =n-f-c-\!\!\sum_{\substack{{\rm def}\ i\notin J}}\!\!b_i+\tfrac q2\log_23<n-f-c+q,
\]
strictly since $q>0$ and $\sqrt3<2$; the right side is at most $n-1$, so
$v_2(\det K_I)\le n-2$. If $q=c$ and $f=0$, then $K$ is square and every
column has coordinate sum three, so $\one^tK=3\one^t$ and $3\mid\det K$, hence
$3\mid\det D$; with $\sum_i(e_i+b_i)=n-c$,
\[
 2^{v_2(\det K)}\le2^{\sum e_i}\frac{|\det D|}3\le2^{n-c}3^{c/2-1}<\frac{2^n}3
 <2^{n-1}.
\]
In both cases \eqref{eq-sd-pole-cramer} gives $\ord(\det A)\le2^{n-2}$. So equality
occurs only with $q=0$. Finally $F_n$ is fixed by
$\diag(\xi,\xi^{-2},\dots,\xi^{(-2)^{n-1}})$ with $\xi$ of order $2^{n-1}$,
whose determinant $\xi^{S}$, $S=\sum_{i<n}(-2)^i$, has order $2^{n-1}$ since
$S$ is odd.
\end{proof}

\section{Kronecker coefficients}\label{sec-sd-kronecker-poles}

A three-cycle trace replaces tensor invariants by a quotient whose fixed locus can be classified. The integral congruence then transfers its pole to the equal-rectangle Kronecker series.

Let $W=\C^n$ with basis $e_1,\dots,e_n$, and let $R_n=\C[W\otimes W\otimes W]
^{\SL_n^3}$, graded so that $(R_n)_s$ is the space of invariants of degree $ns$
(invariants occur only in degrees divisible by $n$). By Schur--Weyl duality
$\dim(R_n)_s=g((s^n),(s^n),(s^n))=k_n(s)$, so $K_n=\Hilb_{R_n}$. Let $\tau$ be
the cyclic permutation of the three tensor factors; it acts on $R_n$ as a
graded algebra automorphism of order three.

Let $\mathcal U_n=W\oplus S_{(2,1)}W$, give its coordinate ring the
grading in which linear functions on $W$ have weight one and those on
$S_{(2,1)}W$ weight three, and let $b_n(s)$ be the dimension of the
$\SL_n$-invariants of weighted degree $ns$ and $B_n(t)=\sum_sb_n(s)t^s$. (All
invariants have weighted degree divisible by $n$, as the scalars $\mu_n$ act
on weighted degree $D$ by $\zeta^D$.) Then $B_n=\Hilb_{T_n}$ with
$T_n=\C[\mathcal U_n]^{\SL_n}$ graded by $s$.

\begin{theorem}\label{thm-sd-cyclic-trace}
For every $n\ge2$ and $s\ge0$,
\[
 \tr\bigl(\tau\mid(R_n)_s\bigr)=b_n(s),\qquad k_n(s)\equiv b_n(s)\pmod3 ,
\]
and $k_n(s)-b_n(s)$ is a nonnegative multiple of three. Hence
$K_n(t)\equiv B_n(t)\pmod{3\Z[[t]]}$.
\end{theorem}

Schur--Weyl duality expresses the cyclic trace as an average of character
values at cubes of permutations. The cycle-index exponential identifies
that average with the stated auxiliary representation; rationality of an
order-three operator then gives the congruence modulo three.

\begin{proof}
We may compute with polynomial representations of $W$ instead of $W^*$; the
simultaneous contragredient preserves the dimensions of invariant spaces and
commutes with permutations of the factors. In degree $d=ns$, Schur--Weyl
duality gives, compatibly with $\tau$,
\[
 (R_n)_s\simeq\bigl([\lambda]\otimes[\lambda]\otimes[\lambda]\bigr)^{S_d},
 \qquad\lambda=(s^n),
\]
since $\Sym^d(W\otimes W\otimes W)$ is the diagonal $S_d$-invariant part of
$(W^{\otimes d})^{\otimes3}$ and $(W^{\otimes d})^{\SL_n}$ is the Specht module
$[\lambda]$. For an endomorphism $A$ of a vector space, the trace of the cyclic
permutation composed with $A^{\otimes3}$ is $\tr(A^3)$ (contract the cyclic
indices in a basis). Averaging over $S_d$,
\[
 \tr\bigl(\tau\mid(R_n)_s\bigr)=\frac1{d!}\sum_{\pi\in S_d}\chi_\lambda(\pi^3).
\]
By the Frobenius formula $p_\mu=\sum_\lambda\chi_\lambda(\mu)s_\lambda$, this
average is the coefficient of $s_\lambda z^d$ in
$\sum_d\frac{z^d}{d!}\sum_{\pi\in S_d}p_{{\rm type}(\pi^3)}$. Cubing a
permutation keeps a $j$-cycle with $3\nmid j$ and splits a $3r$-cycle into three
$r$-cycles, so by the exponential formula the series is
\[
 \exp\Bigl(\sum_{3\nmid j}\frac{z^jp_j}j+\sum_{r\ge1}\frac{z^{3r}p_r^3}{3r}\Bigr)
 =\exp\Bigl(\sum_{r\ge1}\frac{z^rp_r}r+\sum_{r\ge1}\frac{z^{3r}}r\,
 p_r[s_{(2,1)}]\Bigr),
\]
using $p_r[s_{(2,1)}]=(p_r^3-p_{3r})/3$, which follows from
$s_{(2,1)}=(p_1^3-p_3)/3$. The right side is the character of the symmetric
algebra on $W\oplus S_{(2,1)}W$ with weights one and three
\cite[Chapter I, \S\S7--8]{Macdonald}; specializing to $n$ variables and taking
the coefficient of $s_{(s^n)}$ gives $b_n(s)$. Finally, $\tau$ is defined over
$\Q$ on $(R_n)_s$, and an operator of order three on a rational vector space has
characteristic polynomial $(X-1)^a(X^2+X+1)^b$, dimension $a+2b$ and trace
$a-b$; the difference is $3b\ge0$.
\end{proof}

We realize $S_{(2,1)}W$ as the degree-three part of the free Lie
algebra on $W$ inside $W^{\otimes3}$, with $[a,b]=ab-ba$: the map
$W\otimes\Lambda^2W\to W^{\otimes3}$, $a\otimes(b\wedge c)\mapsto[a,[b,c]]$,
has kernel $\Lambda^3W$ by the Jacobi identity, and its image is
$S_{(2,1)}W$. Its weights are $2e_i+e_j$ ($i\ne j$), with multiplicity
one, and $e_i+e_j+e_k$ ($i,j,k$ distinct), with multiplicity two. Put
\[
 z_n=(e_n,F_n)\in\mathcal U_n,\qquad F_n=\sum_{i=1}^{n-1}[e_i,[e_i,e_{i+1}]],
 \qquad M=2^{n-1}.
\]

\begin{lemma}\label{lem-sd-hook-stabilizer-lie}
For every $n\ge2$, the stabilizer of $z_n$ in $\mathfrak{gl}_n$ is zero, so the
stabilizer of $z_n$ in $\GL_n$ is finite.
\end{lemma}

We compare coefficients in the repeated-weight and distinct-weight
parts of the free Lie representation. The fixed linear coordinate first
eliminates the diagonal and most columns; the remaining three-letter
coefficients remove the exceptional entries.

\begin{proof}
Write $Xe_j=\sum_ax_{aj}e_a$ and suppose $Xz_n=0$; then $Xe_n=0$, and $X$ acts
on $F_n$ as a derivation of the brackets. For $r\ne s$, the weight $2e_r+e_s$
is spanned by $L_{rs}=[e_r,[e_r,e_s]]$, and its coefficient in $XF_n$ is
\[
 \mathbf1_{r<n}x_{s,r+1}+2\cdot\mathbf1_{s=r+1}x_{rr}-\mathbf1_{s=r-1}x_{r,r-1},
\]
the last term coming from $[e_r,[e_{r-1},e_r]]=-L_{r,r-1}$. Taking $s=r+1$ gives
$2x_{rr}+x_{r+1,r+1}=0$, and $x_{nn}=0$, so the diagonal vanishes. For column
$j\ge2$ the only possibly nonzero entries are then $x_{j-1,j}$ and
$x_{j-2,j}=x_{j-1,j-2}$ ($j\ge3$); for $j\ge4$ the latter is an entry below the
diagonal in column $j-2\ge2$, hence zero. So besides the first column and the
superdiagonal only $x_{13}=x_{21}$ ($n\ge3$) can be nonzero. Put
$y_j=x_{j-1,j}$; $Xe_n=0$ gives $y_n=0$. If $n=2$, $Xe_2=0$ also kills $x_{12}$,
and the coefficient of $L_{21}$ gives $x_{21}=0$. Let $n\ge3$.

For $a\ge4$, the weight $e_1+e_2+e_a$ receives only the term of index one,
with coefficient $x_{a1}$ times the nonzero vector
$[e_a,[e_1,e_2]]+[e_1,[e_a,e_2]]$; so $x_{a1}=0$. For $3\le j\le n-1$, the
weight $e_{j-1}+e_j+e_{j+1}$ receives only the two adjacent terms, with
coefficients $y_j$ and $x_{j+1,j-1}=0$, the former multiplying the nonzero
vector $[e_{j-1},[e_j,e_{j+1}]]+[e_j,[e_{j-1},e_{j+1}]]$; so $y_j=0$. In the
weight $e_1+e_2+e_3$, with the basis $A=[e_1,[e_2,e_3]]$,
$B=[e_2,[e_1,e_3]]$ and $[e_3,[e_1,e_2]]=-A+B$, the contribution is
$y_2(A+B)+x_{31}(-2A+B)$; so $y_2-2x_{31}=y_2+x_{31}=0$ and
$x_{31}=y_2=0$. Finally $x_{13}=x_{21}$ vanishes by $Xe_3=0$ if $n=3$, and for
$n\ge4$ because the weight $e_1+e_3+e_4$ receives only the derivative of the
repeated $e_3$ in the term of index three, with coefficient $x_{13}$ times a
nonzero vector. So $X=0$. An algebraic group in characteristic zero has the
dimension of its Lie algebra.
\end{proof}

\begin{theorem}\label{thm-sd-hook-quotient}
Let $n\ge2$, $M=2^{n-1}$, $\zeta$ a primitive $M$-th root of unity, and
$X_n=\Spec T_n$.
\begin{enumerate}
\item The $\SL_n$-orbit of $z_n$ is closed; its stabilizer in $\GL_n$ is cyclic of
order $M$, generated by
\begin{equation}\label{eq-sd-pole-chainelement}
 g=\diag(\zeta^{w_1},\dots,\zeta^{w_n}),\qquad w_i=(-2)^{i-1}\bmod M ,
\end{equation}
on which $\det$ is faithful; its stabilizer in $\SL_n$ is trivial.
\item The nonzero closed points of $X_n$ fixed by the grading group $\mu_M$
form one orbit of the grading group $\Gm$, the orbit of the image $p_n$ of
$z_n$, whose stabilizer in $\Gm$ is exactly $\mu_M$. $X_n$ is smooth at $p_n$,
and the fixed scheme $X_n^{\zeta}$ is smooth of dimension one there.
\item $B_n$ has a simple pole at every primitive $M$-th root of unity $\xi$,
with $\lim_{t\to\xi}(1-t^M)B_n(t)$ a unit in $\Z[\xi,1/2]$.
\item If the two-part of an integer $d$ is at least $M$ and $d\ne M$, then
$B_n$ is regular at every primitive $d$-th root of unity; in particular at the
primitive $M3^r$-th roots for $r\ge1$.
\end{enumerate}
\end{theorem}

A moment-map calculation gives a closed orbit. We then determine its
finite stabilizer using the centralizer of the diagonal two-power
element and character orthogonality. Finally the cubic support
classification identifies the entire fixed locus, and the smooth slice
computes its conormal contribution to the Hilbert series.

\begin{proof}
\emph{Closed orbit.} For $1\le i<n$ put $q_i=(1-(-1/2)^i)/3$ and $q_n=1-q_{n-1}$;
all are positive, and with $a_i=2e_i+e_{i+1}$ ($i<n$), $a_n=e_n$, one has
$\sum_iq_ia_i=\one$ ($2q_1=1$, $q_{i-1}+2q_i=1$, $q_{n-1}+q_n=1$). The words
$[e_i,[e_i,e_{i+1}]]$ have squared norm six in the Hermitian metric of
$W^{\otimes3}$; give the word $i$ the coefficient $\sqrt{q_i/6}$ and $e_n$ the
coefficient $\sqrt{q_n}$. The diagonal part of the moment map of $SU_n$ is then
$\one$ minus its trace part, which vanishes; its off-diagonal part vanishes
because no two of the weights $a_1,\dots,a_n$ in the same summand differ by a
root $e_a-e_b$, and the summands are orthogonal and preserved. So this vector
is a zero of the moment map, and its $\SL_n$-orbit is closed by the
Kempf--Ness criterion \cite[Theorem 4, p.~1]{Losev}. The weights $a_i$ are
linearly independent (triangular, determinant $2^{n-1}$), so the diagonal torus
acts transitively on vectors with these weights and nonzero coefficients; it
maps our vector to $z_n$, and the orbit of $z_n$ is closed as well.

\emph{Stabilizer.} The weights $w_i$ are distinct modulo $M$, $w_n=0$ and
$2w_i+w_{i+1}\equiv0$, so $g$ fixes $z_n$, and $\det g=\zeta^{\sum w_i}$ with
$\sum_iw_i$ odd. Let $L=\Stab_{\GL_n}(z_n)$, finite by Lemma~\ref{lem-sd-hook-stabilizer-lie}.
As $g$ has simple spectrum, its centralizer in $L$ is diagonal; a diagonal
element of $L$ satisfies $d_n=1$ and $d_i^2d_{i+1}=1$, so the centralizer is
$\langle g\rangle$, of order $M$. Column orthogonality gives
$\sum_{\rho\in{\rm Irr}(L)}|\rho(g)|^2=M$; the powers $\det^k$, $0\le k<M$, are
distinct linear characters (as $\det g$ has order $M$) and exhaust this sum. So
every linear character of $L$ is a power of $\det$, and every nonlinear
irreducible character vanishes at $g$. Let $K=\ker(\det|_L)$. A representation
of $g$ has trace zero exactly when the multiplicities of $\eta$ and $-\eta$
agree for every eigenvalue $\eta$ (use the basis $1,\zeta,\dots,\zeta^{M/2-1}$
of $\Q(\zeta)$ and $\zeta^{M/2}=-1$). The spectrum \eqref{eq-sd-pole-chainelement} has
exactly one pair $\{\eta,-\eta\}$, on $P=\langle e_{n-1},e_n\rangle$, since
the $w_i$ with $i\le n-2$ have distinct two-adic valuations less than $n-2$.
So every nonlinear constituent of $W$ lies in $P$; the linear constituents are
powers of $\det$, on which $K$ acts trivially; $P$ is $L$-stable, $K$ acts on
it with determinant one and fixes $e_n$, and a finite-order element of
$SL_2(\C)$ fixing a nonzero vector is the identity. So $K=1$ and
$L=\langle g\rangle$; the $\SL_n$-stabilizer is trivial.

\emph{The grading.} The scalar $\lambda I\in \GL_n$ acts on $\mathcal U_n$ as the
weight grading, and on $(T_n)_s$ by $\lambda^{\pm ns}=(\det\lambda I)^{\pm s}$;
so each $B\in \GL_n$ acts on $X_n$ as the grading element $(\det B)^{\pm1}$.
Hence the grading stabilizer of $p_n$ is $\det(L)=\mu_M$, and every point of
$\Gm\cdot p_n$ is fixed by $\mu_M$.

\emph{Fixed points.} Let $p\ne0$ be a closed point of $X_n$ fixed by a grading
element of order $2^a\ge M$ and $y$ in its closed orbit. By
Lemma~\ref{lem-sd-two-primary-lift} (with $\gamma=\pm1$) some diagonal $A$ of two-power order
fixes $y$ with $\ord(\det A)=2^a$. In an eigenbasis of $A$ consider the weights
of the nonzero components of $y$: linear weights $e_i$, and weights $2e_i+e_j$,
$e_i+e_j+e_k$ of $S_{(2,1)}W$. Replace each linear weight $e_i$ by
$3e_i$; this preserves the rational span and, for eigenvalues of two-power
order, the condition of being fixed ($\alpha_i=1\iff\alpha_i^3=1$). The span
condition holds by the argument of Lemma~\ref{lem-sd-cubic-span}, applied to a
positive-degree invariant nonzero at $y$. The resulting columns are the support
of a cubic form fixed by $A$, and Theorem~\ref{thm-sd-cubic-support} gives
$2^a\le M$; so $a=n-1$, and the support is the chain \eqref{eq-sd-pole-chainsupport}
after a permutation. The cube $3e_n$ comes from the linear coordinate $e_n$,
since $S_{(2,1)}W$ has no weight $3e_i$, and the other columns from the
one-dimensional weight spaces of $2e_i+e_{i+1}$. So $y$ is diagonally
equivalent to $z_n$, and $p\in\Gm\cdot p_n$.

\emph{Smoothness and the fixed tangent space.} Since the closed orbit of $z_n$
has trivial stabilizer in $\SL_n$, Luna's slice theorem
\cite[Section III.1, Th\'eor\`eme du slice \'etale and Remarque 1$^\circ$, pp.~97--98]{Luna} shows that $X_n$ is smooth at $p_n$ with
tangent space $\mathcal U_n/\mathfrak{sl}_n\cdot z_n$, equivariantly for $g$.
The fixed space of $g$ on $\mathcal U_n$ has dimension $n$. Recall
$v_2(w_i)=i-1$ for $i<n$ and $w_n=0$. A linear weight $e_i$ is fixed only for
$i=n$. A weight $2e_i+e_j$ is fixed only for $j=i+1$: if $j=n$, then
$2w_i\equiv0$ forces $i=n-1$; if $i=n$, then $w_j\not\equiv0$; if $i,j<n$ and
$j\ne i+1$, the valuations $i$ and $j-1$ of $2w_i$ and $w_j$ differ, so the sum
has valuation at most $n-2$; and $2w_i+w_{i+1}=0$. A weight $e_i+e_j+e_k$ is
never fixed, since among its nonzero terms the least valuation occurs once.
As $g$
has simple spectrum, $\dim\mathfrak{sl}_n^g=n-1$. Taking fixed vectors is exact
for a finite group in characteristic zero, so $\dim(T_{p_n}X_n)^g=1$, and as in
the proof of Proposition~\ref{prop-sd-fixed-component-pole} the fixed scheme is
smooth of dimension one at $p_n$. Translating by the grading group, the same
holds along $\Gm\cdot p_n$.

\emph{The pole.} Let $Y$ be the closure of $\Gm\cdot p_n$. Its only other point
is the origin, since the grading is positive; so the support of
$X_n^{\zeta}$ is $Y$, a curve, and $X_n$ is smooth at its generic point. By
Lemma~\ref{lem-sd-grading-orbit-closure}, $e_Y=1$. Proposition~\ref{prop-sd-fixed-component-pole}
gives a simple pole at $\zeta$ with $\lim(1-t^M)B_n=1/\prod_j(1-\nu_j)$, where
the $\nu_j$ are the eigenvalues of $\zeta$ on the conormal space, all
different from one and all $M$-th roots of unity. For an $M$-th root of unity
$\nu\ne1$ of order $2^b$, $(1-\nu)\sum_{j<2^{b-1}}\nu^j=1-\nu^{2^{b-1}}=2$, so
$1-\nu$ is a unit in $\Z[\zeta,1/2]$. The same holds at every primitive
$M$-th root by Galois conjugation, $B_n$ having rational coefficients.

\emph{No other poles of large two-part.} If the two-part of $d$ is at least $M$
and $d\ne M$, a nonzero point fixed by a primitive $d$-th root would be fixed by
its two-primary part, of order at least $M$, hence lie on $\Gm\cdot p_n$, whose
grading stabilizer is $\mu_M\not\ni$ the primitive $d$-th roots. So the fixed
locus is the origin, and Lemma~\ref{lem-sd-isolated-fixed-point} applies.
\end{proof}

\begin{theorem}\label{thm-sd-equal-rectangle-poles}
For every $n\ge2$ there is $r\ge0$ such that $K_n(t)=\sum_sg((s^n),(s^n),
(s^n))t^s$ has a pole at every primitive root of unity of order $2^{n-1}3^r$.
Every expression $K_n(t)=P(t)/\prod_i(1-t^{a_i})^{b_i}$ with $P\in\Q[t]$ and
positive integers $a_i,b_i$ has some $a_i$ divisible by $2^{n-1}3^r$; in
particular every positive form of $K_n$ has modular index at least $2^{n-1}$.
\end{theorem}

\begin{proof}
Both $K_n$ and $B_n$ are Hilbert series of finitely generated positively graded
domains, so they are rational with poles at roots of unity, with integral
coefficients. By Theorem~\ref{thm-sd-cyclic-trace}, $K_n\equiv B_n\pmod 3$. By
Theorem~\ref{thm-sd-hook-quotient}, $B_n$ has a simple pole at each primitive $M$-th root
$\zeta$, $M=2^{n-1}$, with limit a unit in $\Z[\zeta,1/2]$, hence a unit at
every prime above $3$, and no pole at the primitive $M3^r$-th roots, $r\ge1$.
Theorem~\ref{thm-sd-modular-pole-transfer} with $p=3$, $F=K_n$, $G=B_n$ applies.
\end{proof}

\begin{corollary}\label{cor-sd-kronecker-modular-index}
The existence clause of PH3 for Kronecker coefficients \cite[Hypothesis
3.3.4]{Mulmuley} fails: for the inputs $((1^n),(1^n),(1^n))$, with
$\rank(x)=n^2+5n$, every positive rational form of the generating function has
modular index at least $2^{n-1}$. The relaxed PH3 of \cite[Appendix,
p.~20]{BOR}, which bounds the modular index of the minimal positive form by a
polynomial in the largest height $h=n$, fails as well.
\end{corollary}

\begin{proof}
The minimal positive form is a positive form, and $2^{n-1}$ exceeds every
polynomial in $n$, hence in $n^2+5n$, for large $n$.
\end{proof}

\section{Plethysm coefficients: the modular index}\label{sec-sd-cubic-geometry}

We now identify the unique fixed curve for symmetric cubic invariants and calculate the grading that acts on its normal space. This supplies every geometric input for the residue estimates.

Let $V=\C^n$ with coordinates $x_1,\dots,x_n$, $n\ge4$, $\nu=\gcd(n,3)$,
$d_0=n/\nu$, $\gamma=3/\nu$ (an odd integer) and $M=2^{n-1}$. Points of
$\Sym^3V^*$ are cubic forms, with $(a\cdot F)(x)=F(a^{-1}x)$. Let
$R=\C[\Sym^3V^*]^{\SL_n}$ with its coefficient grading $R_D$.

\paragraph{The multiplicity algebra.}
If $R_D\ne0$, the scalar $\zeta I_n\in \SL_n$, $\zeta^n=1$, acts on $R_D$ by
$\zeta^{\pm3D}$, so $n\mid3D$, that is $D=d_0s$. Writing $a=zh$ with
$h\in \SL_n$ and $z^n=\det a$, the element $a\in \GL_n$ acts on $R_{d_0s}$ by the
character $(\det a)^{\gamma s}$, and, as functions,
\begin{equation}\label{eq-sd-pole-detcharacter}
 P(a\cdot F)=(\det a)^{-\gamma s}P(F)\qquad(P\in R_{d_0s}).
\end{equation}
Choosing a volume vector $\varepsilon\in\Lambda^nV$, evaluation of an
intertwiner at $\varepsilon^{\otimes\gamma s}$ identifies the degree-$s$ part
of the multiplicity algebra $\bigoplus_s\Hom_{\GL_n}((\det)^{\gamma s},
\Sym^{d_0s}(\Sym^3V))$ of \cite[Section 4.1.2, eq.~(4.5)]{Mulmuley} with $R_{d_0s}$,
compatibly with products. So the multiplicity algebra is
$T^{(n)}=\bigoplus_sR_{d_0s}$, the whole invariant ring with its degrees
divided by $d_0$, a finitely generated positively graded domain with
$T^{(n)}_0=\C$, and $H_n=\Hilb_{T^{(n)}}$. Let $X=\Spec T^{(n)}$. By
\eqref{eq-sd-pole-detcharacter}, $a\in \GL_n$ acts on $X$ as the grading element
$(\det a)^{-\gamma}$; as $\det$ is onto $\C^*$ and $\gamma$ is odd, every
grading element arises.

\begin{proposition}\label{prop-sd-chain-cubic}
Let $F_n=x_1^2x_2+x_2^2x_3+\dots+x_{n-1}^2x_n+x_n^3$ and $p_n\in X$ its image.
\begin{enumerate}
\item $F_n$ defines a smooth hypersurface, and its $\SL_n$-orbit is closed.
\item Every linear transformation preserving $F_n$ up to a scalar is a scalar
multiple of a diagonal matrix $\diag(a_1,a_1^{-2},a_1^4,\dots,a_1^{(-2)^{n-1}})$
with $a_1^{3M}=1$. These matrices form the stabilizer of $F_n$ in $\GL_n$, a
cyclic group of order $3M$; the stabilizer in $\SL_n$ is the scalar group
$\mu_\nu$, which acts trivially on cubic forms.
\item The stabilizer of $p_n$ in the grading group is exactly $\mu_M$.
\item $X$ is smooth at $p_n$, and for a primitive $M$-th root of unity $\zeta$
the fixed scheme $X^\zeta$ is smooth of dimension one at $p_n$.
\end{enumerate}
\end{proposition}

The first two assertions follow from the partial derivatives and a
moment-map balance. To determine the full stabilizer, we examine the
projective locus where the Hessian has rank at most two. Its distinguished
point forces the first coordinate, and successive tail restrictions force
every remaining coordinate; the resulting diagonal equations give the
cyclic group.

\begin{proof}
(1) The partial derivatives are $2x_1x_2$, $x_{i-1}^2+2x_ix_{i+1}$
($1<i<n$) and $x_{n-1}^2+3x_n^2$. At a common zero $x\ne0$, let $j$ be least
with $x_j\ne0$. If $j<n$, the $j$-th derivative gives $x_{j+1}=0$, and then
the $(j+1)$-st is $x_j^2\ne0$; if $j=n$, the last one is $3x_n^2\ne0$. So
$F_n$ is smooth. For the closed orbit, put $r_i=(1-(-1/2)^i)/3$ for $i<n$ and
$r_n=(1-r_{n-1})/3$; all are positive, and with $a_i=2e_i+e_{i+1}$ ($i<n$),
$a_n=3e_n$, one has $\sum_ir_ia_i=\one$. Fix an $SU_n$-invariant Hermitian
product on $\Sym^3V^*$; distinct monomials are orthogonal, having distinct
torus weights. The cubic $F=\sum_i(r_i/\|m_i\|^2)^{1/2}m_i$, where $m_i$ are the
chain monomials, is a zero of the moment map of $SU_n$: its diagonal part is the restriction of $\sum_ir_ia_i$ to the trace-free
diagonal matrices, which is zero because $\sum_ir_ia_i=\one$, and its off-diagonal part
vanishes because no two of the weights $a_i$ differ by a root $e_a-e_b$
(their differences have an entry $\pm2$, or the form $2e_i-e_{i+1}-e_{i+2}$, or
$2e_{n-1}-2e_n$). By the Kempf--Ness criterion \cite[Theorem 4, p.~1]{Losev}
the $\SL_n$-orbit of $F$ is closed. The weights $a_i$ are linearly independent,
so a diagonal matrix maps $F$ to $F_n$, whose orbit is therefore closed.

(2) Half the Hessian matrix of $F_n$ is tridiagonal, with diagonal
$(x_2,x_3,\dots,x_n,3x_n)$ and off-diagonal entries $x_1,\dots,x_{n-1}$. Its
projective locus of rank at most two consists of
\begin{equation}\label{eq-sd-pole-hessianlocus}
 [e_1]\quad\text{and}\quad[ae_{n-1}+be_n]\ \text{with}\ a=0\ \text{or}\ a^2=3b^2 ,
\end{equation}
three collinear points and a fourth point off their line. Indeed, a tridiagonal
block whose off-diagonal entries are all nonzero has kernel of dimension at
most one, and the zero off-diagonal entries cut the matrix into such blocks; so
the rank is at least the number of nonzero $x_1,\dots,x_{n-1}$, and at most two
of them are nonzero. If exactly two, $x_i,x_j$ with $i<j$: when $j\ge i+2$ the
block on $\{i,i+1\}$ has determinant $-x_i^2$ (its first diagonal entry
$x_{i+1}$ vanishes) and the block of $x_j$ adds rank at least one; when $j=i+1$
and $i\ge2$, the singleton block $\{i-1\}$ has diagonal $x_i\ne0$, separate
from a block of rank at least two; when $i=1$, the block on $\{1,2,3\}$ has
determinant $-x_2^3\ne0$ for $n\ge5$, and for $n=4$ either this holds or
$x_4\ne0$ and the singleton $\{4\}$ adds one. If exactly one, $x_j$: for $2\le
j\le n-2$ the block $\{j,j+1\}$ has determinant $-x_j^2$ and the singleton
$\{j-1\}$ has diagonal $x_j$; for $j=1$ the block $\{1,2\}$ has rank two and
$x_n\ne0$ would add the last two diagonal entries, leaving $[e_1]$; for
$j=n-1$, with $a=x_{n-1}$, $b=x_n$, the singleton $\{n-2\}$ has entry $a$ and
the block $\left(\begin{smallmatrix}b&a\\a&3b\end{smallmatrix}\right)$ has rank
one exactly when $a^2=3b^2$. If none, the point is $[e_n]$, of rank two.

A linear transformation $T$ with $F_n\circ T=cF_n$ transforms the Hessian by
congruence, so it preserves \eqref{eq-sd-pole-hessianlocus}, hence fixes $[e_1]$, the
point off the line of the other three. In coordinate forms $\ell_i=(Tx)_i$
this says $\ell_1=ax_1+L(x_2,\dots,x_n)$ with $a\ne0$, while $\ell_2,\dots,
\ell_n$ do not involve $x_1$. The coefficient of $x_1^2$ in
$F_n(\ell)=cF_n(x)$ gives $a^2\ell_2=cx_2$; that of $x_1$ gives $2aL\ell_2=0$,
so $L=0$. Setting $x_1=0$, $(\ell_2,\dots,\ell_n)$ preserves up to a scalar the
chain cubic in $x_2,\dots,x_n$, with $\ell_2$ a multiple of $x_2$. If $n-1\ge4$
we repeat the argument; it remains to treat the ternary cubic
$G=y^2z+z^2w+w^3$ with $\ell=(by,uy+A,vy+B)$, $A,B$ independent linear forms
in $z,w$. The coefficient of $y$ in $G(\ell)$ is $vA^2+2uAB+3vB^2$; it
vanishes, so $u=v=0$. The coefficient of $y^2$ gives $b^2A=cz$; writing
$B=\alpha z+\beta w$ with $\beta\ne0$, the coefficient of $zw^2$ is
$3\alpha\beta^2=0$, so $\alpha=0$. Hence every such $T$ is diagonal. Dividing $T$ by a cube root of $c$, we may
take $c=1$. A diagonal $\diag(a_1,\dots,a_n)$ preserves $F_n$ exactly when $a_i^2a_{i+1}=1$
and $a_n^3=1$, that is $a_i=a_1^{(-2)^{i-1}}$ and $a_1^{3M}=1$; its
determinant is $a_1^S$ with $S=\sum_{i=0}^{n-1}(-2)^i=(1-(-2)^n)/3$, which is
odd and congruent to $n$ modulo three. So $\gcd(S,3M)=\nu$, and the kernel of
$\det$ has order $\nu$; when $\nu=3$ its elements are the scalars
$\omega I$, $\omega^3=1$, as $(-2)^i\equiv1\pmod3$, and these act trivially on
cubic forms.

(3) Since each fibre of the quotient map contains one closed orbit, a grading
element fixes $p_n$ exactly when it is $(\det a)^{-\gamma}$ for some $a$ in the
stabilizer of $F_n$. With $a_1$ of order $3M$, $(\det a)^{-\gamma}=
a_1^{-\gamma S}$ has order $3M/\gcd(3M,\gamma S)$. As $S$ is odd,
$\gcd(3M,\gamma S)=\gcd(3,\gamma S)$, which is $\gcd(3,3S)=3$ if $\nu=1$ and
$\gcd(3,S)=3$ if $\nu=3$ (then $S\equiv n\equiv0\pmod3$). So the grading
stabilizer of $p_n$ is $\mu_M$.

(4) The group $\SL_n/\mu_\nu$ acts on $\Sym^3V^*$ and has trivial stabilizer at
$F_n$, whose orbit is closed. By Luna's slice theorem \cite[Section III.1,
Th\'eor\`eme du slice \'etale and Remarque 1$^\circ$, pp.~97--98]{Luna}, $X$ is smooth at $p_n$ with tangent space
$\Sym^3V^*/\mathfrak{sl}_n\cdot F_n$. Let $A=\diag(\zeta,\zeta^{-2},\dots,
\zeta^{(-2)^{n-1}})$ with $\zeta$ a primitive $M$-th root of unity; it fixes
$F_n$, and acts on $X$ as the grading element $(\det A)^{-\gamma}=\zeta^{-\gamma
S}$, a primitive $M$-th root of unity, whose fixed scheme is $X^\zeta$. The
monomials fixed by $A$ are exactly the $n$ chain monomials, by the valuation
argument at the end of the proof of Proposition~\ref{prop-sd-graph-support}; and
$\dim\mathfrak{sl}_n^A=n-1$, as $A$ has simple spectrum. Taking invariants is
exact, so $\dim(T_{p_n}X)^A=1$, and the fixed scheme is smooth of dimension one
at $p_n$ (proof of Proposition~\ref{prop-sd-fixed-component-pole}).
\end{proof}

\begin{theorem}\label{thm-sd-cubic-poles}
Let $n\ge4$ and $M=2^{n-1}$.
\begin{enumerate}
\item The support of the fixed scheme $X^{\mu_M}$ is the closure $Y$ of the
grading orbit of $p_n$, and $X$ is smooth along $Y\setminus\{0\}$.
\item $H_n$ has a simple pole at every primitive $M$-th root of unity $\zeta$,
with
\begin{equation}\label{eq-sd-pole-plethysmresidue}
 \mathcal C_n(\zeta):=\lim_{t\to\zeta}(1-t^M)H_n(t)
 =\frac1{\det\bigl(1-\zeta\mid N^*_{Y/X,\eta_Y}\bigr)}\ne0 .
\end{equation}
\item If $\eta$ is a root of unity whose order $q$ has two-part at least $M$,
then $H_n$ has a pole at $\eta$ if and only if $q=M$.
\item In every expression $H_n(t)=P(t)/\prod_j(1-t^{a_j})^{b_j}$ with
$P\in\C[t]$ and $a_j,b_j>0$, some $a_j$ is divisible by $M$.
\end{enumerate}
\end{theorem}

The stabilizer calculation makes the quotient smooth at the chain
cubic. The support theorem shows that every nonzero point fixed by the
extremal grading subgroup lies on this one grading orbit. The
fixed-component formula therefore gives a simple nonzero pole, and the
same classification excludes all competing orders with a larger
two-part.

\begin{proof}
Let $p\ne0$ be a closed point fixed by a grading element of order $2^a\ge M$,
and $F$ a cubic in its closed orbit. Lemma~\ref{lem-sd-two-primary-lift} (with the odd
exponent $-\gamma$) gives a diagonal $A$ of two-power order fixing $F$ with
$\ord(\det A)=2^a$; Lemma~\ref{lem-sd-cubic-span} gives the span condition; and
Theorem~\ref{thm-sd-cubic-support} gives $2^a\le M$, so $a=n-1$, and $F$ is
equivalent to $F_n$ under a permutation and a diagonal substitution. So
$p\in \GL_n\cdot p_n$, which is the grading orbit of $p_n$. Conversely that
orbit is fixed by $\mu_M$ (Proposition~\ref{prop-sd-chain-cubic}(3)). The closure
$Y$ adds only the origin, so the support of $X^{\mu_M}$ is $Y$, a curve, and
$X$ is smooth along $Y\setminus\{0\}$ by Proposition~\ref{prop-sd-chain-cubic}(4)
and translation. Proposition~\ref{prop-sd-fixed-component-pole} with $\delta=1$ and
Lemma~\ref{lem-sd-grading-orbit-closure} ($e_Y=1$) give (2). For (3): if $q=2^ab$, $b$ odd,
$a\ge n-1$, and $q\ne M$, a nonzero point fixed by $\eta$ is fixed by its
two-primary part, of order $2^a\ge M$, hence lies on the grading orbit of
$p_n$, whose grading stabilizer is $\mu_M\not\ni\eta$. So $X^\eta$ is supported
at the origin, and Lemma~\ref{lem-sd-isolated-fixed-point} applies. (4) follows from (2).
\end{proof}

In the ordinary plethysm notation, put
$m=\dim\Sym^3\C^n=\binom{n+2}{3}$,
$\lambda=(n/\nu)$, $\mu=(3)$, and $\pi=((3/\nu)^n)$.

\begin{corollary}\label{cor-sd-cubic-modular-index}
For $n\ge4$, every positive rational form of $H_n$ has modular index at least
$2^{n-1}$, while $\dim GL_m+\operatorname{ht}(\lambda)+\operatorname{ht}(\pi)
=m^2+n+1=O(n^6)$ and $\rank(x)=2n+m+1$. The existence clause of
\cite[Hypothesis 1.6.7]{Mulmuley}, and so also its specific clause on the minimal
positive form, fails for plethysm coefficients; so does
\cite[Hypothesis 3.3.4]{Mulmuley} for the plethysm problem.
\end{corollary}

\begin{proof}
A primitive $M$-th pole forces a denominator exponent divisible by $M$. The displayed input parameters are polynomial in $n$, while $M=2^{n-1}$ grows faster than every such polynomial.
\end{proof}

\section{Two smooth fixed tensor curves}
\label{sec-sd-tensor-components}

The tensor quotient has at least two distinct smooth grading-fixed
curves. Their full stabilizers determine the quotient dimension used
in the coefficient alternative and explain why one local coefficient
cannot by itself determine a tensor pole. Throughout this section \(n\ge4\),
\(M=2^{n-1}\), \(V=\C^n\), \(G=\SL_n^3\), and
\[
 \mathcal R_n=\C[V^{\otimes3}]^G,\qquad
 \mathcal X_n=\Spec\mathcal R_n,
\]
with ordinary degree \(ns\) regraded to degree \(s\).
For \(g=(A,B,C)\), write \(\chi(g)=\det A\det B\det C\).
Then a degree-\(s\) invariant satisfies \(F(gw)=\chi(g)^sF(w)\).
Factor permutations are not part of the product group \(\GL_n^3\).

Set \(r_0=0\), \(r_i=(1-r_{i-1})/2\) for \(i<n\), and
\(r_n=1-r_{n-1}\). Thus
\(r_i=(1-(-1/2)^i)/3>0\) for \(i<n\).
Our first tensor is
\[
 \mathcal T_n=\sum_{i=1}^{n-1}\sqrt{r_i}
 (e_i\otimes e_i\otimes e_{i+1}
 +e_i\otimes e_{i+1}\otimes e_i
 +e_{i+1}\otimes e_i\otimes e_i)
 +\sqrt{r_n}e_n^{\otimes3}.
\]
For the second, put
\[
 a_i=2^{-(n-i+1)},\quad c_i=1-a_i\quad(2\le i\le n),
 \qquad w_0=2^{-(n-1)},
\]
and define
\[
 \mathcal V_n=\sqrt{w_0}e_1^{\otimes3}
 +\sum_{i=2}^n\left[
 \sqrt{a_i}(e_i\otimes e_1\otimes e_i
             +e_i\otimes e_i\otimes e_1)
 +\sqrt{c_i}e_{i-1}\otimes e_i\otimes e_i\right].
\]
The support and balanced array of the latter construction appear in
\citet[equation~(2.5) and Lemma~2.5, pp.~14--15 of the
revised preprint]{FranksReichenbach}, who credit Kravtsov's construction.
We use that array and prove the full stabilizer and quotient assertions below.

Write
\[
 w_i=(-2)^{i-1}\ (i<n),\quad w_n=0,\qquad
 b_1=0,\quad b_i=2^{n-i}\ (i\ge2),
\]
and let \(D_\eta=\diag(\eta^{w_i})\),
\(E_\eta=\diag(\eta^{b_i})\).

\begin{theorem}\label{thm-sd-two-tensor-curves}
The two tensors have closed nonzero \(G\)-orbits and full stabilizers
\begin{align}
 \Stab_{\GL_n^3}(\mathcal T_n)
 &=\{(aD_\eta,bD_\eta,cD_\eta):abc=1,\ \eta^M=1\},
 \label{eq-sd-chain-tensor-stabilizer}\\
 \Stab_{\GL_n^3}(\mathcal V_n)
 &=\{(aE_\eta^{-1},bE_\eta,cE_\eta):abc=1,\ \eta^M=1\}.
 \label{eq-sd-second-tensor-stabilizer}
\end{align}
Their quotient points \(p_n,q_n\) are smooth, have trivial effective
\(G\)-stabilizers, and have exact grading stabilizer \(\mu_M\).
The grading-orbit closures \(Y_n,Z_n\) are distinct irreducible curve
components of \(\mathcal X_n^{\mu_M}\), each of normalized Hilbert
density one. At a primitive root \(\zeta\), their local moving-conormal
coefficients are
\begin{align}
 C_{\rm ch}(\zeta)
 &=\frac{\prod_{i\ne j}(1-\zeta^{w_i-w_j})^3}
 {\prod_{i,j,k:\,w_i+w_j+w_k\not\equiv0\ (M)}
       (1-\zeta^{w_i+w_j+w_k})},\label{eq-sd-chain-tensor-local}\\
 C_{\rm se}(\zeta)
 &=\frac{\prod_{i\ne j}(1-\zeta^{b_i-b_j})^3}
 {\prod_{i,j,k:\,b_i-b_j-b_k\not\equiv0\ (M)}
       (1-\zeta^{b_i-b_j-b_k})}.\label{eq-sd-second-tensor-local}
\end{align}
These are local coefficients; the theorem does not assert that the two
curves exhaust the fixed locus.
\end{theorem}

\subsection{Full stabilizers from symmetric matrix slices}

A tensor symmetric in two factors has symmetric matrix slices \(M_i\)
in the remaining factor. Equality of the actions of a matrix \(P\) in
the symmetric factors is equivalent to
\[
 PM_i=M_iP^t\quad\text{for all }i.
\]
In particular \(P\) preserves every \(\operatorname{im}M_i\).

\begin{lemma}\label{lem-sd-tensor-symmetrizers}
For \(\mathcal T_n\), and for the last two factors of
\(\mathcal V_n\), this space of matrices \(P\) consists of scalars.
The assertion holds for arbitrary nonzero coefficients on their indicated
cube and symmetric-pair terms.
\end{lemma}

\paragraph{Proof outline.}
The images of the sparse slices determine most columns of \(P\).
The symmetry equations then remove the remaining off-diagonal entries
and identify its diagonal entries. This supplies the passage from a
three-factor stabilizer to a one-matrix congruence problem.

\begin{proof}
For the chain, write its nonzero coefficients as \(d_1,\ldots,d_n\).
Its slices are
\begin{align*}
 S_1&=d_1(E_{12}+E_{21}),\\
 S_i&=d_{i-1}E_{i-1,i-1}+d_i(E_{i,i+1}+E_{i+1,i})
       &&(2\le i<n),\\
 S_n&=d_{n-1}E_{n-1,n-1}+d_nE_{nn}.
\end{align*}
Intersecting the slice images containing \(e_j\) gives \(\C e_j\)
for \(2\le j\le n-1\), \(\langle e_1,e_2\rangle\) for \(j=1\),
and \(\langle e_{n-1},e_n\rangle\) for \(j=n\).
Thus only \(P_{21}\) and \(P_{n-1,n}\) may be off-diagonal.
Symmetry of \(PS_2\) kills the first, and symmetry of \(PS_n\)
kills the second. The pair \((i,i+1)\) in \(PS_i\) then forces
\(P_{ii}=P_{i+1,i+1}\).

For the second tensor, write \(\alpha_0=\sqrt{w_0}\),
\(\alpha_i=\sqrt{a_i}\), \(\gamma_i=\sqrt{c_i}\). Its first-factor
slices are
\begin{equation}\label{eq-sd-second-slices}
\begin{aligned}
 M_1&=\alpha_0E_{11}+\gamma_2E_{22},\\
 M_i&=\alpha_i(E_{1i}+E_{i1})+\gamma_{i+1}E_{i+1,i+1}
       &&(2\le i<n),\\
 M_n&=\alpha_n(E_{1n}+E_{n1}).
\end{aligned}
\end{equation}
Their image intersections force
\(Pe_1=p_1e_1\), \(Pe_j=u_je_1+p_je_j\) for \(j\ge2\).
Symmetry of \(PM_1\) gives \(u_2=0\).
For \(2\le i<n\), the pairs \((1,i)\) and \((1,i+1)\)
in \(PM_i\) give \(p_i=p_1\) and \(u_{i+1}=0\).
Finally \(PM_n\) gives \(p_n=p_1\).
All image intersections used here are valid at \(n=4\).
\end{proof}

\paragraph{Proof of \eqref{eq-sd-chain-tensor-stabilizer}.}
If \((A,B,C)\) fixes the symmetric tensor \(\mathcal T_n\), so does
\((B,A,C)\). Their quotient gives
\((P,P^{-1},I)\mathcal T_n=\mathcal T_n\), with \(P=A^{-1}B\).
Consequently \((P,I,I)\mathcal T_n=(I,P,I)\mathcal T_n\), and
Lemma~\ref{lem-sd-tensor-symmetrizers} makes \(P\) scalar.
The same argument shows that \(C\) is proportional to \(A\).
The diagonal action of \(A\) therefore preserves the cubic line
\[
 3\sum_{i<n}\sqrt{r_i}x_i^2x_{i+1}+\sqrt{r_n}x_n^3.
\]
Diagonal rescaling reduces this polynomial to the chain cubic in
Proposition~\ref{prop-sd-chain-cubic}. That proposition determines
the full projective automorphism group; the rescaling commutes with
the diagonal matrices \(D_\eta\). Thus the three factors are
\(aD_\eta,bD_\eta,cD_\eta\), with \(\eta^M=1\).
The relations \(2w_i+w_{i+1}\equiv0\pmod M\) and \(w_n=0\)
show that the diagonal triple fixes every supported tensor.
The remaining condition is exactly \(abc=1\).

\begin{lemma}\label{lem-sd-second-full-stabilizer}
The full stabilizer of \(\mathcal V_n\) is
\eqref{eq-sd-second-tensor-stabilizer}.
\end{lemma}

\paragraph{Proof outline.}
The preceding scalar-symmetrizer lemma reduces the last two factors
to congruence of the slice space. Its complete projective rank-two
locus has four points. The intersections of their image planes
distinguish two of them and force fixed coordinate lines. Projection
modulo the first line then gives a monomial action, and the successive
square terms remove every permutation and shear. This argument includes
\(n=4\), where a generic-dimension argument would be insufficient.

\begin{proof}
Let \(L=\langle M_1,\ldots,M_n\rangle\), with slices
\eqref{eq-sd-second-slices}. They are independent: the squares
\(e_j^2\), \(j\ge2\), recover the first \(n-1\) coefficients,
and \(M_n\) has its own off-diagonal pair.
Swapping the last two factors of a stabilizer and applying
Lemma~\ref{lem-sd-tensor-symmetrizers} shows that \(C\) is proportional
to \(B\) and \(BLB^t=L\).

Write \(M(x)=\sum_i x_iM_i\). Its lower-right block is diagonal,
with entries \(\gamma_2x_1,\ldots,\gamma_nx_{n-1}\), and its first
row is \((\alpha_0x_1,\alpha_2x_2,\ldots,\alpha_nx_n)\).
Let \(r\) count the nonzero \(x_1,\ldots,x_{n-1}\).
Rank at most two requires \(r\le2\). If \(r=0\), the projective
point is \([M_n]\). If \(r=1\) with \(x_1\ne0\), a nonzero
\(x_n\) would give rank three on indices \(1,2,n\), so the point
is \([M_1]\). If the unique nonzero coordinate is \(x_j\), \(j\ge2\),
the pair \((1,j)\) and the diagonal position \(j+1\) give rank
at least three.

Suppose \(r=2\), with \(x_j,x_k\ne0\), \(j<k<n\).
Eliminate the two nonzero lower diagonal entries by a Schur complement.
Any remaining first-row pair outside positions \(j+1,k+1\) gives
a further rank-two block. Hence every nonzero pair index must lie
in \(\{j+1,k+1\}\). The index \(j\) rules out \(j\ge2\),
so \(j=1\); the index \(k\) then forces \(k=2\).
Also \(x_n=0\), since \(n\ge4\). The remaining rank-two condition is
\(\alpha_0\gamma_2x_1^2=\alpha_2^2x_2^2\).
Putting \(\kappa=\sqrt{\alpha_0\gamma_2}/\alpha_2\), the entire
projective rank-at-most-two locus is therefore
\[
 [M_1],\quad[M_n],\quad[M_1+\kappa M_2],\quad[M_1-\kappa M_2].
\]
Each matrix has rank exactly two. Their image planes are
\[
 P_0=\langle e_1,e_2\rangle,\quad P_n=\langle e_1,e_n\rangle,
 \quad P_\pm=\langle\sqrt{\alpha_0}e_1
                  \pm\sqrt{\gamma_2}e_2,e_3\rangle.
\]
The nonzero pairwise intersections occur precisely for
\((P_0,P_n),(P_0,P_+),(P_0,P_-),(P_+,P_-)\).
Their intersection graph has degrees \(3,1,2,2\), so \(B\)
preserves \([M_1]\), \([M_n]\), \(\C e_1=P_0\cap P_n\), and
\(\C e_3=P_+\cap P_-\).
Write \(Be_1=\lambda_1e_1\).
The equality \(BM_1B^t\in\C M_1\) forces
\(Be_2=\lambda_2e_2\) and \(\lambda_2^2=\lambda_1^2\).
Similarly \(BM_nB^t\in\C M_n\) gives \(Be_n=\lambda_ne_n\).

Modulo \(\C e_1\), the image of \(L\) is the full diagonal
quadratic space. Its rank-one lines are exactly its coordinate
squares, so
\[
 Be_j=u_je_1+\lambda_je_{\pi(j)}\quad(j\ge2),
 \qquad \pi(2)=2,\quad\pi(n)=n,\quad u_2=u_n=0.
\]
For \(2\le i<n\), the only square away from \(e_1\) in
\(BM_iB^t\) has index \(\pi(i+1)\ne2\).
Its expansion in \(L\) is therefore a nonzero multiple of
\(M_{\pi(i+1)-1}\), plus possibly \(M_n\).
The required pair at index \(\pi(i+1)-1\) must come from the
transformed original pair at index \(\pi(i)\): the other possible
pair has index \(\pi(i+1)\), and \(M_n\) supplies only index \(n\).
Thus \(\pi(i)=\pi(i+1)-1\), proving \(\pi=1\).
The extra pair at index \(i+1<n\) forces \(u_{i+1}=0\),
and \(u_n=0\) is already known. Hence \(B\) is diagonal.

Comparison of its slice coefficients now gives
\[
 \lambda_2^2=\lambda_1^2,\qquad
 \lambda_{i+1}^2=\lambda_1\lambda_i\quad(2\le i<n).
\]
With \(b=\lambda_1\) and \(\eta=\lambda_n/b\), backward substitution
yields \(\lambda_i/b=\eta^{2^{n-i}}\) and \(\eta^M=1\).
Thus \(B=bE_\eta\), \(C=cE_\eta\). The sum of the two weights
in slice \(i\) is \(b_i\) modulo \(M\), also for slice one
because \(2b_2=M\). Slice independence forces
\(A=(bc)^{-1}E_\eta^{-1}\). Conversely those three matrices fix
every supported term. This proves the claimed full stabilizer.
\end{proof}

\subsection{Closed orbits, fixed tangents, and distinct curves}

\paragraph{Proof outline for Theorem~\ref{thm-sd-two-tensor-curves}.}
The chosen squared coefficients give identity marginals, so the
Kempf--Ness criterion supplies closed orbits. The full stabilizers
make the determinant character faithful and the effective special-linear
stabilizers trivial. Luna's slice theorem then reduces the fixed tangent
dimension to a count of zero weights. The exact grading stabilizer
determines the curve density. Comparing projective spectra distinguishes
the two curves without assuming that all fixed curves are known.

\begin{proof}[Completion of the proof of Theorem~\ref{thm-sd-two-tensor-curves}]
In the support of each tensor, two coordinates determine the third
whenever it exists. For \(\mathcal T_n\), equal coordinates \((i,i)\)
complete to \(i+1\), except \((n,n)\), and distinct supported
coordinates are an adjacent pair. For \(\mathcal V_n\), the pairs
\((1,1),(1,i),(i,1),(i,i)\) in the last two factors are distinct;
the other two projections are injective as well.
Thus all off-diagonal marginal entries vanish.
For the first tensor the diagonal entries are
\(r_{i-1}+2r_i=1\) for \(i<n\) and \(r_{n-1}+r_n=1\).
For the second, its first marginal has entries
\[
 w_0+c_2=1,\qquad2a_i+c_{i+1}=1\ (2\le i<n),\qquad2a_n=1;
\]
each other marginal has first entry
\(w_0+\sum_{i=2}^n a_i=1\) and remaining entries \(a_i+c_i=1\).
Both tensors therefore have norm squared \(n\) and zero traceless
moment map. Their \(G\)-orbits are closed by
\citet[Theorem~4, pp.~1--2]{Losev}. Their quotient points are nonvertex:
otherwise a quotient fiber would contain their closed orbit and \(\{0\}\),
contrary to closed-orbit uniqueness \citep[\S I.1, p.~84]{Luna}.

The ineffective kernel of \(G\) is
\[
 K=\{(aI,bI,cI):a^n=b^n=c^n=1,\ abc=1\}.
\]
Indeed an identity tensor-product operator preserves every line in
each factor, so its factors are scalar. Put \(\epsilon=(-1)^{n-1}\).
Since \(3\sum_iw_i=1-\epsilon M\) and \(\sum_i b_i=M-1\),
the determinant characters in the two full stabilizers are respectively
\(\eta\) and \(\eta^{-1}\). They are faithful on \(\mu_M\), so
the \(G\)-stabilizers are precisely \(K\).

For any closed tensor orbit, the grading stabilizer of its quotient
point is the determinant-character image of the full product stabilizer.
One inclusion follows by evaluating homogeneous invariants.
Conversely, if a grading scalar \(\lambda\) fixes the quotient point,
choose \(g\in\GL_n^3\) with \(\chi(g)=\lambda\).
The orbit of \(gw\) is closed, since this product group normalizes \(G\).
Closed-orbit uniqueness gives \(gw=hw\) for some \(h\in G\).
Thus \(h^{-1}g\) fixes \(w\) and has character \(\lambda\).
The grading stabilizers of both points are consequently exactly \(\mu_M\).

The free effective case of Luna's slice theorem
\citep[\S III.1, pp.~96--98]{Luna} makes both quotient points smooth
and identifies their tangents with \(V^{\otimes3}/(\mathfrak{sl}_n^3)w\).
The Lie action is injective, so these tangents have dimension
\(n^3-3n^2+3\).
For the chain, the zero-residue ordered triples of weights are exactly
the \(3(n-1)\) permutations of \((i,i,i+1)\), and \((n,n,n)\).
To see this, the least nonzero two-adic valuation must occur twice.
If the third weight is nonzero it has the next valuation and the
opposite sign; if it is zero, the repeated weight must have valuation
\(n-2\). Three repetitions of a nonzero weight cannot sum to zero.
For the second tensor, the equation \(b_i=b_j+b_k\pmod M\)
allows a zero summand, or two equal positive powers of two;
distinct positive powers have two binary digits and sum to less than
\(M\). These are exactly its \(3n-2\) supported triples.
The stabilizer lifts inducing grading \(\zeta\) are respectively
\((D_\zeta,D_\zeta,D_\zeta)\) and
\((E_\zeta,E_\zeta^{-1},E_\zeta^{-1})\).
Their eigenvalues in each factor are distinct, so the fixed Lie
directions are the three diagonal traceless spaces, of total
dimension \(3(n-1)\). Exactness of finite-group invariants gives
fixed quotient tangent dimension
\[
 (3n-2)-3(n-1)=1
\]
at each point. Finite-order fixed schemes are smooth there: average
local parameters to diagonalize their linear terms, and use the
resulting equivariant formal coordinates.

Each one-dimensional grading orbit lies in the fixed scheme, so its
closure is a curve component through the smooth point.
Lemma~\ref{lem-sd-grading-orbit-closure} gives normalized density one.
More explicitly, its restriction algebra is
\(\C[z^s:s\in S]\), where \(S\) is the degree monoid of invariants
nonzero at the point, and \(\gcd S=M\).
The monoid \(S/M\) is cofinite: choose a positive member and a
member in each residue modulo it. Thus the Hilbert series is
\((1-t^M)^{-1}\) minus a polynomial.
Every nonvertex point of this monomial curve lies in the same grading
orbit. If one positive monomial is nonzero, the identities
\((z^a)^b=(z^b)^a\) make all positive monomials nonzero.
The associated multiplicative character extends to the group
completion \(M\Z\), hence is evaluation at a nonzero parameter.

Finally the two tensors are not \(\GL_n^3\)-equivalent.
Every element of the chain stabilizer has projectively equivalent
factor spectra. If its conjugate were the second stabilizer, the
spectra of \(E_\eta\) and \(E_\eta^{-1}\), for primitive \(\eta\),
would therefore be equivalent up to a scalar. The scalar is an
\(M\)-th root, so this would require
\[
 B=\{0,1,2,4,\ldots,M/2\}=h-B\quad\text{in }\Z/M\Z.
\]
The set \(B\) has exactly one odd element. An odd \(h\) would
give \(n-1\) odd elements on the right, impossible for \(n\ge4\).
For even \(h\), the unique odd element must map to itself, forcing
\(h=2\). But then \(M/2\) maps to \(M/2+2\notin B\), since
\(M\ge8\). If \(q_n\) lay in \(Y_n\), it would lie in its nonzero
grading orbit, and closed-orbit uniqueness would make the tensors
product-equivalent. Thus \(Y_n\ne Z_n\).

On each moving character, the tangent exact sequence divides the
ambient determinant by the orbit-tangent determinant. For pullback
\(F\mapsto F\circ g\), a coordinate has the eigenvalue of the
corresponding point direction. The density-one local computation
in Proposition~\ref{prop-sd-fixed-component-pole} therefore gives
\eqref{eq-sd-chain-tensor-local}--\eqref{eq-sd-second-tensor-local}.
Negating the two second-factor adjoint weight lists does not change
their full difference multisets. No total residue is identified in
this step.
\end{proof}

\section{Binary and ternary cubics}
\label{sec-sd-small-ranks}

The classical invariant rings supply the ranks excluded by the chain-cubic
argument and complete Theorem~\ref{thm-sd-modular-families}.

The binary cubic invariant ring is the polynomial ring in the
degree-four discriminant
\citep[Corollary~3 and proof, pp.~32--33; Corollary~7, p.~69]{Ottaviani}.
For ternary cubics, the Aronhold invariants of degrees four and six
freely generate the invariant ring
\citep[p.~589, before (1) and after (3)]{BhargavaShankar}.
In the grading of $f_n$ these descriptions give
\begin{equation}\label{eq-sd-small-classical-series}
 H_1(t)=\frac1{1-t},\qquad
 H_2(t)=\frac1{1-t^2},\qquad
 H_3(t)=\frac1{(1-t^4)(1-t^6)}.
\end{equation}
The first identity follows directly because $\SL_1$ is trivial.
Consequently $\pind(f_1)=\sind(f_1)=\pind(f_2)=\sind(f_2)=0$.
For $f_3$, the odd constituents vanish, while its even constituents,
indexed by $2j$ modulo $12$, are
\[
 F_{2j}(X)=\frac{X}{12}+c_j,\qquad
 (c_0,c_1,c_2,c_3,c_4,c_5)
 =\left(1,-\frac16,\frac23,\frac12,\frac13,\frac16\right).
\]
Indeed, solutions of $4a+6b=2q$ are solutions of $2a+3b=q$;
their number at $q=6u+j$ is $u+1$, except at $j=1$, where it is $u$.
The shift two makes every coefficient nonnegative, whereas
$F_2(2)=0$ excludes every smaller strict saturation shift.
Thus $\pind(f_3)=\sind(f_3)=2$.
The least periods in these three ranks are respectively $1,2,12$:
the displayed series have actual primitive poles of orders $1$,
$2$, and both $4$ and $3$.
In particular, the primitive maximal two-parts required in
Theorem~\ref{thm-sd-modular-families} also hold in ranks two and three.

\section{The cubic residue product}
\label{sec-sd-cubic-product}

The fixed-curve calculation becomes an explicit product after cancellation
of the tangent directions along the group orbit. Put
\[
 M_n=2^{n-1},\quad \zeta_n=e^{2\pi i/M_n},\quad
 w_i=(-2)^i\ (0\le i\le n-2),\quad w_{n-1}=0.
\]
Let $\mathcal E_n$ consist of the triples $\{0,1,k\}$ for
$2\le k<n$, together with $\{0,2,3\}$, and define the multiset
\[
 \mathcal S_n=\{w_0,\ldots,w_{n-2}\}\sqcup
 \{w_i+w_j+w_k:0\le i<j<k<n,\ \{i,j,k\}\notin\mathcal E_n\}.
\]
Repeated weights are retained. The multiset has $\binom n3$
elements, none divisible by $M_n$.

\begin{proposition}[The cubic residue product]
\label{prop-sd-geometric-input}
For $n\ge4$, the Hilbert series $H_n(t)=\sum_{k\ge0}f_n(k)t^k$
is proper rational with root-of-unity poles. It has simple poles at
all primitive $M_n$-th roots. These are its only poles whose orders
have two-part at least $M_n$. The coefficient of
$(1-t/\zeta_n^a)^{-1}$ at a primitive pole is
\begin{equation}\label{eq-sd-residue-product}
 A_n(\zeta_n^a)=\frac1{M_n}
 \prod_{b\in\mathcal S_n}(1-\zeta_n^{a\nu b})^{-1}
 \qquad(a\text{ odd}),
\end{equation}
where $\nu=\gcd(n,3)$. In particular $f_n$ is globally
quasipolynomial.
\end{proposition}

The geometric theorem determines the pole and its order. To calculate
the residue, we subtract the orbit directions from the cubic character;
the resulting virtual character cancels to a multiset of nonzero weights.

\begin{proof}
Proper rationality and global quasipolynomiality are the plethysm case
of \citet[Theorem 1.6.1(b), p.~21]{Mulmuley}.
The assertions about the primitive poles and all other two-parts follow
from Theorem~\ref{thm-sd-cubic-poles}. It remains to calculate their
coefficients.

By Galois conjugation it is enough to take $a=1$. Put
$\eta=\zeta_n^\nu$, $\alpha_i=\eta^{w_i}$, and
$D=\diag(\alpha_0,\ldots,\alpha_{n-1})$. The matrix $D$ fixes the
chain cubic of Proposition~\ref{prop-sd-chain-cubic}, because
$2w_i+w_{i+1}\equiv0\pmod {M_n}$ and $3w_{n-1}=0$.
On its coordinate algebra $\Sym(\Sym^3\C^n)$, $D$ acts through
$\Sym^3\C^n$. If $\gamma=3/\nu$, then
\[
 (\det D)^\gamma=\zeta_n^{3\sum_iw_i}=\zeta_n,
 \qquad 3\sum_iw_i=1-(-2)^{n-1}\equiv1\pmod {M_n}.
\]
Thus $D$ acts on the invariant algebra as the grading element
$\zeta_n$. By Proposition~\ref{prop-sd-chain-cubic}(4), its cotangent
character is $\Sym^3V-(V\otimes V^*-1)$. Removing the one fixed
direction along the grading orbit leaves the conormal character
\begin{equation}\label{eq-sd-conormal-character}
 N^*=\Sym^3V-V\otimes V^*.
\end{equation}

Write $h_j,e_j$ for the complete and elementary symmetric functions
in the $\alpha_i$. The degree-three part of
$\prod_i(1+t\alpha_i)=\prod_i(1-t^2\alpha_i^2)/
\prod_i(1-t\alpha_i)$ gives
$h_3=e_3+h_1\sum_i\alpha_i^2$.
The multiset $\{\alpha_i^2\}$ is obtained from
$\{\alpha_i^{-1}\}$ by replacing $\alpha_0^{-1}$ by $1$:
$\alpha_i^2=\alpha_{i+1}^{-1}$ for $i<n-1$ and
$\alpha_{n-1}=\alpha_{n-2}^2=1$.
Consequently \eqref{eq-sd-conormal-character} is
$e_3+h_1-\alpha_0^{-1}h_1$.
The trivial term $\alpha_{n-1}$ in $h_1$ cancels the term with
$i=0$ in $\alpha_0^{-1}h_1$. For $2\le k<n$, the subtracted
weight $w_k-w_0$ equals the triple weight $w_0+w_1+w_k$.
The remaining subtracted weight $w_1-w_0=-3$ is the weight of
$\{0,2,3\}$: it is $1+4-8$ for $n\ge5$, and
$1+4+0\equiv-3\pmod8$ for $n=4$.
These are distinct indexed triples, and precisely $\mathcal S_n$
remains. Its singleton weights are nonzero modulo $M_n$; in every
triple the least two-adic valuation of a nonzero summand occurs
once, so its weight is also nonzero.

Equation~\eqref{eq-sd-pole-plethysmresidue} now gives the product
for $\lim_{t\to\zeta_n}(1-t^{M_n})H_n(t)$.
Finally,
$\lim_{t\to\zeta_n}(1-t^{M_n})/(1-t/\zeta_n)=M_n$,
so the simple partial-fraction coefficient is that product divided
by $M_n$, as asserted.
\end{proof}

Define
\[
 P_n(a)=\prod_{b\in\mathcal S_n}|1-\zeta_n^{ab}|^{-1},
 \qquad b_n=3^{-1}\pmod {M_n},
\]
and the normalized competing mass
\begin{equation}\label{eq-sd-mass-definition}
 Q_n=\sum_{\substack{a\bmod M_n\text{ odd}\\a\not\equiv\pm b_n}}
             \frac{P_n(a)}{P_n(b_n)}.
\end{equation}
Multiplication by $\nu$ permutes the odd residues. Thus $Q_n$ is
also the total absolute mass outside the selected conjugate pair
in \eqref{eq-sd-residue-product}, divided by the magnitude of one
selected term.

\section{Energy separation and a dominant conjugate pair}
\label{sec-sd-energy}

A second recurrence for the same residue product separates the selected
pair from every other primitive root at once. Its elementary phase
estimate gives a much smaller dimension threshold than an estimate
that treats near and far residues separately.

For a primitive $M_n$-th root $\eta$, put
\[
 c_n(\eta)=\frac1{M_n}\prod_{b\in\mathcal S_n}(1-\eta^b)^{-1},
 \qquad r_n=\frac{M_n+(-1)^n}{3},\qquad
 \eta_n=e^{2\pi i r_n/M_n},\qquad C_n=|c_n(\eta_n)|.
\]
The integer $r_n$ is odd and $3r_n\equiv(-1)^n\pmod {M_n}$.
Thus $\{\eta_n,\overline{\eta_n}\}$ is exactly the selected pair
in \eqref{eq-sd-mass-definition}, and
\[
 Q_n=\sum_{\substack{\eta\text{ primitive }M_n\text{-th}\\
                   \eta\ne\eta_n,\overline{\eta_n}}}
              \frac{|c_n(\eta)|}{C_n}.
\]
For $k\ge4$, let $\mathcal U_k$ be the indexed triples
$\{i,j,l\}\subseteq\{0,\ldots,k-1\}$ that neither contain
$\{0,1\}$ nor equal $\{0,2,3\}$. Define
\[
 t_k=|\mathcal U_k|=\binom k3-k+1,\qquad
 B_k(z)=\prod_{\{i,j,l\}\in\mathcal U_k}
              (1+z^{w_i+w_j+w_l}).
\]
Here all $k$ weights are nonzero. A sum of distinct such weights
has two-adic valuation equal to its smallest index. Consequently
none of these factors vanishes at a primitive $2^{k+1}$-th root:
vanishing would require valuation $k$, whereas that smallest index
is at most $k-3$.

\begin{lemma}[A complex product recurrence]\label{lem-sd-complex-recursion}
For $n\ge6$ and every primitive $M_n$-th root $\eta$,
\[
 c_n(\eta)=\frac14c_{n-1}(\eta^2)B_{n-2}(\eta).
\]
In particular,
$C_n=\frac14 C_{n-1}|B_{n-2}(\eta_n)|$.
\end{lemma}
\begin{proof}
Write $k=n-2$ and $H=w_k=\pm M_n/2$, so $\eta^H=-1$.
Let $D_n(\eta)=\prod_{b\in\mathcal S_n}(1-\eta^b)$.
Its unary factor for $H$ is two. Pair each remaining unary factor
$1-\eta^{w_i}$ with the triple containing $w_i,H,0$; their
product is $1-\eta^{2w_i}$. For each lower pair $i<j$ other
than $(0,1)$, pair the triple containing $H$ with the triple
containing the final zero. Their product is
$1-\eta^{2(w_i+w_j)}$. Since $k\ge4$, the exceptional triple
$\{0,2,3\}$ lies entirely among the lower indices and does not
interfere with these pairings. The remaining factors are exactly
those indexed by $\mathcal U_k$. Thus
\[
 D_n(\eta)B_k(\eta)=2D_{n-1}(\eta^2),
\]
by $(1-x)(1+x)=1-x^2$. All factors cancelled here are nonzero.
The relation $M_n=2M_{n-1}$ gives the stated factor $1/4$.
This calculation preserves complex phases. Finally
$r_n=M_{n-1}-r_{n-1}$, so
$\eta_n^2=\overline{\eta_{n-1}}$; conjugation proves the
assertion for $C_n$.
\end{proof}

For odd $a$ modulo $q=2^{k+1}$, define the nonnegative energy
\[
 E_k(a)=-\log\frac{|B_k(e^{2\pi ia/q})|}{2^{t_k}},
 \qquad E_k^*=E_k(r_{k+2}),
\]
where $\log$ denotes the natural logarithm. Set
\begin{equation}\label{eq-sd-energy-gap}
 \gamma(k)=\frac{3k^2}{32}-\frac{9k}{8}+\frac23.
\end{equation}

\begin{lemma}[Separation of all other phases]\label{lem-sd-energy-separation}
For every $k\ge4$,
\[
 E_k^*<\frac{\pi(k-2)(2k-3)}{216}<\frac{k^2}{32}.
\]
For every odd $a\not\equiv\pm r_{k+2}\pmod {2^{k+1}}$,
\[
 E_k(a)\ge\frac{k^2}{8}-\frac{9k}{8}+\frac94,
 \qquad
 \frac{|B_k(e^{2\pi ia/2^{k+1}})|}{|B_k(\eta_{k+2})|}
       \le e^{-\gamma(k)}.
\]
\end{lemma}
At the selected phase a quadratic bound for the logarithm of cosine
reduces the energy to a sum of squares. For every other phase, the
inverse branches of the doubling recurrence force two phases to be
separated. Pairing triples that differ only at those two indices
produces a quadratic number of definite energy losses.

\begin{proof}
Every $w_i$ is one modulo three. Hence, for a triple sum $s$,
\[
 \left|\cos\frac{\pi r_{k+2}s}{q}\right|
       =\cos\frac{\pi s}{3q}.
\]
The cosine on the right is positive: the three largest weight
magnitudes give $|s|\le7\cdot2^{k-3}$ and therefore
$|\pi s/(3q)|\le7\pi/48<\pi/4$. The function
$\tan x/x$ increases on $(0,\pi/4]$. Indeed the numerator
$x\sec^2x-\tan x$ of its derivative starts at zero and has
derivative $2x\sec^2x\tan x\ge0$. Integration of
$\tan x\le4x/\pi$ gives
\[
 -\log\cos x\le2x^2/\pi\qquad(|x|\le\pi/4).
\]
Put $V=\sum_{i<k}w_i^2=(4^k-1)/3$ and
$U=\sum_{i<k}w_i=(1-(-2)^k)/3$. Counting square and cross terms
over all triples gives
\[
 \sum_{i<j<l}(w_i+w_j+w_l)^2
 =\frac{(k-2)(k-3)}2V+(k-2)U^2.
\]
Since $V/q^2<1/12$ and $U^2/q^2\le1/16$, the energy over
the permitted triples is smaller than
$\pi(k-2)(2k-3)/216$. This is less than $k^2/32$ because
$\pi<22/7<27/8$. The first elementary bound follows, without
a decimal approximation, from
\[
 0<\int_0^1\frac{x^4(1-x)^4}{1+x^2}\,dx=\frac{22}{7}-\pi.
\]
Polynomial division gives the integrand as
$x^6-4x^5+5x^4-4x^2+4-4/(1+x^2)$ and verifies the equality.

We next find two separated phases for every nonselected root.
Let $x_i=aw_i/q\pmod1$, represented in $[0,1)$, so
$x_{i+1}\equiv-2x_i\pmod1$. The last phase is $1/4$ or
$3/4$; conjugating allows us to assume $x_{k-1}=1/4$.
For $y\in[1/4,3/8]$, the two inverse branches are
\[
 F(y)=(1-y)/2\in[5/16,3/8],\qquad
 G(y)=(2-y)/2\in[13/16,7/8].
\]
Every point in the second interval has circular distance at least
$3/8$ from $1/4$. If a $G$ branch occurs while reconstructing
the phases backwards, its first occurrence supplies the required
separated phase. If every branch is $F$, then
\[
 x_0=\frac13+\left(-\frac12\right)^{k-1}
                    \left(\frac14-\frac13\right)
     =\frac{q+(-1)^k}{3q}.
\]
This is the selected residue. Thus a nonselected root has distinct
indices $u,v$, with $v=k-1$, whose phases have circular distance
at least $3/8$.

Remove $u,v,0,1$ from the index set and choose $k-4$ of the
remaining indices. Every pair $j,l$ among them gives the two
triples $\{u,j,l\}$ and $\{v,j,l\}$. No such triple contains
both zero and one, all the indexed triples are distinct, and the
extra excluded triple $\{0,2,3\}$ removes at most one pair.
There are at least
\[
 N_k=\max\left\{0,\binom{k-4}{2}-1\right\}
\]
admissible pairs. For $A=\pi(x_u+x_j+x_l)$ and
$D=\pi(x_v+x_j+x_l)$, the product-to-sum identity gives
\[
 |\cos A\cos D|\le\frac{1+|\cos(A-D)|}{2}
       \le\frac{1+\cos(3\pi/8)}2<\frac34.
\]
The contribution of each pair to $E_k(a)$ consequently exceeds
$\log(4/3)>1/4$; the latter inequality follows by integrating
$1/t>3/4$ on $1\le t<4/3$. All other energies are nonnegative.
For $k\ge6$, this proves
\[
 E_k(a)\ge\frac14\left(\binom{k-4}{2}-1\right)
           =\frac{k^2}{8}-\frac{9k}{8}+\frac94.
\]
At $k=4,5$ the right side is $-1/4$, so the bound is still
valid. Subtracting the upper bound for $E_k^*$ proves the stated,
slightly weaker gap $\gamma(k)$ and the product ratio.
\end{proof}

\begin{proposition}[A dominant pair from dimension 44]
\label{prop-sd-dominant-pair}
For every $n\ge44$,
\[
 Q_n<e^{-10435/96}+4e^{-2851/24}<\frac18.
\]
\end{proposition}
We unroll the affine mass recurrence from dimension fourteen.
The sharper initialization controls its homogeneous term, while
monotonicity of the contraction factors bounds every forcing term by a
geometric series. Exact exponent sums make dimension forty-four a
sufficient starting point for the uniform conclusion.

\begin{proof}
Squaring maps primitive $M_n$-th roots two to one onto primitive
$M_{n-1}$-th roots. The two selected roots have different selected
images. Every nonselected parent thus has two nonselected children,
and each selected parent has exactly one nonselected child.
Lemmas~\ref{lem-sd-complex-recursion} and
\ref{lem-sd-energy-separation} give
\begin{equation}\label{eq-sd-energy-mass-recurrence}
 Q_n\le\alpha_n(Q_{n-1}+1),\qquad
 \alpha_n=2e^{-\gamma(n-2)}\qquad(n\ge6).
\end{equation}
Lemma~\ref{lem-sd-initial-mass} gives the initial bound
$Q_{14}\le H:=2^{1872}$.

We use the rational estimates
\[
 \frac23<\log2<\frac{25}{36}.
\]
Indeed $\log2=2\int_0^{1/3}(1-t^2)^{-1}\,dt$;
the lower bound follows from an integrand greater than one, and
the upper bound follows from
$(1-t^2)^{-1}=1+t^2/(1-t^2)\le1+9t^2/8$.
Now $\gamma(13)=181/96>2\log2$ and
\[
 \gamma(k+1)-\gamma(k)=(6k-33)/32>0\qquad(k\ge6).
\]
Thus $\alpha_j<1/2$ for every $j\ge15$. Exact iteration of
\eqref{eq-sd-energy-mass-recurrence} gives
\[
 Q_n\le H\prod_{j=15}^n\alpha_j+
               \sum_{l=15}^n\prod_{j=l}^n\alpha_j.
\]
The second term is less than $2\alpha_n=4e^{-\gamma(n-2)}$.
Define
\[
 D(n)=\sum_{k=13}^{n-2}\gamma(k)
                   -(1872+n-14)\frac{25}{36}.
\]
The first term is strictly less than $e^{-D(n)}$. Summing
the quadratic polynomial gives
\[
 D(44)=\frac{10435}{96}>8,\qquad
 \gamma(42)=\frac{2851}{24}>8.
\]
Here there are exactly thirty terms, and
$\sum_{k=13}^{42}\gamma(k)=45745/32$.
Moreover $D(n+1)-D(n)=\gamma(n-1)-25/36>0$ for $n\ge44$.
Both terms decrease thereafter, so their sum is less than
$5e^{-8}<5/41<1/8$, using $e^8>1+8+8^2/2=41$.
\end{proof}

\begin{lemma}[The size of a selected residue]\label{lem-sd-amplitude}
For every $n\ge4$,
\begin{equation}\label{eq-sd-amplitude-all-dimensions}
 \log_2 C_n\ge\binom n4-3\binom{n-1}{3}
 -(n-1)(n-2)-\binom n3-(n-1)
 \ge\frac{n^4}{24}-2n^3.
\end{equation}
For every $n\ge6$,
\begin{equation}\label{eq-sd-amplitude-polynomial}
 \log_2 C_n>\Lambda(n):=
 \frac{n^4}{24}-\frac{83n^3}{192}
       +\frac{23n^2}{24}-\frac{19n}{12}-4.
\end{equation}
In particular $C_n>2^{n^4/26}$ for $n\ge135$.
\end{lemma}

The first bound uses just the triples divisible by three. The
complex recurrence gives the sharper quartic polynomial by summing
the much smaller losses at the selected roots.

\begin{proof}
At a selected root $\theta$ one has $\theta^3=\zeta_n$ or
$\zeta_n^{-1}$, which gives the same absolute factors.
For an active triple $i<j<k\le n-2$, its weight is divisible
by three and has magnitude less than $2^{k+1}$.
Its chord is at most $8\cdot2^k/M_n$ and its logarithmic
contribution is at least $n-1-k-3$.
The sum of $n-1-k$ over all these triples is $\binom n4$.
At most $n-2$ are excluded, each costing at most $n-1$;
the total loss of three per triple is at most
$3\binom{n-1}{3}$. Bound each remaining chord by two and
include the normalization $M_n^{-1}$.
This gives the first inequality of
\eqref{eq-sd-amplitude-all-dimensions}.
For the second use
$\binom n4\ge n^4/24-n^3/4$,
$3\binom{n-1}{3}\le n^3/2$, $\binom n3\le n^3/6$,
and $(n-1)(n-2)+(n-1)\le n^2\le n^3/4$.

There are ten factors at $n=5$, so $C_5\ge2^{-14}$.
The complex recurrence and the definition of energy imply
\[
 \log_2 C_n=\log_2 C_5+
   \sum_{k=4}^{n-2}\left(\binom k3-k-1\right)
       -\frac1{\log2}\sum_{k=4}^{n-2}E_k^*.
\]
The first sum is
\[
 \binom{n-1}{4}-\frac{n(n-1)}2+9
 =\frac{n^4}{24}-\frac{5n^3}{12}
       +\frac{23n^2}{24}-\frac{19n}{12}+10.
\]
Lemma~\ref{lem-sd-energy-separation} and $\log2>2/3$ give
\[
 \frac1{\log2}\sum_{k=4}^{n-2}E_k^*
       <\frac3{64}\sum_{k=4}^{n-2}k^2<\frac{n^3}{64}.
\]
Combining the three bounds proves \eqref{eq-sd-amplitude-polynomial}.
For the last assertion, subtract $n^4/26$ from $\Lambda(n)$.
Its leading two terms are
$n^3(n/312-83/192)>0$ for $n\ge135$, since
$192\cdot135-83\cdot312=24$. The remaining expression is
$(23n^2-38n-96)/24>0$ for $n\ge4$.
\end{proof}

\section{From the dominant wave to strict indices}
\label{sec-sd-wave}

The dominant pair can have an arbitrary phase. A short interval
of integers suffices to find a positive value of its wave, and the
geometric exclusion of other poles with maximal two-part then
isolates that wave as a difference of constituent polynomials.

\begin{lemma}[From a dyadic wave to a constituent]
\label{lem-sd-negative-constituent}
Let $a_*=(3\nu)^{-1}\pmod {M_n}$, set
$Z_n=A_n(\zeta_n^{a_*})$, and define
\[
 W_n(x)=\sum_{a\text{ odd}}A_n(\zeta_n^a)\zeta_n^{-ax}.
\]
For $n\ge6$ with $Q_n\le1/4$, every interval $[X,X+8]$
with integral $X$ contains an integer $x$ with $W_n(x)>C_n/4$.
For $n\ge44$, an integer in the same interval satisfies the
stronger bounds
\[
 W_n(x)>C_n/2,\qquad \log_2(2W_n(x))>\Lambda(n).
\]
For any $n\ge4$, if $2W_n(x)>f_n(x)$ at an integer $x\ge0$,
then $\pind(f_n)>x$ and $\sind(f_n)\ge x$.
\end{lemma}
A regular three- or nine-point angle grid finds a positive value
of the dominant conjugate pair within nine consecutive integers.
The competing mass cannot cancel it. A shift by half the full
period then cancels every other pole contribution, expressing
twice this wave as a difference of two constituents; comparison
with the native Hilbert value makes the other constituent negative.

\begin{proof}
By \eqref{eq-sd-residue-product},
$A_n(\zeta_n^a)=c_n(\zeta_n^{a\nu})$. Since
$\nu a_*=3^{-1}$ modulo $M_n$, one has $|Z_n|=C_n$.
Multiplication by $\nu$ permutes the odd residues, and therefore
the absolute mass outside this pair is $C_nQ_n$.

Put $q=3\nu\in\{3,9\}$ and write $qa_*=1+hM_n$.
Then $\gcd(h,q)=1$. For
$\phi=\arg Z_n-2\pi a_*X/M_n$, the $q$ reference angles
$\phi-2\pi hr/q$, $0\le r<q$, form a regular $q$-gon.
Some reference cosine is at least $\cos(\pi/q)\ge1/2$.
The corresponding actual angle
$\phi-2\pi a_*r/M_n$ differs by less than $2\pi/M_n$,
which is at most $\pi/16<1/4$ for $n\ge6$.
Cosine is one-Lipschitz, so this actual cosine exceeds $1/4$.
The conjugate pair contributes more than $C_n/2$ at $x=X+r$,
with $0\le r\le8$. Conjugate terms make the whole wave real.
If $Q_n\le1/4$, the other terms have absolute sum at most
$C_n/4$, proving the first assertion.
For $n\ge44$, use instead
$2\pi/M_n\le2\pi/64<11/112$, so the selected cosine exceeds
$1/2-11/112=45/112>1/3$.
Proposition~\ref{prop-sd-dominant-pair} bounds the other mass
by $C_n/8$. Thus
$W_n(x)>(2/3-1/8)C_n=13C_n/24>C_n/2$.
Lemma~\ref{lem-sd-amplitude} proves the logarithmic assertion.

For the index implication, let $L$ be the least common multiple of
all pole orders. Proposition~\ref{prop-sd-geometric-input} says
that its two-part is $M_n$ and every other pole order divides
$L/2$. Proper partial fractions express the constituents as
$P_r(Y)=\sum_\omega\omega^{-r}p_\omega(Y)$, with constant
$p_\omega$ at the simple primitive $M_n$-th poles.
Shifting $r$ by $L/2$ negates exactly those terms. Hence
\begin{equation}\label{eq-sd-half-period}
 P_r(Y)-P_{r+L/2}(Y)=2W_n(r).
\end{equation}
At $x\equiv r\pmod L$, $P_r(x)=f_n(x)$ and
$W_n(r)=W_n(x)$. The inequality $2W_n(x)>f_n(x)$ makes the
other constituent negative at $x$. If $\pind(f_n)\le x$,
coefficientwise positivity after that translation would make its
value at $x$ nonnegative. If $\sind(f_n)\le x-1$, its value
would be positive by the defining test at the positive integer
$x-\sind(f_n)$. Both conclusions contradict negativity.
The implication holds at every $n\ge4$ independently of a
dominance estimate.
\end{proof}

The wave lemma supplies a negative constituent once its amplitude
exceeds the ambient representation dimension. We compare these two
quantities throughout a nine-integer window just beyond each
claimed threshold. Separate bounded dimension ranges keep the
numerical onset explicit; the large-dimension comparison uses the
quartic logarithmic amplitude against the binomial coefficient bound.

\begin{proof}[Proof of Theorem~\ref{thm-sd-cubic}]
Put $T_1(n)=2^{n/8}$, $T_2(n)=2^{n/4}/(32n)$,
$T(n)=\max(T_1(n),T_2(n))$, and $m=\binom{n+2}{3}$.
Lemma~\ref{lem-sd-negative-constituent}, starting at
$\lfloor T(n)\rfloor+1$, gives an integer
\[
 T(n)<x\le T(n)+9,\qquad 2W_n(x)>C_n.
\]
We show that every integer in this window has ambient dimension
less than $C_n$. Since the target is one-dimensional,
\begin{equation}\label{eq-sd-ambient-dimension}
 f_n(x)\le\binom{m+d-1}{d},\qquad d=nx/\nu\le nx.
\end{equation}

Both thresholds are increasing for real $n\ge44$:
for the second the logarithmic derivative is
$\log2/4-1/n>1/6-1/n>0$.
For $44\le n\le64$, their endpoint values $256$ and $32$
give $x\le265$. The binomial coefficient is less than
$2^{m+d}$, and $m\le n^3/3$ for $n\ge4$.
For any constant $C$, the derivative of
$(\Lambda(n)-n^3/3-Cn)/n$ is
\[
 \frac{n(4n-49)}{32}+\frac{23}{24}+\frac4{n^2}>0
 \qquad(n\ge44).
\]
At the first endpoint,
\[
 \Lambda(44)-\frac{44^3}{3}-265\cdot44
      =\frac{243220}{3}>0.
\]
Hence $\log_2\binom{m+d-1}{d}<\Lambda(n)<\log_2C_n$
throughout this interval.

For $64\le n\le96$, the endpoint values are
$4096$ and $16384/3$, giving
$x\le16411/3<5471$. The same increasing quotient, now with
$C=5471$, and
\[
 \Lambda(64)-\frac{64^3}{3}-5471\cdot64
      =\frac{456068}{3}>0
\]
prove the ambient comparison on the second interval.

For $n\ge96$, the ratio $T_2/T_1=2^{n/8}/(32n)$ is
at least its initial value $4/3$ and increases, since its
logarithmic derivative exceeds $1/12-1/n$.
Thus $T(n)=T_2(n)$.
Put $P_0(n)=m+9n=(n^3+3n^2+56n)/6$.
Its nonnegative coefficients imply $nP_0'(n)\le3P_0(n)$.
The ratio $2^{n/4}/(32P_0(n))$ therefore increases, its
logarithmic derivative being greater than $1/6-3/n$.
The base comparison
$P_0(96)=152960<524288=2^{24}/32$ proves
$m+9n<2^{n/4}/32$ for every $n\ge96$.
Consequently
\[
 m+d\le m+nx\le m+9n+2^{n/4}/32<2^{n/4}/16.
\]
Now $\binom{m+d-1}{d}<(m+d)^{m-1}$, and the exact identity
\[
 \Lambda(n)-(m-1)(n/4-4)
      =\frac{7n^3}{64}+\frac{23n^2}{8}-8>0
\]
proves the ambient comparison on the whole infinite range.
The two finite intervals and this range overlap and cover
all $n\ge44$.
Thus $2W_n(x)>C_n>f_n(x)$.
Lemma~\ref{lem-sd-negative-constituent} gives
$\pind(f_n)>x>T(n)$ and $\sind(f_n)\ge x>T(n)$,
with both inequalities strict even at integral thresholds.
\end{proof}

\section{A cubic rate of decay for the competing mass}
\label{sec-sd-contraction}

The energy gap already proves the strict-index theorem. To obtain a
faster rate of decay for the whole competing mass, we now use a
different factorization that separates near and far residues.

For $n\ge5$, let $J_n(a)$ be the reciprocal product of
$|1-e^{2\pi iab/M_n}|$ over the multiset
\begin{equation}\label{eq-sd-increment-weights}
 \mathcal T_n=\{1\}\sqcup
 \{1+w_j+w_k:2\le j<k<n,\ (j,k)\ne(2,3)\}
 \sqcup\{2+w_k:3\le k<n\}\sqcup\{6\}.
\end{equation}
Cancellation of the scaled copy of $\mathcal S_{n-1}$ gives
\begin{equation}\label{eq-sd-product-recursion}
 P_n(a)=J_n(a)P_{n-1}(-a\bmod M_{n-1}).
\end{equation}
Indeed $w_1,\ldots,w_{n-1}$ are $-2$ times the preceding
weights. All triples with least index at least one belong to
$\mathcal S_n$; the scaled copy of $\mathcal S_{n-1}$ omits
$\{1,2,k\}$ for $3\le k<n$ and $\{1,3,4\}$.
Their weights are $2+w_k$ and $6$, respectively; at $n=5$ the
last equality is $-2-8+0\equiv6\pmod {16}$.
The other extra terms are the singleton $1$ and the triples
$\{0,j,k\}$ with $2\le j<k<n$, apart from $\{0,2,3\}$.
This gives exactly \eqref{eq-sd-increment-weights}, with
$1+(\binom{n-2}{2}-1)+(n-3)+1=\binom{n-1}{2}$ indexed factors.
The equality of the individual roots under the scaling is
$e^{2\pi ia(-2b)/M_n}=e^{2\pi i(-a)b/M_{n-1}}$, proving
\eqref{eq-sd-product-recursion}.

\subsection{Dyadic layers and the far estimate}

At far residues the useful gain comes from many disjoint triples of
phases whose sum is fixed. They cannot all be small on the same
dyadic scale. Counting the resulting missing factors gives a cubic
deficit in the logarithm of the residue distance.

\begin{proposition}[The far-increment estimate]\label{prop-sd-far-input}
Let $n\ge5$, let $a$ be odd, and choose
$j\equiv3a\pmod {M_n}$ with $1\le j<M_n$.
Put $J=\min(j,M_n-j)$. Then
\begin{equation}\label{eq-sd-far-increment}
 \log_2\frac{J_n(a)}{J_n(b_n)}
 \le\frac{25}{24}n^2+3n
       -\frac{(\log_2J-8)_+^3}{24}.
\end{equation}
In particular, for $\epsilon>0$, $J\ge2^{\epsilon n}$, and
$n\ge\max\{5,16/\epsilon,2688/\epsilon^3\}$, the ratio is
at most $2^{-\epsilon^3n^3/384}$.
\end{proposition}
Count the factors whose phases fall within each dyadic distance
of an integer. When the residue is far from the selected one,
three phases with a prescribed sum cannot all lie in a small layer.
Disjoint pairs of adjacent indices supply many such exclusions;
summing their losses over the layers gives the cubic deficit.

\begin{proof}
Put $l=n-1$, $M=2^l$, $\theta=a/M$, and
$y_{uv}=\theta(1+w_u+w_v)$ for $2\le u<v<l$.
Distinct subsets of the active dyadic weights have distinct sums
modulo $M$: the difference has a unique least index with
coefficient $1$ or $-1$, of valuation less than $l$.
Multiplication by odd $a$ preserves this property.

In the layer $\|y_{uv}\|<2^{-h}$, $0\le h<l$, put $r=l-h$.
There are $e=(r-2)_+$ early indices $2,\ldots,r-1$ and at
most $\binom e2$ early--early pairs. For each fixed early index,
the mixed numerators are in one class modulo $2^r$ and are
distinct modulo $M$. Their centered representatives lie in the
open interval $(-2^r,2^r)$, which contains at most two
representatives of any class. Thus there are at most $2e$
mixed pairs and at most two late--late pairs. The layer count
is at most $\binom e2+2e+2$, namely $\binom r2+1$ for
$r\ge2$ and two for $r=1$. Summing gives $\binom n3+n$.

When $J>3\cdot2^r$, partition the early indices into adjacent
pairs $(2,3),(4,5),\ldots$. For two such pairs,
\[
 y_{uv}+y_{u+1,v}+y_{u,v+1}=3\theta\pmod1.
\]
The three phases cannot all belong to the layer, because their
sum would have distance less than $3\cdot2^{-h}$ from an
integer. At least one of the four cross factors is therefore
missing. Different pairs of adjacent pairs use disjoint cross
factors, and the omitted pair $(2,3)$ is internal.
The layer bound loses at least
$\binom{\lfloor(r-2)_+/2\rfloor}{2}$.
For $K=(\lfloor\log_2J\rfloor-2)_+$ the condition holds
at every $1\le r\le K$. For $r\ge6$ the loss is at least
$(r-5)^2/8$, so its sum is at least
$(K-5)_+^3/24\ge(\log_2J-8)_+^3/24$.

The remaining factors form exactly the two families
\[
 \{c\}\sqcup\{c+w_k:2\le k<l\},\qquad c=1,2.
\]
Each has at most $(r-2)_++2$ members in a layer and total
layer count at most $\binom n2+1$. For any nonzero dyadic phase,
\[
 \log_2|1-e^{2\pi iy}|^{-1}
 \le-\log_2\|y\|-2
 \le\sum_{h=0}^{l-1}\mathbf1_{\{\|y\|<2^{-h}\}}-2.
\]
Add the omitted bulk factor only to these nonnegative layer
counts, and subtract two for each of the actual
$\binom{n-1}{2}$ factors. This proves
\begin{equation}\label{eq-sd-increment-absolute-upper}
 \log_2J_n(a)\le\binom n3+3n
                     -\frac{(\log_2J-8)_+^3}{24}.
\end{equation}

For the selected increment put $\alpha=13/12$.
The integer inequality $44^{12}<2^{13}21^{12}$ and
$\pi<22/7$ give $2\pi/3<2^\alpha$.
A divisible bulk weight with largest index $k$ and other
index $u$ has selected chord at most
\[
 2^\alpha\frac{2^k}{M}(1+2^{u-k}+2^{-k}).
\]
For $2+w_k$ use $1+2^{1-k}$; for the weight six assign
$k=2$ and use $3/2$.
The inequality $\log_2(1+v)\le2v$ follows from
$\log2>1/2$. For bulk corrections,
$\sum_{u=2}^{k-1}2^{u-k}<1$ and
$\sum_{k=3}^{\infty}(k-2)2^{-k}=1/2$ give at most
$2(n-5)+1$. The excluded pair $(2,3)$ removes the only
possible bulk term at index three. The $2+w_k$ corrections
sum to at most one, and that of six is less than one.
Their combined sum is at most $2n$, also for $n=5$, when
the bulk is empty.

The sum of $l-k$ over the $B=(n-1)(n-4)/2$ divisible
factors is
\[
 \binom{n-2}{3}-(n-4)+\binom{n-3}{2}+(n-3)
 =\binom{n-1}{3}-n+4.
\]
Each of the $n-1$ exceptional chords is at most two. Hence
\[
 \log_2J_n(b_n)\ge\binom{n-1}{3}-\frac{13}{12}B-4n+5.
\]
Subtracting this from \eqref{eq-sd-increment-absolute-upper}
gives the quadratic term
$25n^2/24+67n/24-11/6\le25n^2/24+3n$.
For the last assertion this is at most $7n^2$.
The stated lower bounds on $n$ imply
$\log_2J-8\ge\epsilon n/2$ and
$7n^2\le\epsilon^3n^3/384$, proving the conclusion.
\end{proof}

\subsection{Initialization and the selected sibling}

The same layer count bounds every residue before contraction starts.
For the sibling of the selected root, only odd weights change their
chords; their quotient is a product of tangents.

\begin{lemma}[Initial mass]\label{lem-sd-initial-mass}
For every $n\ge5$,
\begin{equation}\label{eq-sd-initial-mass-sharp}
 Q_n\le2^{2n^3/3+10n/3-4}.
\end{equation}
In particular $Q_{14}\le2^{1872}$.
\end{lemma}
Apply the same dyadic layer count to all active triples, pairs,
and singletons to bound an arbitrary residue from above. For the
selected residue, the small divisible chords give a lower bound.
Subtracting these two exponents and counting the residues yields
an explicit starting value for the later contraction.

\begin{proof}
Apply the layers in the preceding proof to active indices
$0,\ldots,n-2$. In a layer with $r=l-h$, fix the subset
of early indices. At most two choices of the late subset
can have a centered representative in $(-2^r,2^r)$,
because their residues modulo $2^r$ agree and their full
residues are distinct.
Thus active triples have count at most
$\binom r3+2\binom r2+2r+2$, and active pairs at most
$\binom r2+2r+2$. Active singletons have count at most $r$:
a nonzero late multiple of $2^r$ cannot lie in that open
interval. These account for triples with or without the
zero weight and for all singleton factors.
Adding the omitted weights only to the nonnegative layer
counts, and subtracting two for the actual $\binom n3$
factors, gives
\[
 \log_2P_n(a)\le U(n):=
 \binom n4+\binom n3+5\binom n2+4(n-1).
\]

Every active triple $i<j<k\le n-2$ has weight divisible by
three and magnitude less than $2^{k+1}$. Its selected chord
is at most $8\cdot2^k/M_n$.
The sum of $n-1-k$ over all these triples is $\binom n4$.
Removing $(0,1,k)$ for $2\le k\le n-2$ and $(0,2,3)$
removes the total lower-bound contribution
\[
 \frac{(n-3)(n-8)}2+(n-7)
\]
to the sum of $n-1-k-3$.
There remain $\binom{n-1}{3}-n+2$ active triples.
Bound every other chord by two. Since there are
$\binom n3$ actual factors, this yields
\begin{align*}
 \log_2P_n(b_n)&\ge V(n):=
 \binom n4-2\binom{n-1}{3}-\binom n3
                   -\frac{n^2}{2}+\frac{7n}{2}-3\\
 &=\frac{n^4}{24}-\frac{3n^3}{4}
                    +\frac{59n^2}{24}-\frac{3n}{4}-1.
\end{align*}
There are fewer than $2^{n-1}$ summands in $Q_n$.
Their sum is at most $2^{n-1+U(n)-V(n)}$, whose exponent
is exactly $2n^3/3+10n/3-4$.
\end{proof}

\begin{lemma}[The selected sibling]\label{lem-sd-sibling}
For $n\ge5$, put
$\delta_n=P_n(b_n+M_n/2)/P_n(b_n)$. Then
\[
 \delta_n\le2^{-n^3/6+4n^2-107n/6+19},
 \qquad \delta_n\le2^{-n^3/12}\quad(n\ge48).
\]
If the two children of every nonselected parent satisfy
$J_n(a)+J_n(a+M_n/2)\le\rho J_n(b_n)$ for a fixed
$0<\rho<1$ and all $n\ge n_0$, then
$Q_n\le\rho Q_{n-1}+2\delta_n$ and $Q_n\to0$.
\end{lemma}
The two children share the smaller-rank product, and their even
weights cancel in the ratio. Their odd weights leave a product of
tangents, most of which are small. Grouping all residues by their
parent then turns this sibling estimate and the assumed contraction
into the recurrence for the full competing mass.

\begin{proof}
The two siblings have the same smaller factor in
\eqref{eq-sd-product-recursion}, and all even weights give
the same chord. Therefore
\[
 \delta_n=\prod_{b\in\mathcal O_n}
           |\tan(\pi b_nb/M_n)|,
 \quad
 \mathcal O_n=\{1\}\sqcup
 \{1+w_j+w_k:2\le j<k<n,\ (j,k)\ne(2,3)\}.
\]
The bulk odd weights with $k\le n-2$ number
$B_0=\binom{n-3}{2}-1$. They are divisible by three and
have magnitude less than $2^{k+1}\le M_n$. Since
$3b_n\equiv1$, the corresponding tangent is at most
$2\pi|b|/(3M_n)\le8\cdot2^k/M_n$; use
$|\sin u|\le|u|$ and $\cos u\ge1/2$ for
$|u|\le\pi/3$. The sum of $n-1-k$ is
$\binom{n-2}{3}-(n-4)$.
The other $n-2$ odd factors are at most $M_n/2$:
their cosine is at least $\sin(\pi/M_n)\ge2/M_n$.
It follows that
\[
 \log_2\delta_n\le3B_0-\binom{n-2}{3}
                          +(n-4)+(n-2)^2
 =-\frac{n^3}{6}+4n^2-\frac{107n}{6}+19.
\]
Subtracting $-n^3/12$ and expanding at $n=48$ gives
negative coefficients, so the second bound follows.

Group odd residues by reduction modulo $M_{n-1}$ in
\eqref{eq-sd-product-recursion}.
The two selected parents contribute $2\delta_n$ outside
the selected pair. Every other parent contributes at most
$\rho$ times its normalized mass. This proves the recurrence.
For any $\varepsilon>0$, the forcing is eventually at most
$(1-\rho)\varepsilon$; iteration then gives
$\limsup Q_n\le\varepsilon$, proving convergence to zero.
\end{proof}

\subsection{Near and far increments}

The difficult residues are close to a third root of unity. The
following estimate separates their factors according to dyadic
index distance; most factors then cost a constant, rather than a
quantity proportional to $n$.

\begin{lemma}[Near the selected residues]\label{lem-sd-near}
If $n\ge1400$ and $j$ is odd with $3\le j\le2^{n/5}$, then
\[
 \log_2\frac{J_n(j3^{-1})}{J_n(b_n)}\le-\frac{n^2}{5},
\]
where inverses and arguments are taken modulo $M_n$.
\end{lemma}

Separate the factors by their largest dyadic index and by whether
their weights are divisible by three. Low bulk factors give the
main negative logarithmic term. Among the high bulk factors, widely
separated indices have only a constant cost; only the comparatively
few close pairs need the crude bound depending on the dimension.
This distinction prevents the error from consuming the main gain.

\begin{proof}
Put $l=n-1$, $t=\log_2j$ and $R=\lceil\log_2(16j)\rceil$.
Then $R\ge6$, $R\le t+5\le n/5+5$, and $j2^{-R}\le1/16$.
Separate the increment multiset into
\begin{align*}
 \mathcal B={}&
 \{1+w_u+w_v:2\le u<v\le l-1,\ (u,v)\ne(2,3)\}\
 &\sqcup\{2+w_v:2\le v\le l-1\},\\
 \mathcal F={}&\{1,2\}\sqcup\{1+w_v:2\le v\le l-1\}.
\end{align*}
Every weight of $\mathcal B$ is divisible by three, and no weight
of $\mathcal F$ is. For largest index $v$, put $q=l-v$;
assign $v=0,1$ to the weights $1,2$. The exceptional weights in
$\mathcal F$ have the levels $q=1,\ldots,l$ exactly once.
Bulk weights have modulus at most $2^{v+1}$, and exceptional
weights have modulus between $2^{v-1}$ and $3\cdot2^{v-1}$.
We use
\begin{equation}\label{eq-sd-chord}
 4\|x\|_{\R/\Z}\le|1-e^{2\pi ix}|\le2,
 \qquad |1-e^{2\pi ix}|\le2\pi|x|.
\end{equation}
A factor is low if $q>R$, and high otherwise. A high largest index
satisfies $v\ge l-R\ge R+2$ throughout the stated range.

Write $a_j=j3^{-1}\pmod {M_n}$. The root
$e^{2\pi ia_j/M_n}$ is $\omega e^{2\pi ij/(3M_n)}$ for a
cube root $\omega$, with $\omega=1$ exactly when $3\mid j$.
For bulk weights this cube root disappears.

\emph{Low bulk factors.}
For a bulk weight $b$ of level $q>R$, let $x=b/(3M_n)$.
Then $|x|\le(2/3)2^{-q}$ and $|jx|\le1/48$.
The Taylor bounds for sine give
\[
 \log_2\frac{|1-e^{2\pi ix}|}{|1-e^{2\pi ijx}|}
 \le-t+16j^2 4^{-q}.
\]
For example, $\sin(\pi y)/(\pi y)\ge1-\pi^2y^2/6$
for $|y|\le1/48$, and
$-\log_2(1-\pi^2y^2/6)\le4y^2$ there; this is smaller
than the stated error. There are at most $n$ bulk factors of each
level, so their total error is at most
\[
 16nj^2\sum_{q>R}4^{-q}
 =\frac{16}{3}nj^2 4^{-R}\le n/48<n.
\]
Writing $K=n-R-2$, the number of low bulk factors is
$\binom K2-1$: there are $\binom{K-1}{2}-1$ pairs and
$K-1$ weights $2+w_v$.

\emph{High bulk factors with separated indices.}
For $b=1+w_u+w_v$ with $v-u\ge R$, the main phase
$jw_v/(3M_n)$ has odd numerator over $3\cdot2^q$.
Its distance to an integer is therefore at least
$1/(3\cdot2^q)$. The remaining phase has modulus at most
\[
 \frac{j(1+2^u)}{3M_n}\le\frac5{192}2^{-q}.
\]
By \eqref{eq-sd-chord} the target chord is at least $2^{-q}$.
The reference chord is at most $(4\pi/3)2^{-q}<8\cdot2^{-q}$.
Thus this factor contributes at most $3$ to the base-two logarithm
of the ratio. The same estimate holds for a high weight $2+w_v$;
its perturbation is smaller since $v\ge R+2$.

\emph{High bulk factors with close indices.}
There are at most $R(R-1)$ pairs with $q\le R$ and $v-u<R$.
For each, $b/3$ is odd, so the target chord is at least $4/M_n$.
The reference chord is at most $2$, giving logarithmic ratio at
most $n-2$. If $H$ is the total number of high bulk factors, then
$H\le nR$. Combining the close and separated estimates gives
\[
 3H+(n-5)R(R-1)\le nR^2+2nR.
\]
The improvement is that only the close pairs pay the $n-2$ bound.

\emph{Exceptional factors.}
For a low exceptional factor, if $3\mid j$ its target phase has
modulus between $(j/6)2^{-q}$ and $1/64$. Its reference-to-target
ratio is at most $(3/j)2^q\le2^q$. If $3\nmid j$, its
nontrivial cube-root phase is perturbed by at most $1/64$; the
target chord exceeds one and the ratio is below two, again at most
$2^q$.

For a high exceptional weight $b=1+w_v$, write its phase as
\[
 \frac{\kappa b}{3}+\frac{jw_v}{3M_n}+\frac j{3M_n},
 \qquad \kappa\in\{0,1,2\}.
\]
The first two terms have odd numerator over $3\cdot2^q$, while
the last is at most $1/(192\cdot2^q)$. Thus the target chord is
at least $2^{-q}$ and the ratio at most $2^{q+1}$. Summing the
levels gives exceptional logarithmic contribution at most
$n(n-1)/2+R$.

Together these estimates yield
\begin{equation}\label{eq-sd-near-total}
 \log_2\frac{J_n(a_j)}{J_n(b_n)}
 \le-\left(\binom{n-R-2}{2}-1\right)t
       +n+nR^2+2nR+\frac{n(n-1)}2+R.
\end{equation}
Expand the binomial, discard the negative remaining terms and use
$R\le t+5$. The right side is at most
\[
 U_n(t)=-\frac{t-1}{2}n^2
       +n\left(2t^2+\frac{39}{2}t+36\right)+t+5.
\]
This is convex in $t$, and $3/2<t\le n/5$. At the two endpoints,
\begin{align*}
 U_n(3/2)+n^2/5&=-n^2/20+279n/4+13/2,\\
 U_n(n/5)+n^2/5&=-n^3/50+23n^2/5+181n/5+5.
\end{align*}
Both are negative for all $n\ge1400$: expansion in $n-1400$
has every coefficient negative, with constant terms $-687/2$
and $-45{,}813{,}315$. Convexity proves the lemma.
\end{proof}

\begin{lemma}[Contraction from dimension $3900$]
\label{lem-sd-all-increments}
For $n\ge n_0:=3900$ and every odd
$a\not\equiv\pm b_n\pmod {M_n}$,
\[
 J_n(a)/J_n(b_n)\le2^{-n^2/5}.
\]
\end{lemma}
\begin{proof}
By conjugation use $J\ge3$ from Proposition~\ref{prop-sd-far-input}.
If $J\le2^{n/5}$, apply Lemma~\ref{lem-sd-near}.
Otherwise the far estimate is at most $-n^2/5$ whenever
\[
 (n-40)^3-3725n^2-9000n
 =n^3-3845n^2-4200n-64000\ge0.
\]
Writing $u=n-3900$, the last polynomial becomes
$820{,}106{,}000+15{,}634{,}800u+7855u^2+u^3$.
Every coefficient is positive, proving the claim for all $n\ge3900$.
\end{proof}

\subsection{Initialization and the accumulated rate}

The forcing terms enter at different dimensions. Keeping the
contraction after each of them gives a cubic exponential rate for
the entire competing mass.

\begin{lemma}[The increment mass recurrence]\label{lem-sd-increment-mass}
For every $n\ge3900$,
\[
 Q_n\le\alpha_nQ_{n-1}+2\delta_n,
 \qquad \alpha_n=2^{1-n^2/5},
\]
where $\delta_n$ is the sibling ratio of
Lemma~\ref{lem-sd-sibling}.
\end{lemma}
\begin{proof}
Group residues by reduction modulo $M_{n-1}$ in
\eqref{eq-sd-product-recursion}. The two selected parents contribute
$2\delta_n$ outside the selected pair. Every other parent has two
nonselected children, each controlled by
Lemma~\ref{lem-sd-all-increments}. Summing their normalized
contributions proves the recurrence.
\end{proof}

\begin{proposition}[A cubic rate for the full competing mass]
\label{prop-sd-mass-rate}
For every $n\ge10{,}000$,
\[
 Q_n<5\cdot2^{-n^3/48}<2^{3-n^3/48}
       \le2^{n-n^3/50}.
\]
In particular the full competing mass is
$2^{-\Omega(n^3)}$ relative to either selected residue.
\end{proposition}

The initial residue estimate controls the homogeneous part of the
recurrence. For each later forcing term, the subsequent contraction
is faster than the target cubic rate. Keeping those contractions
bounds their entire sum by the same rate.

\begin{proof}
Put $r=3899$ and $\rho_n=2^{-n^3/48}$, and iterate
Lemma~\ref{lem-sd-increment-mass} from $Q_r$.
By Lemma~\ref{lem-sd-initial-mass} and
$\sum_{k=r+1}^{n}k^2\ge(n^3-r^3)/3$, the homogeneous term
is at most $2^{C+n-n^3/15}$, where
\[
 C=\frac{11}{15}r^3+\frac73r-4
   =\frac{652{,}007{,}335{,}094}{15}.
\]
Its exponent is below $-n^3/48$ by
$11n^3/240-n-C$. At $n=10{,}000$ this reserve is
$11{,}830{,}838{,}302/5>0$, and its derivative
$11n^2/80-1$ is positive thereafter. Thus the homogeneous
term is strictly smaller than $\rho_n$ throughout that range.

For the forcing terms, if $\alpha_n=2^{1-n^2/5}$, then
\[
 \log_2\frac{\alpha_n\rho_{n-1}}{\rho_n}
 =\frac{49}{48}-\frac{11n^2}{80}-\frac n{16}
 \le-\frac{100{,}397{,}651}{48}<-1
 \qquad(n\ge3900).
\]
The quadratic is decreasing for positive $n$. Also
$\delta_n\le2^{-n^3/12}\le\rho_n$ by
Lemma~\ref{lem-sd-sibling}.
The forcing sum starts at zero at dimension $r$.
If it is at most $4\rho_{n-1}$, its next value is at most
$4\alpha_n\rho_{n-1}+2\delta_n\le4\rho_n$.
Induction bounds the whole forcing sum by $4\rho_n$.
Together with the homogeneous term this gives $Q_n<5\rho_n$.
The final displayed comparison follows from
$n-3+n^3/1200\ge0$.
\end{proof}

\section{Positive initial coefficients with large strict indices}
\label{sec-sd-positive-initial}

An off-residue obstruction need not be accompanied by a zero at the
initial input. We prove a uniform, quantitative supply of positive
actual coefficients and then combine it with the residue estimates.
The construction below uses two explicitly labelled families of
squarefree cubic monomials. Their scalar moment matrix controls the
phase of a compact-group average, while their labels give quantitative
rigidity. The degree bound is deliberately generous; no optimality
is asserted.

\subsection{An explicit cubic and every admissible large degree}

Give \(V=\C^n\) its usual Hermitian structure, linear in the first
argument, and identify \(W=\Sym^3V\) with the symmetric subspace of
\(V^{\otimes3}\). Indices on the orthonormal basis \(e_i\) lie in
\(\Z/n\Z\), represented by \(0,\ldots,n-1\).
For a three-element set \(E=\{i_1,i_2,i_3\}\), put
\[
 v_E=\frac1{\sqrt6}\sum_{\sigma\in S_3}
 e_{i_{\sigma(1)}}\otimes e_{i_{\sigma(2)}}\otimes e_{i_{\sigma(3)}}.
\]
For \(0\le i<n\), define the two families, with all entries reduced
modulo \(n\), by
\begin{equation}\label{eq-sd-positive-edges}
 E_i=\{i,i+1,i+3\},\qquad E_{n+i}=\{i,i+4,i+16\}.
\end{equation}
Set
\[
 \varepsilon=n^{-20},\quad L=100n^2,\quad
 \eta_j=e^{2\pi i j/L},\quad
 \mathcal F_0=\sum_i e_i^{\otimes3},\quad
 E=\sum_{j=0}^{2n-1}\eta_jv_{E_j},\quad
 \mathcal F=\mathcal F_0+\varepsilon E .
\]

\begin{theorem}\label{thm-sd-positive-every-degree}
Let \(n\ge33\) and \(d\ge(10n)^{200}\) be integers with \(n\mid3d\).
Writing \(N=\|\mathcal F\|^2=n(1+2n^{-40})\), the homogeneous
polynomial
\[
 \mathcal P_d(X)=\int_{\mathrm{SU}_n}
       \langle U^{\otimes3}X,\mathcal F\rangle^d\,d\mu(U)
\]
is \(\SL_n(\C)\)-invariant and satisfies
\begin{equation}\label{eq-sd-positive-value}
 \mathcal P_d(\mathcal F)>
       \frac{N^d}{4(300\sqrt{nd})^{2n^2}}>0 .
\end{equation}
Here \(\mu\) is Haar probability measure. Consequently, with
\(\nu=\gcd(n,3)\),
\[
 f_n(s)>0\qquad
 \left(s\ge \nu\,10^{200}n^{199}\right).
\]
\end{theorem}

We use the classical existence and invariance of compact Haar
probability, for which see
\citet[Section~1, pp.~106--107]{vonNeumann}.
The quantitative estimates in the theorem are proved next.
Matrix norms without a subscript are Frobenius norms; tensor norms
are the induced Hilbert norms.

\begin{lemma}\label{lem-sd-positive-moment}
For \(n\ge33\), any two edges in
\eqref{eq-sd-positive-edges} share at most one vertex, and every
vertex lies in six edges. The one-factor density matrix of
\(\mathcal F\) is
\[
 \rho_{ab}=\sum_{j,k}\mathcal F_{ajk}
                      \overline{\mathcal F_{bjk}}
          =(1+2\varepsilon^2)\delta_{ab}.
\]
In particular \(N=n(1+2\varepsilon^2)\le2n\). If \(H\) is
traceless Hermitian and
\[
 B=H\otimes I\otimes I+I\otimes H\otimes I+I\otimes I\otimes H,
\]
then
\begin{equation}\label{eq-sd-positive-first-moment}
 \langle B\mathcal F,\mathcal F\rangle=0,\qquad
 \|B\|_{\mathrm{op}}\le3\|H\|.
\end{equation}
\end{lemma}

\begin{proof}
The twelve possible ordered pair differences are
\(\pm1,\pm2,\pm3,\pm4,\pm12,\pm16\). They are distinct modulo
\(n\), because the sum of any two positive entries is at most
\(32<n\). An ordered pair determines the family, its two positions
in the template and its translate. Thus no pair occurs twice.
Each vertex occurs in three translates of each family.
The displayed cube and edge vectors are distinct orthogonal unit
vectors, so \(\|\mathcal F_0\|^2=n\) and \(\|E\|^2=2n\).

A cube contributes one to its diagonal density entry. An edge
contributes \(\varepsilon^2/3\) at each of its three vertices:
the other two coordinates can be ordered in two ways, each with
squared coefficient \(\varepsilon^2/6\).
Cube--edge cross terms vanish. An off-diagonal edge--edge term
would require two shared vertices. This proves the density formula.
By symmetry in the tensor factors,
\(\langle B\mathcal F,\mathcal F\rangle=3\tr(H\rho)=0\).
The operator-norm bound follows from the triangle inequality and
\(\|H\|_{\mathrm{op}}\le\|H\|\).
\end{proof}

\begin{lemma}[Quantitative projective rigidity]
\label{lem-sd-positive-rigidity}
For \(n\ge33\), \(U\in\mathrm{SU}_n\) and \(|z|=1\), put
\(e=\|U^{\otimes3}\mathcal F-z\mathcal F\|\).
If \(e\le n^{-30}\), then
\begin{equation}\label{eq-sd-positive-rigidity}
 \min_{\zeta^n=1}\|U-\zeta I\|\le n^4e .
\end{equation}
\end{lemma}

\paragraph{Proof outline.}
The Fermat part first forces a near symmetry to be close to a monomial
unitary matrix. That estimate alone is too weak: projection onto cubic
weights of type \((2,1)\) improves the error to the size of the original
discrepancy. The separated edge labels then turn approximate preservation
into exact preservation. The two edge families remove the remaining
coordinate phases, and the determinant condition identifies the center.

\begin{proof}
First allow \(U\in\mathrm U_n\). The triangle inequality gives
\[
 \|U^{\otimes3}\mathcal F_0-z\mathcal F_0\|
 \le e+2\varepsilon\sqrt{2n}\le4\varepsilon\sqrt n .
\]
Since \(\langle U^{\otimes3}\mathcal F_0,\mathcal F_0\rangle
=\sum_{i,j}u_{ij}^3\), expansion of the squared norm implies
\[
 n-\sum_{i,j}|u_{ij}|^3\le8n\varepsilon^2.
\]
Let \(r_i=\max_j|u_{ij}|\). Each row has squared norm one, so
\(\sum_j|u_{ij}|^3\le r_i\) and
\(\sum_i(1-r_i)\le8n\varepsilon^2\).
In particular every \(r_i>3/4>1/\sqrt2\).
Two selected maxima cannot be in the same column. Using their
phases defines a monomial unitary matrix \(H\) such that
\begin{equation}\label{eq-sd-positive-monomial}
 q:=\|U-H\|\le4\sqrt n\,\varepsilon<1,\qquad
 q^2=2\sum_i(1-r_i).
\end{equation}

Put \(V=H^*U\) and \(Q=V-I\). Every \(V_{ii}\) is nonnegative
real. With \(q_{\mathrm{off}}^2=\sum_{i\ne j}|V_{ij}|^2\),
unitarity gives
\[
 \sum_i(1-V_{ii})^2
 \le\left(\sum_i(1-V_{ii}^2)\right)^2=q_{\mathrm{off}}^4,
 \qquad q\le\sqrt2\,q_{\mathrm{off}}.
\]
Project onto symmetric weights of type \((2,1)\).
The vector \((H^*)^{\otimes3}z\mathcal F\) has no such component,
so the projected norm of \(V^{\otimes3}\mathcal F\) is at most
\(e\). The linear term from \(\mathcal F_0\) has, in the normalized
weight with two \(i\)'s and one \(j\ne i\), coefficient
\(\sqrt3Q_{ji}\). These weights are distinct, giving norm
\(\sqrt3q_{\mathrm{off}}\).
The quadratic and cubic terms have norm at most
\(\sqrt n(3q^2+q^3)\le4\sqrt n\,q^2\).
The edge term originally has no repeated weight, and unitary
telescoping bounds its change by \(3\varepsilon q\sqrt{2n}\).
It follows that
\[
 \sqrt3q_{\mathrm{off}}
 \le e+4\sqrt n\,q^2+3\varepsilon q\sqrt{2n}
 \le e+40n\varepsilon q_{\mathrm{off}}
 \le e+\tfrac12q_{\mathrm{off}}.
\]
Therefore \(q_{\mathrm{off}}\le e\) and \(q\le2e\).

Write \(He_i=\alpha_i e_{\sigma(i)}\), where \(|\alpha_i|=1\).
Unitary telescoping gives
\[
 \|H^{\otimes3}\mathcal F-z\mathcal F\|
 \le3q\sqrt N+e\le10\sqrt n\,e,
 \qquad |\alpha_i^3-z|\le10\sqrt n\,e .
\]
Choose \(c^3=z\), \(|c|=1\), and the nearest cube root
\(\omega_i\) to \(\alpha_i/c\).
For the nearest angular difference \(|\theta|\le\pi/3\),
\(2|\sin(\theta/2)|\le2|\sin(3\theta/2)|\).
Thus \(|\alpha_i-c\omega_i|\le|\alpha_i^3-z|\).
The monomial unitary \(H_0e_i=c\omega_i e_{\sigma(i)}\) satisfies
\[
 \|H-H_0\|\le10ne,\qquad
 H_0^{\otimes3}\mathcal F_0=z\mathcal F_0,\qquad
 \|H_0^{\otimes3}\mathcal F-z\mathcal F\|\le100n^2e.
\]
Writing \(T=P_\sigma\diag(\omega_i)\), we obtain
\begin{equation}\label{eq-sd-positive-label-error}
 \|T^{\otimes3}E-E\|\le100n^2e/\varepsilon\le100n^{-8}.
\end{equation}

If \(T\) does not preserve the edge set, a coefficient of modulus
one is unmatched. If it sends edge \(j\) to edge \(k\), its
coefficient discrepancy is \(\omega\eta_j-\eta_k\), \(\omega^3=1\).
For \(j\ne k\) and \(\omega=1\), its modulus is at least \(4/L\),
using \(\sin(\pi x)\ge2x\) on \([0,1/2]\).
For \(\omega\ne1\), its angular distance from an integer is at
least \(1/3-2n/L>1/4\), so its modulus is at least one.
Every nonzero discrepancy therefore has modulus at least \(1/L\).
But \(100n^{-8}<1/(100n^2)=1/L\), since \(n^6>10000\).
Equation~\eqref{eq-sd-positive-label-error} forces every labelled
edge to be fixed, with phase product one.
Since \(E_i\cap E_{i-1}=\{i\}\), the permutation \(\sigma\) is
the identity. The remaining equations are
\[
 \omega_i\omega_{i+1}\omega_{i+3}=1,\qquad
 \omega_i\omega_{i+4}\omega_{i+16}=1 .
\]

Write \(\omega_i=e^{2\pi i c_i/3}\), with \(c_i\in\F_3\).
If \(S\) is cyclic shift, these equations are
\[
 P(S)c=Q(S)c=0,\qquad
 P(x)=1+x+x^3,\quad Q(x)=1+x^4+x^{16}.
\]
Over \(\F_3\), \(P=(x-1)(x^2+x+2)\).
The quadratic is irreducible. Its root \(\alpha\) satisfies
\(\alpha^2=2\alpha+1\), \(\alpha^4=-1\), and
\(\alpha^{16}=1\), whence \(Q(\alpha)=1\), while \(Q(1)=0\).
Thus \(\gcd(P,Q)=x-1\), and B\'ezout's identity at \(S\) gives
\((S-I)c=0\). This also works when \(3\mid n\).
Consequently \(H_0=aI\), \(|a|=1\), and
\[
 \|U-aI\|\le12ne.
\]

Now impose \(\det U=1\). Telescoping the product of its unit
eigenvalues gives \(|a^n-1|\le n\|U-aI\|_{\mathrm{op}}\le12n^2e\).
For a nearest \(n\)-th root \(\zeta\), the chord estimate yields
\[
 |a-\zeta|\le\frac2n|a^n-1|\le24ne.
\]
Hence
\(\|U-\zeta I\|\le12ne+24n^{3/2}e\le36n^2e\le n^4e\),
as asserted.
\end{proof}

\paragraph{Proof outline for Theorem~\ref{thm-sd-positive-every-degree}.}
Haar averaging produces an invariant, but its value could cancel.
The scalar moment matrix makes the phase cubic, rather than linear,
in the distance from the center. A neighborhood of radius \(d^{-1/3}\)
therefore has nonnegative real contribution; within it, a smaller
neighborhood of radius \(d^{-1/2}\) contributes a definite positive mass.
Rigidity makes the integral outside the larger neighborhoods exponentially
smaller. The only imported integration result is the classical Haar
invariance cited above; the volume and tail estimates are proved here.

\begin{proof}[Proof of Theorem~\ref{thm-sd-positive-every-degree}]
Put
\[
 k(U)=\frac{\langle U^{\otimes3}\mathcal F,\mathcal F\rangle}{N},
 \qquad \rho(U)=\min_{\zeta^n=1}\|U-\zeta I\|.
\]
Minimizing over \(|z|=1\) gives
\(e^2=2N(1-|k(U)|)\).
If \(e>n^{-30}\), then \(1-|k(U)|>n^{-60}/(4n)\ge n^{-64}\).
Otherwise Lemma~\ref{lem-sd-positive-rigidity} gives
\(1-|k(U)|\ge\rho(U)^2/(4n^9)\ge\rho(U)^2/n^{12}\).
Therefore
\begin{equation}\label{eq-sd-positive-correlation}
 1-|k(U)|\ge\min\{n^{-64},\rho(U)^2/n^{12}\}.
\end{equation}

Integration of the finitely many coefficients of the integrand
defines a homogeneous polynomial \(\mathcal P_d\).
Right Haar invariance makes it \(\mathrm{SU}_n\)-invariant.
Differentiating along \(\mathfrak{su}_n\) and using its complex
span \(\mathfrak{sl}_n(\C)\) shows that the polynomial is killed
by all elementary-matrix vector fields. It is consequently
invariant under their complex one-parameter unipotent groups,
which generate \(\SL_n(\C)\).

Take two radii
\[
 a=\frac1{100d^{1/3}},\qquad b=\frac1{100\sqrt d},
 \qquad b\le a\le\frac1{100n}.
\]
If \(\|U-\zeta I\|\le a\), put \(V=\zeta^{-1}U=e^{iH}\), using
the principal Hermitian logarithm. Eigenvalue chord estimates
give \(\|H\|\le2a\).
Its trace is in \(2\pi\Z\), and
\(|\tr H|\le2\sqrt n\,a<1\), so \(\tr H=0\).
For \(B\) in \eqref{eq-sd-positive-first-moment},
\(V^{\otimes3}|_W=e^{iB}\), \(\|B\|_{\mathrm{op}}\le6a\), and
\(\langle B\mathcal F,\mathcal F\rangle=0\).
The spectral inequalities \(1-\cos x\le x^2/2\) and
\(|\sin x-x|\le |x|^3/6\) yield
\[
 \Re k(V)\ge1-18a^2\ge\tfrac12,\qquad
 |\Im k(V)|\le36a^3,\qquad
 d|\arg k(V)|\le72da^3=\frac{72}{10^6}<\frac1{10}.
\]
The center acts on \(W\) by \(\zeta^3\), and \(n\mid3d\).
Thus \(k(U)^d=k(V)^d\), whose real part is nonnegative on the
union of all the radius-\(a\) central neighborhoods.
On the smaller identity neighborhood \(\|U-I\|\le b\),
Bernoulli's inequality gives
\[
 |k(U)|^d\ge(1-18b^2)^d
       \ge1-\frac{18}{10000}>\frac34.
\]
The cosine of its multiplied phase is also greater than \(3/4\).
In particular \(\Re k(U)^d>1/2\) there.

The Haar measure of this smaller neighborhood has an elementary
lower bound. A maximal \(b\)-separated set in \(\mathrm{SU}_n\)
has at most \((1+2\sqrt n/b)^{2n^2}\le(3\sqrt n/b)^{2n^2}\)
points: disjoint ambient balls of radius \(b/2\) lie in the
Euclidean ball of radius \(\sqrt n+b/2\) in \(\R^{2n^2}\).
Its radius-\(b\) group balls cover the group and have equal Haar
measure, since left multiplication is a Frobenius isometry.
Hence
\[
 \mu\{U:\|U-I\|\le b\}
 \ge(300\sqrt{nd})^{-2n^2}=:v.
\]

Outside the radius-\(a\) central neighborhoods,
\eqref{eq-sd-positive-correlation} and \(d\ge(10n)^{200}\ge n^{78}\)
imply
\[
 |k(U)|^d\le
 \exp\left(-\frac{d^{1/3}}{10^4n^{12}}\right).
\]
Indeed \(a^2/n^{12}\le n^{-64}\).
This upper bound is less than \(v/4\) for every degree in the
theorem. To verify the constants, \(d\ge360000n\) gives
\[
 \log(4/v)
 =\log4+2n^2\log300+n^2\log n+n^2\log d
 \le2n^2\log d .
\]
Also \(\log d\le12d^{1/12}\), whereas
\(d^{1/4}\ge(10n)^{50}>240000n^{14}\). Consequently
\[
 \frac{d^{1/3}}{10^4n^{12}}
 >24n^2d^{1/12}\ge2n^2\log d\ge\log(4/v).
\]
The inner neighborhood contributes real part greater than \(v/2\);
the other central neighborhoods contribute nonnegative real part;
the complement has absolute contribution less than \(v/4\).
Thus \(\Re\int k(U)^d\,d\mu(U)>v/4\).
The integral is real, because
\(k(U^{-1})=\overline{k(U)}\) and Haar measure is inversion
invariant. This proves \eqref{eq-sd-positive-value}.

The nonzero polynomial is an invariant in \((\Sym^d W)^*\).
The invariant spaces of a representation and its dual have equal
dimension, for instance by the Haar projection. In \(\Sym^d W\),
an \(\SL_n\)-invariant has \(\GL_n\)-character \(\det^{3d/n}\),
since scalars act with degree \(3d\).
Taking \(d=ns/\nu\) proves the stated assertion about \(f_n(s)\).
\end{proof}

\begin{corollary}\label{cor-sd-uniform-eventual-positive}
There is an absolute constant \(C>0\) such that
\[
 f_n(s)>0\qquad(n\ge4,\ s\ge Cn^{199}).
\]
The constant is explicit for \(n\ge33\), where one may use
\(C=3\cdot10^{200}\); the assertion about the remaining finite
set of ranks is qualitative.
\end{corollary}

\begin{proof}
For each fixed \(4\le n\le32\), the support
\(S_n=\{s\ge0:f_n(s)>0\}\) is an additive monoid, since the
invariant ring is a domain.
The generic stabilizer and full-ring degree-subgroup results of
\citet[Theorem~2.3, Proposition~2.10, Theorem~3.4 and
Definition~3.6 with its following discussion,
pp.~5--9 of the preprint]{BuergisserIkenmeyer}
give \(\langle S_n\rangle=\Z\) in the native grading used here.
Choose \(a>0\) in \(S_n\). Its image in \(\Z/a\Z\) is an
additive submonoid, hence a subgroup, and must be the whole group.
Choose \(b_r\in S_n\) in every residue and put \(T_n=\max_r b_r\).
Every \(s\ge T_n\) is \(b_r+ka\) with \(k\ge0\), so lies in \(S_n\).
Taking the maximum of \(3\cdot10^{200}\) and the twenty-nine
numbers \(T_n/n^{199}\) proves the claim.
\end{proof}

\subsection{Odd sampling and an explicit positive-input family}

\begin{theorem}\label{thm-sd-odd-sampling-uniform}
Fix \(\epsilon\ge0\) and \(c>0\) with \(\epsilon+c<1/4\).
For all sufficiently large \(n\), uniformly for every integer
\[
 1\le t\le2^{\epsilon n},\qquad \gcd(t,6)=1,
\]
both strict indices of \(s\mapsto f_n(ts)\) exceed \(2^{cn}\).
No assumption on the odd common divisor of \(t\) and a period
of \(f_n\) is required.
\end{theorem}

\paragraph{Proof outline.}
Sampling can cancel poles, so we first transport the exact half-period
identity between constituent polynomials. Oddness preserves its two
opposite classes even when the sample and period have an odd common
divisor. Coprimality with three then lets a short window of arguments
choose a positive phase of the large cubic wave. Its amplitude exceeds
the ambient dimension bound when \(\epsilon+c<1/4\), forcing an
off-residue negative value beyond every proposed small shift.

\begin{proof}
Let \(P\) be the least period of \(f_n\), write its constituents
as \(F_a(X)\), and put \(M=2^{n-1}\).
Theorem~\ref{thm-sd-cubic-poles} and
\eqref{eq-sd-half-period} give \(v_2(P)=n-1\) and
\[
 F_a(X)-F_{a+P/2}(X)=2W_n(a).
\]
Set \(h=\gcd(t,P)\), \(P'=P/h\), and
\(G_a(X)=F_{ta\bmod P}(tX)\).
These are constituents of the sample with valid period \(P'\).
Since \(h\) and \(t/h\) are odd,
\(tP'/2\equiv P/2\pmod P\), and therefore
\begin{equation}\label{eq-sd-sampled-half-period}
 G_a(X)-G_{a+P'/2}(X)=2W_n(ta).
\end{equation}
Using a valid period is enough: refinement merely repeats
constituents, since polynomials agreeing on an infinite
arithmetic progression are equal; any two periods have a common
multiple. No assertion about noncancellation of sampled poles
is needed.

Put \(R=3\nu\in\{3,9\}\), and choose \(a_*\) with
\(Ra_*=\ell M+1\), \(0<a_*<M\).
The integers \(\ell\) and \(\ell t\) are units modulo \(R\).
Let \(Z=A_n(\zeta_n^{a_*})\), as in
Lemma~\ref{lem-sd-negative-constituent}.
Write \(\kappa=\epsilon+c\), \(B=2^{cn}\), and \(A=\lceil B\rceil\).
Among \(a=A+1,\ldots,A+R\), the phases
\(e^{-2\pi i\ell ta/R}\) run through all \(R\)-th roots.
One of them gives
\[
 \Re(Ze^{-2\pi i\ell ta/R})\ge |Z|\cos(\pi/R)\ge |Z|/2 .
\]
The actual phase has the additional factor \(e^{-2\pi i ta/(RM)}\).
Since \(a\le B+10\le11B\), its angle is at most
\[
 \frac{44\pi}{R}\,2^{-(1-\kappa)n},
\]
uniformly in \(t\), and is eventually at most \(1/8\).
Thus \(\Re(Z\zeta_n^{-a_*ta})\ge3|Z|/8\).
Proposition~\ref{prop-sd-dominant-pair} bounds the sum of the
absolute values of every other coefficient by \(|Z|/4\) for all
sufficiently large \(n\). The selected conjugate pair then gives
\begin{equation}\label{eq-sd-sampled-large-wave}
 W_n(ta)\ge |Z|/2,\qquad 2W_n(ta)\ge |Z|.
\end{equation}

For \(m=\binom{n+2}{3}\) and \(d_0=nta/\nu\), the ambient bound is
\[
 f_n(ta)\le(m+d_0)^{m-1},\qquad
 m+d_0\le12n^3\,2^{\kappa n}.
\]
The base-two logarithm of this upper bound, divided by \(n^4\),
is at most
\[
 \frac{m-1}{n^4}
       \bigl(\kappa n+3\log_2 n+\log_2 12\bigr)
       \longrightarrow\frac{\kappa}{6}.
\]
By Lemma~\ref{lem-sd-amplitude},
\(\log_2|Z|\ge n^4/24-2n^3\).
Since \(\kappa/6<1/24\), these estimates give
\(f_n(ta)<|Z|\) for all sufficiently large \(n\), uniformly in
\(t\). Explicitly, with \(\delta=1/24-\kappa/6>0\), choose the
upper limit error at most \(\delta/3\) and \(2/n\le\delta/3\).
This also makes all preceding phase and mass conditions hold
after a single increase of the threshold.

Equations~\eqref{eq-sd-sampled-half-period} and
\eqref{eq-sd-sampled-large-wave} imply
\[
 G_{a+P'/2}(a)=f_n(ta)-2W_n(ta)<0 .
\]
For every integer shift \(0\le u\le A\), the shifted constituent
\(G_{a+P'/2}(X+u)\) is negative at the positive integer \(X=a-u\).
It is a nonzero constituent, so the strict saturation test fails.
Coefficient nonnegativity fails as well. Both indices consequently
exceed \(A\), proving the theorem.
\end{proof}

\begin{corollary}\label{cor-sd-positive-input-large-indices}
For \(n\ge33\), set
\[
 t_n=6\cdot10^{200}n^{199}+1,\qquad
 \lambda_n=(nt_n/\nu),\quad \mu=(3),\quad
 \pi_n=((3t_n/\nu)^n).
\]
The coefficient \(a_{\lambda_n,\mu}^{\pi_n}=f_n(t_n)\), and every
positive stretch \(f_n(t_ns)\), are positive.
For each \(0<c<1/4\), both strict indices of this stretched
function exceed \(2^{cn}\) for all sufficiently large \(n\).
Under explicit binary encoding of partition parts, its input
length is
\[
 N_n=199n\log_2n+O(n),
\]
and both indices have lower bound
\(2^{\Omega(N_n/\log N_n)}\).
\end{corollary}

\begin{proof}
Theorem~\ref{thm-sd-positive-every-degree} applies because
\(t_ns\ge t_n\ge3\cdot10^{200}n^{199}
\ge\nu10^{200}n^{199}\).
For any chosen \(c<1/4\), take \(\epsilon>0\) with
\(\epsilon+c<1/4\). The polynomial \(t_n\) is eventually at most
\(2^{\epsilon n}\), and \(t_n\equiv1\pmod6\), so
Theorem~\ref{thm-sd-odd-sampling-uniform} applies.
The \(n\) parts of \(\pi_n\) each have
\(199\log_2n+O(1)\) bits. The single part of \(\lambda_n\)
has \(200\log_2n+O(1)\) bits, and \(\mu\) has constant length.
Thus \(n=\Theta(N_n/\log N_n)\), giving the final bound.
\end{proof}

The conditions in these arguments have exact tests.
At \(n=32\), the second-family edges \(\{0,4,16\}\) and
\(\{16,20,0\}\) share two vertices and give
\(\rho_{4,20}=\varepsilon^2\eta_{32}\overline{\eta_{48}}/3\ne0\).
At \(n=40\), the period-eight vector
\((1,0,1,2,2,0,2,1)\) over \(\F_3\) is a nonconstant
determinant-one phase solution for the first family alone.
At \(n=36\), repeating \((1,0,0,0)\) gives such a solution for the
second family alone. Both templates are therefore used in the
rigidity proof.
The condition \(n\mid3d\) is necessary by the center.
Finally, the period-five sequence equal to zero on multiples of
five and one elsewhere has genuine nontrivial fifth-root poles,
but its sample at \(5s\) vanishes. The constituent identity
\eqref{eq-sd-sampled-half-period}, rather than a general
noncancellation rule, is what proves the sampling theorem.

\section{Hook oscillation and a tensor coefficient alternative}
\label{sec-sd-tensor-hook-dichotomy}

The cyclic trace in Theorem~\ref{thm-sd-cyclic-trace} connects the
equal-rectangle sequence to a hook invariant ring. We first prove
exponential strict-index bounds for that trace. We then quantify the
remaining obstruction to transferring them to the tensor sequence.
The obstruction is an explicitly defined norm of constituent
coefficients; no upper bound for that norm is assumed.

Throughout this section, \(n\ge4\), \(M=2^{n-1}\),
\(\nu=\gcd(n,3)\), and \(W=\C^n\). Write
\[
 K_n(t)=\sum_{s\ge0}k_n(s)t^s,
 \qquad B_n(t)=\sum_{s\ge0}b_n(s)t^s.
\]
Here \(K_n\) is the tensor invariant Hilbert series, in which
ordinary degree \(ns\) has degree \(s\). The series \(B_n\)
belongs to \(\C[W\oplus S_{(2,1)}W]^{\SL_n}\), with weights
one and three on the two summands and total weight \(ns\)
regraded to \(s\). The trace theorem gives the pointwise identity
\begin{equation}\label{eq-sd-hook-trace-identity}
 k_n(s)=b_n(s)+3u_n(s),\qquad u_n(s)\in\Z_{\ge0}.
\end{equation}

\begin{lemma}[Global constituents in the weighted grading]
\label{lem-sd-hook-global-quasipolynomial}
In the gradings just specified, each of \(k_n\), \(b_n\), and
\(u_n\) is a global quasipolynomial: its constituent formulas hold
at every integer \(s\ge0\), including zero.
\end{lemma}

The issue is the value at zero, which does not follow from eventual
quasipolynomiality. Boutot's quotient theorem and the
Flenner--Watanabe criterion make the Hilbert fractions proper.
Their partial fractions therefore have no polynomial part that
could change finitely many initial values. This argument also
allows the unequal weights one and three in the hook representation.

\begin{proof}
Let \(R\) be either of the two invariant rings. It is a finitely
generated normal domain, and Boutot's theorem gives rational
singularities because it is a reductive quotient of a smooth
affine space \citep[Corollary and proof, p.~66]{Boutot}.
The central scalar matrices force every nonzero graded piece to
have weight divisible by \(n\). Dividing these weights by \(n\)
thus gives a positive integer grading on the same ring, with
\(R_0=\C\). Its dimension \(r\) is positive: the fixed curves in
Theorems~\ref{thm-sd-hook-quotient} and
\ref{thm-sd-two-tensor-curves} give this for the hook and tensor
quotients, respectively.

The Flenner--Watanabe criterion, in the form stated by
\citet[Theorem~5.1, p.~3260]{KuranoSatoSinghWatanabe}, applies to
this positive grading; it does not require generation in degree
one. It says that \(R\) is Cohen--Macaulay and
\[
 a(R):=\max\{j:H^r_{R_+}(R)_j\ne0\}<0.
\]
Choose a homogeneous system of parameters \(f_1,\ldots,f_r\),
of degrees \(d_1,\ldots,d_r>0\), and put
\(A=\C[f_1,\ldots,f_r]\). These parameters form a regular
sequence. Homogeneous lifts of a basis of \(R/(f_1,\ldots,f_r)\),
of degrees \(e_1,\ldots,e_q\ge0\), give a graded free
\(A\)-basis of \(R\): graded Nakayama gives the surjection,
and the Hilbert-series identity for the regular sequence shows
that its kernel has every graded piece zero. Consequently
\[
 H_R(t)=\frac{\sum_{\ell=1}^q t^{e_\ell}}
                  {\prod_{i=1}^r(1-t^{d_i})}.
\]
The top local cohomology of \(A\), computed by the
\v{C}ech complex on the \(f_i\), has a basis consisting of
\(f_1^{-a_1}\cdots f_r^{-a_r}\), with every \(a_i\ge1\).
Its highest degree is \(-\sum_i d_i\). Applying the free
decomposition to this complex gives
\(a(R)=\max_\ell e_\ell-\sum_i d_i\).
Thus the numerator degree is strictly smaller than the
denominator degree.

Every pole of this proper fraction is a root of unity. Each
partial-fraction term \(c(1-t/\lambda)^{-j}\) contributes
\(c\binom{s+j-1}{j-1}\lambda^{-s}\) for every \(s\ge0\).
A common order of the finitely many roots \(\lambda\) therefore
gives constituent polynomials valid at all these integers.
They have rational coefficients by interpolation from the
integer Hilbert values. This proves the assertion for \(k_n\)
and \(b_n\); equation~\eqref{eq-sd-hook-trace-identity} proves
it for \(u_n\). The positive-dimension hypothesis matters:
the constant ring \(\C\) has Hilbert series \(1\), whose
coefficient sequence is not a global quasipolynomial.
\end{proof}

\subsection{Constituents, poles, and the two local products}

For a global quasipolynomial \(f\) of period \(P\), denote its
constituents by \(F_j(X)\), \(j\bmod P\), and set
\begin{equation}\label{eq-sd-hook-fourier-definition}
 p_{f,\lambda}(X)=\frac1P\sum_{j=0}^{P-1}F_j(X)\lambda^j
 \quad(\lambda^P=1).
\end{equation}
Interpolation on the native progression shows that \(F_j\in\Q[X]\)
when \(f\) is integer-valued. Finite Fourier inversion gives
\[
 F_j(X)=\sum_{\lambda^P=1}p_{f,\lambda}(X)\lambda^{-j}.
\]
If \(p_{f,\lambda}\ne0\) has degree \(e\), the generating
series of \(f\) has a pole of order exactly \(e+1\) at
\(t=\lambda\). Indeed,
\[
 \sum_{s\ge0}s^e(t/\lambda)^s
 =\left(x\frac{d}{dx}\right)^e\frac1{1-x},
 \qquad x=t/\lambda,
\]
has leading polar term \(e!/(1-x)^{e+1}\). Lower powers of
\(s\) give smaller pole order, and all other Fourier roots are
regular there. In particular, absence of the pole is equivalent
to \(p_{f,\lambda}=0\).

Refining a period repeats its constituent polynomials: the
polynomials agree on the infinite progression common to their
residue conditions. Thus all strict-index tests are independent
of the chosen valid period. The same argument turns
\eqref{eq-sd-hook-trace-identity} into an identity of constituents
for every common period. Nonzero constituents of an actually
nonnegative quasipolynomial have positive leading coefficient;
all their nonzero derivatives are eventually positive. Taylor's
formula then proves existence of the strict indices used below.

Fix a primitive \(M\)-th root \(\eta\), and put
\[
 z_i=\eta^{(-2)^{i-1}}\ (i<n),\quad z_n=1,
 \qquad \sigma=\sum_{i=0}^{n-2}(-2)^i.
\]
The hook grading root is \(\xi_H=\eta^\sigma\); the cubic
grading root is \(\xi_C=\eta^{3\sigma/\nu}\).
These are the conventions of Theorem~\ref{thm-sd-hook-quotient}
and Proposition~\ref{prop-sd-geometric-input}. They coincide
when \(\nu=3\). Define
\begin{align*}
 L&=\prod_{i<n}(1-z_i),&
 T&=\prod_{i<n}(1-z_i^3),\\
 R&=\prod_{j=2}^{n}(1-z_j/z_1),&
 D&=\prod_{i<j<k}(1-z_i z_j z_k).
\end{align*}
Let \(C_C(\eta)\), \(C_H(\eta)\) be the local coefficients
normalized by \(1-t^M\) at their respective grading roots.
The fixed curves have density one. The corresponding simple-pole
Fourier coefficients are \(C_C/M\), \(C_H/M\).

\begin{proposition}\label{prop-sd-hook-local-products}
All four products are nonzero and
\begin{equation}\label{eq-sd-hook-local-products}
 C_C(\eta)=\frac{R}{LD},\qquad
 C_H(\eta)=\frac{RT}{L^2D^2}
           =C_C(\eta)^2\frac TR.
\end{equation}
\end{proposition}

\paragraph{Proof outline.}
We separate cube, repeated-index and distinct-index weights in
the symmetric cube. The repeated-index product also occurs in
the hook, while each distinct-index weight has multiplicity two
there. The chain recurrence converts the shared product into
adjoint weights and leaves the displayed factors.

\begin{proof}
The exponents of \(z_i\), \(i<n\), have different two-adic
valuations, so the \(z_i\) are distinct. Also
\[
 z_i^2=z_{i+1}^{-1}\quad(i<n),\qquad
 3\sigma=1-(-2)^{n-1}\equiv1\pmod M.
\]
Thus \(L,T,R\ne0\). In a factor of \(D\), the least index
has strictly smaller two-adic valuation than the others, so its
exponent sum is nonzero modulo \(M\); hence \(D\ne0\).

Write \(J=\prod_{i\ne j}(1-z_j/z_i)\) for the moving adjoint
product and
\[
 S=\prod_{\substack{i\ne j\\z_i^2z_j\ne1}}(1-z_i^2z_j).
\]
The fixed repeated-index weights are exactly \((i,i,i+1)\),
\(i<n\). The \(i=n\) factors of \(S\) give \(L\); putting
\(k=i+1\) in the others gives
\[
 S=L\prod_{k=2}^n\prod_{j\ne k-1,k}(1-z_j/z_k).
\]
The missing first adjoint row is \(R\). The remaining omitted
factors are \(1-z_{k-1}/z_k=1-z_{k-1}^3\), whose product is
\(T\). Consequently \(S=LJ/(RT)\).

The moving symmetric-cube product is \(TSD\): the final cube
is fixed, the repeated-index part is \(S\), and the all-distinct
part is \(D\). The usual semistandard-tableau character of
\(S_{(2,1)}W\) gives multiplicity one on each repeated-index
weight, two on each all-distinct weight, and no cube weights
\citep[Chapter~I, Section~7]{Macdonald}. The additional \(W\)
summand contributes \(L\). Thus its moving product is \(LSD^2\).
Dividing \(J\) by these products proves
\eqref{eq-sd-hook-local-products}, with the normalization supplied
by the already proved density-one fixed-curve formulas.
\end{proof}

\subsection{Quantitative hook oscillation}

Let \(a_*=3^{-1}\pmod M\), \(\eta_*=e^{2\pi i a_*/M}\), and
\[
 A_n=\frac{|C_H(\eta_*)|}{M},\qquad
 Q_H=\sum_{\substack{a\bmod M\text{ odd}\\a\ne\pm a_*}}
       \frac{|C_H(e^{2\pi ia/M})|}{|C_H(\eta_*)|}.
\]
The primitive-\(M\) wave is
\[
 W_b(x)=\sum_{\eta\text{ primitive }M}
             \frac{C_H(\eta)}M(\eta^\sigma)^{-x}.
\]

\begin{theorem}\label{thm-sd-hook-oscillation}
For \(n\ge10000\),
\[
 Q_H<\tfrac14,\qquad A_n\ge2^{n^4/12-5n^3}.
\]
Every nine consecutive integer arguments contain \(a\) with
\(2W_b(a)\ge A_n/2\). Moreover,
\[
 \pind(b_n)>2^{n/8},\qquad \sind(b_n)\ge2^{n/8}.
\]
For each fixed \(0<c<1/4\), the analogous bounds with
\(2^{cn}\) hold for all sufficiently large \(n\).
\end{theorem}

\paragraph{Proof outline.}
The extra factor \(T/R\) changes a residue ratio by at most
an exponential in \(n^2\). The cubic remainder already decays
as an exponential in \(n^3\), so the same conjugate pair
dominates. Its hook frequency is the inverse of nine modulo
\(M\), which gives a positive wave in every nine-integer
window. Comparing that wave with the ambient Hilbert function
then produces a negative off-native constituent value.

\begin{proof}
For a nontrivial root \(\omega\) of order \(q\), concavity of
sine gives \(4/q\le|1-\omega|\le2\). The orders of
\(z_i^3\), \(i<n\), are \(2^{n-i}\); every \(z_j/z_1\),
\(j\ge2\), is primitive of order \(M\). Therefore
\begin{equation}\label{eq-sd-hook-distortion}
 2^{-(n-1)(n-2)/2}\le|T/R|\le2^{(n-1)(n-2)}.
\end{equation}
Lemma~\ref{lem-sd-amplitude} implies the weaker bound
\(|C_C(\eta_*)|\ge2^{n^4/24-2n^3}\) for the undivided local
coefficient. Hence
\begin{align*}
 \log_2 A_n
 &\ge n^4/12-4n^3-(n-1)(n-2)/2-(n-1)\\
 &=n^4/12-4n^3-n(n-1)/2\ge n^4/12-5n^3.
\end{align*}
Let \(Q_C\) denote the cubic remainder ratio at the same lift
parameters. The grading reparametrization is bijective, so it
is exactly the ratio bounded in Proposition~\ref{prop-sd-mass-rate}.
For nonnegative numbers, the sum of squares is at most the
square of their sum. Equations~\eqref{eq-sd-hook-local-products}
and \eqref{eq-sd-hook-distortion} give
\[
 Q_H\le2^{3(n-1)(n-2)/2}Q_C^2
 <2^{3(n-1)(n-2)/2+2n-n^3/25}.
\]
The exponent is at most \(2n^2-n^3/25\le-398n^2<-2\)
for \(n\ge10000\), proving the mass bound.

Since \(\sigma\equiv3^{-1}\pmod M\), the selected hook
frequency is \(\xi_*=e^{2\pi i b_*/M}\), where
\(b_*=9^{-1}\pmod M\). Write \(9b_*=\ell M+1\).
Then \(\gcd(\ell,9)=1\). Given a window
\(x_0,\ldots,x_0+8\), absorb \(\xi_*^{-x_0}\) into
\(Z=C_H(\eta_*)/M\). The factors
\(e^{-2\pi i\ell j/9}\), \(0\le j\le8\), run through
all ninth roots, so one gives real part at least \(A_n/2\).
The actual factor also includes \(e^{-2\pi ij/(9M)}\), whose
angular displacement is at most \(16\pi/(9M)<1/8\).
Here \(M\ge128\) and \(\pi<4\), the latter following from
\(\pi/4=\int_0^1(1+x^2)^{-1}\,dx<1\).
The inequality \(|e^{i\theta}-1|\le|\theta|\) gives real part
at least \(3A_n/8\). The selected conjugate pair contributes
at least \(3A_n/4\), and the remainder subtracts less than
\(A_n/4\). Thus \(W_b(a)>A_n/2\), which implies the stated
weaker bound for \(2W_b(a)\).

Choose any common period \(P=2^vQ\) of \(k_n,b_n,u_n\),
with \(Q\) odd. The primitive-\(M\) hook pole forces
\(v\ge n-1\). Set \(h=(M/2)Q\). Every other hook pole
has order dividing \(h\), by Theorem~\ref{thm-sd-hook-quotient}.
The primitive-\(M\) roots change sign under this shift. Their
poles are simple, so, writing \(b_j\) for the constituents,
\begin{equation}\label{eq-sd-hook-constituent-difference}
 b_j(X)-b_{j+h}(X)=2W_b(j).
\end{equation}
The factor \(1/M\) follows as well from
\(1-t^M\sim M(1-t/\xi_H)\) at its simple root.

The hook-plus-vector representation has dimension
\(m_H=(n^3+2n)/3\). Its variable weights are positive,
so for integers \(y\ge0\),
\begin{equation}\label{eq-sd-hook-ambient}
 b_n(y)\le\binom{m_H+ny}{m_H}\le(m_H+ny)^{m_H}.
\end{equation}
We shall use the elementary estimate
\begin{equation}\label{eq-sd-hook-log-bound}
 3\log_2n+4\le n/128\qquad(n\ge8192).
\end{equation}
Indeed, for \(k=\lfloor\log_2n\rfloor\ge13\),
\(k+1\le2^{k-9}\) holds at 13 and propagates by induction.
Thus \(\log_2n<n/512\), while \(4\le n/2048\), and
\(13n/2048\le n/128\).

Put \(B=2^{n/8}\). Choose the indicated \(a\) in
\(\lceil B\rceil+1,\ldots,\lceil B\rceil+9\), so that
\(a\le11B\). Equations~\eqref{eq-sd-hook-ambient} and
\eqref{eq-sd-hook-log-bound}, weakened to \(n/16\), give
\[
 \log_2(m_H+na)^{m_H}
 \le m_H(n/8+3\log_2n+\log_2 12)
 \le n^4/16+n^2/8.
\]
For \(n\ge10000\),
\[
 n^4/12-5n^3-1-(n^4/16+n^2/8)
 =n^4/48-5n^3-n^2/8-1>0.
\]
For example, \(n/48-5\ge1\) already at \(n\ge288\).
Consequently \(b_n(a)<A_n/2\), and
\eqref{eq-sd-hook-constituent-difference} yields
\(b_{a+h}(a)<0\). For every integer shift
\(0\le q\le\lceil B\rceil\), the shifted polynomial has
the same negative value at the positive integer \(a-q\).
Both strict-index tests fail there, proving the claimed bounds.

For fixed \(c<1/4\), replace \(B\) by \(2^{cn}\).
The logarithm of the ambient bound is
\((c/3)n^4+O_c(n^3\log n)\), while
\(\log_2(A_n/2)\ge n^4/12-5n^3-1\).
The strict inequality \(c/3<1/12\) gives the same conclusion
for all sufficiently large \(n\).
\end{proof}

\subsection{High-order fixed loci of the tensor quotient}

Write \(X_n=\Spec\C[W^{\otimes3}]^{\SL_n^3}\), in the native
grading. The following estimate allows repeated eigenvalues and
positive-dimensional stabilizers.

\begin{theorem}\label{thm-sd-tensor-fixed-dimension}
For \(d\ge2\), put
\(r(d)=\min\{r\in\Z_{\ge0}:3^r\ge d^2\}\).
If \(X_n^{\mu_d}\) contains a nonvertex point, then
\(r(d)\le3n-2\) and
\begin{equation}\label{eq-sd-tensor-fixed-dimension}
 \dim X_n^{\mu_d}
 \le\left(n-\frac{r(d)+2}{3}\right)^3+3n^2.
\end{equation}
For every \(n\ge2000\) and \(d\ge M\), the right conclusion
\(\dim X_n^{\mu_d}\le n^3/5\) holds, including the vertex-only
case. More precisely, for \(d\ge M\),
\begin{equation}\label{eq-sd-tensor-fixed-gamma}
 \dim X_n^{\mu_d}\le\gamma n^3+3n^2,
 \qquad \gamma=\left(1-\frac{2}{3\log_2 3}\right)^3.
\end{equation}
\end{theorem}

\paragraph{Proof outline.}
A nonvertex fixed point gives a determinant character on the
support of a closed tensor orbit. Grouping equal eigenvalues
turns this into an integral relation for three lists of
multiplicities. A minor at the actual incidence rank bounds the
character order. The compatible tensor space is then bounded
by its excess multiplicities and three pair sums. Finally a
finite cover by multiplicity and incidence patterns bounds the
entire fixed locus; the numerical eigenvalues add no parameter
dimension to a fixed coordinate subspace.

\begin{proof}
Let \(\zeta\) have order \(d\), and let \(x\ne0\) be fixed
in the quotient. Choose a tensor \(w\) on its closed orbit.
A product-linear transformation of determinant product
\(\zeta\) sends this orbit to the same quotient fiber, and
therefore to the same closed orbit. Composing with an element
of \(\SL_n^3\) gives a stabilizer element of \(w\) with
determinant product \(\zeta\). Its semisimple part still fixes
\(w\) and has the same determinant product. Diagonalize its
three factors; each change of basis may be rescaled to have
determinant one, so the quotient point is preserved.

Denote the distinct eigenvalues by \(\alpha_i\), \(\beta_j\),
\(\theta_k\), with multiplicities \(a_i\), \(b_j\), \(c_k\),
and with \(p,q,r\) entries in the respective lists. Their sums
are all \(n\). Put
\[
 E=\{(i,j,k):\alpha_i\beta_j\theta_k=1\},\qquad
 u=(a_1,\ldots,a_p;b_1,\ldots,b_q;c_1,\ldots,c_r)^t.
\]
Any two indices in \(E\) determine at most one third index.
Let \(A_E\) have one column \(e_i+e_j+e_k\) for each element
of \(E\), with the three coordinate blocks understood.

Since \(x\) is nonvertex, a positive-degree invariant is
nonzero on \(w\). Some monomial in that invariant is nonzero
on \(w\). Invariance under the three diagonal special-linear
tori forces its margin at every individual coordinate in a
factor to be the same positive integer. Dividing by that
integer and grouping the eigenvalue classes gives
\(A_Ev=u\) for a nonnegative rational vector \(v\).
In particular, \(u\) lies in the rational column span.

Let \(\rho=\rank A_E\). Choose \(\rho\) independent columns
and an invertible \(\rho\)-row minor with determinant
\(\Delta\). Cramer's rule gives \(\Delta u\) as an integral
linear combination of those columns on all rows, because the
columns span the original column space. Evaluating the
multiplicative character \((\alpha;\beta;\theta)\) gives
\(\zeta^\Delta=1\); hence \(d\mid\Delta\).
Each minor column has norm at most \(\sqrt3\), so
Gram--Schmidt gives \(\Delta^2\le3^\rho\).
The two differences of block sums are independent row
relations. Therefore
\begin{equation}\label{eq-sd-tensor-compressed-rank}
 r(d)\le\rho\le p+q+r-2\le3n-2.
\end{equation}
This uses the actual rank and does not assume a finite
stabilizer or finite-order individual eigenvalues.

The fixed tensor space for this diagonal element has dimension
\(\sum_Ea_i b_j c_k\). For positive integers \(a,b,c\),
\[
 abc=(a-1)(b-1)(c-1)+(ab+ac+bc-a-b-c+1)
 \le(a-1)(b-1)(c-1)+ab+ac+bc.
\]
Summing the first term over \(E\) is at most
\((n-p)(n-q)(n-r)\). Since every pair occurs at most once,
each of the other three sums is at most \(n^2\).
Arithmetic--geometric mean, with nonnegative factors, and
\eqref{eq-sd-tensor-compressed-rank} imply
\begin{align*}
 \sum_Ea_i b_j c_k
 &\le(n-p)(n-q)(n-r)+3n^2\\
 &\le\left(n-\frac{p+q+r}{3}\right)^3+3n^2\\
 &\le\left(n-\frac{r(d)+2}{3}\right)^3+3n^2.
\end{align*}

To pass from this space to the whole quotient fixed locus,
order the eigenvalue blocks. There are finitely many ordered
multiplicity lists summing to \(n\), and finitely many subsets
\(E\) of each resulting threefold index set. Each pattern
defines one fixed coordinate linear subspace, independently
of the numerical eigenvalues. Retain the patterns occurring
for some lift of a nonvertex \(\mu_d\)-fixed point. Every
such subspace maps into \(X_n^{\mu_d}\), and every nonvertex
fixed point lies in one of these images after the preceding
determinant-one basis changes. The finitely many image closures,
together with the vertex, cover the underlying fixed locus.
Their dimensions are at most the dimensions just bounded.
This proves \eqref{eq-sd-tensor-fixed-dimension}.

Because \(3^5<2^8\), we have \(\log_2 3<8/5\), whence
\(r(M)>5(n-1)/4\). Thus for \(d\ge M\),
\[
 \dim X_n^{\mu_d}<(7n/12)^3+3n^2\le n^3/5
 \quad(n\ge2000),
\]
where
\(1/5-343/1728-3/2000=1/216000>0\).
For the sharper asymptotic estimate, put
\(\alpha=1-2/(3\log_2 3)\) and
\(\beta=2/3-2/(3\log_2 3)>0\). Since
\(r(d)\ge2(n-1)/\log_2 3\), the cubic base is at most
\(\alpha n-\beta\), which is positive and less than
\(\alpha n\). This proves \eqref{eq-sd-tensor-fixed-gamma}.
If no nonvertex point exists, the fixed locus has dimension
zero and all the final bounds remain valid.
\end{proof}

\begin{lemma}\label{lem-sd-pole-order-fixed-dimension}
For a finitely generated connected graded algebra \(R\) and a
root of unity \(\zeta\), the order of its Hilbert-series pole
at \(\zeta\) is at most \(\dim(\Spec R)^\zeta\).
When that dimension is zero, the Hilbert series is regular there.
\end{lemma}

\begin{proof}
Use the fixed-ideal generators and the Koszul identity
\eqref{eq-sd-pole-euler}. The denominator factors there are
nonzero at \(\zeta\), and every homology module is a finite
graded module over the fixed-locus coordinate ring. Split
each such module into degree classes modulo the order of
\(\zeta\), and regrade each class. Its Hilbert series has pole
order at most its support dimension. This bounds every term
of the identity by the fixed-locus dimension, without a
smoothness or uniqueness hypothesis. In dimension zero the
modules are finite dimensional and the numerators are polynomials.
\end{proof}

\subsection{A bound on difference degrees and a coefficient alternative}

Fix any common period \(P=2^vQ\) of \(k_n,b_n,u_n\), with
\(Q\) odd, and set
\begin{equation}\label{eq-sd-tensor-difference-norm}
\begin{aligned}
 h&=(M/2)Q,\qquad \Delta_j(X)=u_{j+h}(X)-u_j(X),\\
 U&=U_\Delta^+(n;P)=
 \max_{j\bmod P}\sum_{a\ge0}\max\{[X^a]\Delta_j,0\}.
\end{aligned}
\end{equation}
This norm is taken on entire constituent polynomials. It does
not restrict \(X\) to the native progression of \(j\).

\begin{proposition}\label{prop-sd-tensor-difference-degree}
For \(n\ge2000\), every nonzero \(\Delta_j\) has degree at
most \(n^3/5-1\). For every \(n\ge4\), the bound
\(\gamma n^3+3n^2-1\) also holds.
\end{proposition}

\paragraph{Proof outline.}
The shift \(h\) annihilates exactly the Fourier terms whose
orders have two-primary part less than \(M\). Every surviving
tensor pole therefore has order bounded by the fixed-locus
theorem. The surviving hook terms are constant Fourier
polynomials, so subtracting the trace introduces no larger
degree.

\begin{proof}
For a \(P\)-th root \(\lambda\) of order \(d=2^ae\),
with \(e\) odd, \(e\mid Q\). Since \(h=2^{n-2}Q\),
\begin{equation}\label{eq-sd-tensor-difference-filter}
 \lambda^{-h}-1=0\quad\Longleftrightarrow\quad
 d\mid h\quad\Longleftrightarrow\quad a\le n-2.
\end{equation}
Thus all surviving roots have order at least \(M\).
Lemma~\ref{lem-sd-pole-order-fixed-dimension} and
Theorem~\ref{thm-sd-tensor-fixed-dimension} bound the degree of
every surviving \(p_{k_n,\lambda}\) by the claimed dimension
bound minus one; absent poles contribute zero. For the hook,
the only surviving poles are the simple primitive-\(M\)
poles, so their Fourier polynomials are constant. Finally,
\[
 p_{\Delta,\lambda}(X)
 =\frac{\lambda^{-h}-1}{3}
       \bigl(p_{k_n,\lambda}(X)-p_{b_n,\lambda}(X)\bigr).
\]
Fourier inversion proves the degree assertion for every
\(\Delta_j\). The dimension bounds exceed one in the stated
ranges, so the constant hook terms satisfy the same bound.
\end{proof}

\begin{theorem}\label{thm-sd-tensor-coefficient-alternative}
For every \(n\ge10000\) and every common period above, either
\begin{equation}\label{eq-sd-tensor-index-branch}
 \pind(k_n)>2^{n/16},\qquad \sind(k_n)\ge2^{n/16},
\end{equation}
or
\begin{equation}\label{eq-sd-tensor-coefficient-branch}
 U_\Delta^+(n;P)\ge2^{(17/240)n^4-6n^3-4}.
\end{equation}
If an additional bound
\(U_\Delta^+(n;P)\le2^{C n^3\log_2(n+2)}\), \(C\ge1\),
holds, then \eqref{eq-sd-tensor-index-branch} follows whenever
\[
 n\ge10000,\qquad C\log_2(n+2)+8\le17n/240.
\]
For each fixed \(0<c<1/12\), the eventual alternative is the
pair of index bounds with \(2^{cn}\), or
\begin{equation}\label{eq-sd-tensor-asymptotic-branch}
 U_\Delta^+(n;P)\ge
 2^{(1/12-\gamma c)n^4-O_c(n^3)}.
\end{equation}
\end{theorem}

\paragraph{Proof outline.}
Choose a large argument where the hook wave is positive. The
trace identity expresses the opposite tensor constituent as
the actual tensor value minus that wave, plus \(3\Delta_j\).
The actual value is smaller than the wave. Either the opposite
constituent is negative, which forces the indices, or the
difference polynomial is large at that argument. Its degree
bound then forces a large positive coefficient norm.

\begin{proof}
For \(x\ge1\), if the degrees of the differences are at most
\(D_0\), definition~\eqref{eq-sd-tensor-difference-norm} gives
\begin{equation}\label{eq-sd-tensor-positive-norm-bound}
 \Delta_j(x)\le Ux^{D_0}.
\end{equation}
Equations~\eqref{eq-sd-hook-trace-identity} and
\eqref{eq-sd-hook-constituent-difference} yield
\begin{equation}\label{eq-sd-tensor-opposite-constituent}
 k_{j+h}(X)=k_j(X)-2W_b(j)+3\Delta_j(X).
\end{equation}
Put \(B=2^{n/16}\), and choose \(a\) in the nine integers
after \(\lceil B\rceil\) with \(2W_b(a)\ge A_n/2\).
Then \(a\le B+10\le16B\). The ordinary tensor polynomial
ring has \(n^3\) variables, so
\[
 k_n(a)\le\binom{n^3+na}{n^3}\le(n^3+na)^{n^3}.
\]
Using the slightly sharper \(a\le11B\) and
\eqref{eq-sd-hook-log-bound} gives
\[
 \log_2(n^3+na)^{n^3}
 \le n^3(n/16+3\log_2n+\log_2 12)
 \le9n^4/128.
\]
The amplitude comparison is
\[
 n^4/12-5n^3-2-9n^4/128
 =5n^4/384-5n^3-2>0\qquad(n\ge10000).
\]
Thus \(k_n(a)<A_n/4\).

If \(k_{a+h}(a)<0\), every shift up to \(\lceil B\rceil\)
fails both strict tests, as in the hook proof. This gives
\eqref{eq-sd-tensor-index-branch}. Otherwise
\eqref{eq-sd-tensor-opposite-constituent} gives
\(3\Delta_a(a)>A_n/4\). Applying
\eqref{eq-sd-tensor-positive-norm-bound} with
\(D_0\le n^3/5-1\) and \(\log_2a\le n/16+4\), we obtain
\begin{align*}
 \log_2U
 &>n^4/12-5n^3-\log_2 12-(n^3/5)(n/16+4)\\
 &\ge(17/240)n^4-6n^3-4.
\end{align*}
This is \eqref{eq-sd-tensor-coefficient-branch}.
Under the additional coefficient hypothesis, its upper
exponent is at most \((17/240)n^4-8n^3\), strictly smaller
than this lower exponent, since \(2n^3>4\).

For \(B=2^{cn}\), \(c<1/12\), the same ambient logarithm
is \(cn^4+O_c(n^3\log n)\), which is eventually smaller
than \(\log_2(A_n/4)\). If the index branch fails, the
sharper difference degree gives
\begin{align*}
 \log_2U
 &>n^4/12-5n^3-\log_2 12
          -(\gamma n^3+3n^2-1)(cn+4)\\
 &\ge(1/12-\gamma c)n^4
       -(5+4\gamma+3c)n^3-12n^2-\log_2 12,
\end{align*}
which proves \eqref{eq-sd-tensor-asymptotic-branch}.
The argument has not supplied an upper bound for \(U\).
\end{proof}

\subsection{The coefficient norm of an individual covariant constituent}

There is a second useful alternative, formulated directly in terms
of the covariant constituents rather than their differences. Set
\begin{equation}\label{eq-sd-tensor-direct-norm}
 U_u^+(n)=\max_{j\bmod P}\sum_{d\ge0}
                  \max\{[X^d]u_j(X),0\}.
\end{equation}
This norm is independent of the chosen common period: refinement
repeats the constituent polynomials, and any two periods have a
common refinement. It need not bound the difference norm in
\eqref{eq-sd-tensor-difference-norm}.

\begin{corollary}\label{cor-sd-tensor-direct-norm}
For every \(n\ge10000\), either
\begin{equation}\label{eq-sd-tensor-direct-index-branch}
 \pind(k_n)>2^{n/32},\qquad \sind(k_n)\ge2^{n/32},
\end{equation}
or
\begin{equation}\label{eq-sd-tensor-direct-coefficient-branch}
 U_u^+(n)\ge2^{(5/96)n^4-6n^3-4}.
\end{equation}
Consequently, an additional bound
\(U_u^+(n)\le2^{C n^3\log_2(n+2)}\), with \(C\ge1\),
implies \eqref{eq-sd-tensor-direct-index-branch} whenever
\[
 n\ge10000,\qquad C\log_2(n+2)+8\le5n/96.
\]
For each fixed \(0<c<1/12\), the eventual alternative is the
corresponding pair of index bounds with \(2^{cn}\), or
\begin{equation}\label{eq-sd-tensor-direct-asymptotic}
 \log_2 U_u^+(n)\ge(1/12-c)n^4-6n^3-4.
\end{equation}
In particular, \(\log_2(1+U_u^+(n))=o(n^4)\) would imply
those index bounds eventually for each such fixed \(c\).
\end{corollary}

Choose a large positive hook-wave value immediately beyond the
proposed index bound. The trace identity then forces either a
negative tensor constituent or a large value of a covariant
constituent. The former gives the index obstruction directly;
in the latter case the degree bound converts that value into a
lower bound for the positive-coefficient norm. This argument uses
the constituents themselves and does not compare the two different
norms.

\begin{proof}
The smooth quotient points in
Theorem~\ref{thm-sd-two-tensor-curves} have dimension
\(D_n=n^3-3n^2+3\). The invariant ring is a domain, so its
irreducible spectrum has that dimension. The Hilbert function
has growth \(O(s^{D_n-1})\). On every native progression,
\(0\le u_n(s)\le k_n(s)/3\); hence every nonzero \(u_j\)
has degree at most \(D_n-1\). For real \(x\ge1\), discarding
negative coefficients therefore gives
\begin{equation}\label{eq-sd-tensor-direct-evaluation}
 u_j(x)\le U_u^+(n)x^{D_n-1}\le U_u^+(n)x^{n^3}.
\end{equation}

Put \(B=2^{n/32}\). By Theorem~\ref{thm-sd-hook-oscillation},
the nine integers immediately after \(\lfloor B\rfloor\)
contain an \(a>B\) with \(2W_b(a)\ge A_n/2\).
Since \(B\ge16\), we have \(a\le B+9\le2B\).
Equation~\eqref{eq-sd-hook-log-bound} implies
\(\log_2 n\le n/64\) for \(n\ge10000\), so \(n^2\le B\).
The tensor ambient bound consequently satisfies
\begin{align*}
 \log_2\binom{n^3+na}{n^3}
 &\le n^3\log_2(n^3+na)\\
 &\le n^3(n/32+\log_2 n+2)\le n^4/16.
\end{align*}
The difference between the amplitude lower exponent and this
upper exponent is \(n^4/48-5n^3>2\). Thus
\(b_n(a)\le k_n(a)<A_n/4\).

Choose \(j\equiv a\pmod P\). The trace identity and the
hook constituent difference give
\begin{equation}\label{eq-sd-tensor-direct-comparison}
 k_{j+h}(a)=b_n(a)-2W_b(a)+3u_{j+h}(a).
\end{equation}
If the left side is negative, every positivity shift at most
\(a\), and every strict saturation shift at most \(a-1\),
fails its defining test at this argument. This proves
\eqref{eq-sd-tensor-direct-index-branch}.
Otherwise \(3u_{j+h}(a)>A_n/4\), and
\eqref{eq-sd-tensor-direct-evaluation} yields
\begin{align*}
 \log_2 U_u^+(n)
 &>n^4/12-5n^3-n^3(n/32+1)-\log_2 12\\
 &>(5/96)n^4-6n^3-4.
\end{align*}
Under the additional coefficient hypothesis the upper exponent
is at most \((5/96)n^4-8n^3\), strictly smaller than the
required lower exponent. This excludes the coefficient branch.

For fixed \(c<1/12\), take \(B=2^{cn}\) instead. Eventually
\(B\ge\max\{16,n^2\}\), the same nine-integer choice has
\(B<a\le2B\), and the ambient logarithm is at most
\(cn^4+n^3(\log_2 n+2)\). It is less than
\(\log_2(A_n/4)\) for all sufficiently large \(n\).
If the companion constituent is nonnegative, the same comparison
now gives
\[
 \log_2 U_u^+(n)>
 n^4/12-5n^3-n^3(cn+1)-\log_2 12,
\]
which proves \eqref{eq-sd-tensor-direct-asymptotic}.
For each fixed \(c<1/12\), its positive quartic coefficient
contradicts a subquartic bound for \(\log_2(1+U_u^+(n))\).
No such coefficient bound has been proved for this family.
\end{proof}

The distinction between the two norms is already visible in
degree one. Fix an odd positive integer \(q\), put
\(M=8\), \(P=8q\), \(h=P/2\), and define complete
constituents by
\[
 v_{P-1}(X)=X-(P-2),\qquad v_j(X)=1\quad(j\ne P-1).
\]
Their native values are \(1\), except that
\(v(Pt+P-1)=Pt+1\) for \(t\ge0\); all are positive
integers. The direct positive coefficient norm is one. The two
nonzero difference constituents are \((P-1)-X\) and
\(X-(P-1)\), so their positive coefficient norm is \(P-1\).
The ratio is unbounded. This is a global quasipolynomial example,
not an asserted tensor covariant Hilbert function.

The dependence of \(U_\Delta^+(n;P)\) on \(P\) is also
real: the prescribed shift changes under an odd period refinement.
For \(M=8\), give a period-sixteen function the constant
constituents \(1,2,3,11\) at residues \(0,4,8,12\),
and the constant one elsewhere. At \(P=16\) the shift is
four and the positive difference norm is eight. At the valid
refined period \(P=48\) the shift is twelve and that norm is
ten. Its direct norm remains eleven. These formal examples
explain why the two coefficient hypotheses are stated separately.

\subsection{Coefficient bounds and noncancellation}

\begin{proposition}\label{prop-sd-tensor-coefficient-noncancellation}
For a primitive \(M\)-th root \(\zeta\), let
\(C_H^{\rm gr}(\zeta)=C_H(\eta)\), where
\(\eta^\sigma=\zeta\). Then
\begin{align}
 p_{\Delta,\zeta}(X)
 &=-\frac23\left(p_{k_n,\zeta}(X)
                      -\frac{C_H^{\rm gr}(\zeta)}M\right),
 \label{eq-sd-tensor-noncancellation-fourier}\\
 \left|[X^0]p_{k_n,\zeta}(X)
                      -\frac{C_H^{\rm gr}(\zeta)}M\right|
 &\le3U_\Delta^+(n;P).
 \label{eq-sd-tensor-noncancellation-norm}
\end{align}
If \(K_n\) has no pole at \(\xi_*=e^{2\pi i9^{-1}/M}\),
then \(U_\Delta^+(n;P)\ge A_n/3\).
Consequently, a hypothesis
\(\log_2(1+U_\Delta^+(n;P_n))=o(n^4)\) along a choice of
common periods would force poles at all primitive \(M\)-th
roots and the strict-index bounds of
Theorem~\ref{thm-sd-tensor-coefficient-alternative}, eventually
for every fixed \(c<1/12\).
\end{proposition}

\paragraph{Proof outline.}
At a primitive \(M\)-th root the shift multiplier is exactly
minus two. The constant coefficients of the differences sum
to zero, so their absolute sum is twice their positive sum.
This gives the norm bound. Rationality then propagates a
single primitive dyadic pole to all its conjugates.

\begin{proof}
Since \(Q\) is odd, \(\zeta^{-h}-1=-2\). The hook Fourier
polynomial is the constant \(C_H^{\rm gr}(\zeta)/M\),
proving \eqref{eq-sd-tensor-noncancellation-fourier}.
Put \(c_j=[X^0]\Delta_j\). The cyclic sum of the differences
is zero; hence
\[
 \sum_j|c_j|=2\sum_j\max(c_j,0)\le2PU.
\]
Equation~\eqref{eq-sd-hook-fourier-definition} gives
\(|[X^0]p_{\Delta,\zeta}|\le2U\), and multiplication by
\(3/2\) proves \eqref{eq-sd-tensor-noncancellation-norm}.
If the selected tensor pole is absent, its whole Fourier
polynomial vanishes, and the bound is \(A_n\le3U\).

The quartic lower bound for \(A_n\) contradicts a subquartic
bound for \(\log_2(1+U)\). The coefficient branch in
\eqref{eq-sd-tensor-asymptotic-branch} does too, because
\(1/12-\gamma c>0\). This proves both implications
at the selected root. The series \(K_n\) is rational over
\(\Q\), by its rational constituents and the geometric-series
derivative formula above. The polynomial
\(\Phi_M(t)=t^{M/2}+1\) is irreducible over \(\Q\): after
\(t=x+1\), every intermediate coefficient is even and the
constant term is two. A monic integral factorization would
reduce modulo two to powers of \(x\), forcing both constant
terms even, a contradiction. Gauss's lemma excludes a rational
factorization. Therefore a reduced rational denominator
vanishing at one primitive root contains \(\Phi_M\), and its
coprime numerator vanishes at none of those roots. Every
primitive root is a pole. Whether this coefficient estimate holds for the tensor family is an
open question; the proposition proves the implication, not that estimate.
\end{proof}

\section{Positive forms for a two-row rectangular family}
\label{sec-sd-two-row-rectangular}

The large poles of the three-equal-rectangle family do not describe
every rectangular Kronecker problem. A two-row third label gives a
classical restricted-partition function, for which a compact positive
form and a short binary algorithm are available. The least period
can nevertheless grow exponentially with the height.

Fix integers $r\ge2$ and $d\ge A\ge1$, and put
\[
 \Lambda=(rd-A,A),\qquad R=(d^r),\qquad
 k(s)=g(s\Lambda,sR,sR),\quad k(0)=1.
\]
Manivel's stable rectangular identity gives
\begin{equation}\label{eq-sd-two-row-classical}
 k(s)=u_r(As),\qquad
 u_r(N)=[z^N]\prod_{j=2}^{r}(1-z^j)^{-1}.
\end{equation}
Indeed, \citet[Theorem~1(2), p.~1; Section~3.3 and
Corollary~2(1), pp.~5--6 of the preprint]{ManivelRectangular}
uses parameters $n=r$, $d_{\rm M}=sd$ and $m=sA$.
The stable-range condition $d_{\rm M}\ge m$ is exactly what
$d\ge A$ supplies. The formula at $s=0$ follows separately
from both sides being one. We use this classical identity
to make the size of the positive form and its construction explicit.

\begin{proposition}[A positive numerator of bounded degree]
\label{prop-sd-two-row-positive-form}
Set, for $2\le j\le r$,
\[
 c_j=\gcd(A,j),\quad L_j=A/c_j,\quad b_j=j/c_j,\qquad
 D=\sum_{j=2}^r j=\frac{r(r+1)}2-1,\quad B=\sum_{j=2}^r b_j.
\]
Then
\begin{equation}\label{eq-sd-two-row-positive-form}
 \sum_{s\ge0}k(s)T^s
 =\frac{H(T)}{\prod_{j=2}^r(1-T^{b_j})},
 \qquad
 H(T)=
 \sum_{\substack{0\le v_j<L_j\\A\mid\sum_{j=2}^rjv_j}}
 T^{(\sum_{j=2}^rjv_j)/A}.
\end{equation}
The numerator has nonnegative integer coefficients,
$H(0)=1$, $\deg H<B\le D$, and every coefficient is at most
$A^{r-1}$. In particular $k$ is a global quasipolynomial,
including at the origin.
\end{proposition}

The idea is to divide each restricted-partition multiplicity by the
smallest modulus that makes its weighted contribution divisible by
$A$. This gives a bijection, so positivity holds before any rational
function is simplified. The possibly large residue box proves the
formula; the next proposition constructs it without enumerating that box.

\begin{proof}
Every vector $x_j\ge0$ has a unique expression
$x_j=L_jw_j+v_j$, where $w_j\ge0$ and $0\le v_j<L_j$.
Since $jL_j=Ab_j$, the condition $A\mid\sum_jjx_j$ is
equivalent to $A\mid\sum_jjv_j$, and then
\[
 \frac{\sum_jjx_j}{A}
 =\sum_jb_jw_j+\frac{\sum_jjv_j}{A}.
\]
Summing the corresponding monomials proves
\eqref{eq-sd-two-row-positive-form}.
Only the zero vector contributes its constant term. Also
\[
 \frac1A\sum_jjv_j
 \le\frac1A\sum_jj(L_j-1)=B-\frac DA<B.
\]
There are at most $\prod_jL_j\le A^{r-1}$ residue vectors,
which bounds every coefficient. The resulting rational function
is proper and all its poles are roots of unity; the global
quasipolynomial criterion of
\citet[Theorem~1.6.1(b), p.~21]{Mulmuley} applies.
\end{proof}

\begin{proposition}[Binary computation of the coefficient and full numerator]
\label{prop-sd-two-row-algorithm}
The value $k(s)$ is computable in time polynomial in
$r,\log(A+1),\log(d+1),\log(s+1)$.
The complete numerator and denominator of
\eqref{eq-sd-two-row-positive-form}, in sparse encoding, are
computable in time polynomial in $r$ and $\log(A+1)$.
More explicitly, schoolbook arithmetic suffices for bounds
\begin{align}
 O\!\left(D^4(1+\log(N+1))^3\right),\quad &N=As,
 \label{eq-sd-two-row-coefficient-cost}\\
 O\!\left(D^5(1+\log(A+1)+\log D)^3\right)
 \label{eq-sd-two-row-numerator-cost}
\end{align}
for coefficient extraction and numerator construction, respectively,
apart from the smaller cost of reading and checking the parameters.
These estimates are polynomial in the height $r$, not in $\log r$.
\end{proposition}

We use the parity-extraction algorithm of
\citet[Section~2.1 and Algorithm~1, PDF pp.~4--5]{BostanMori}.
Its arithmetic-operation bound alone would not prove the binary
claim: a recurrence can produce integers with exponentially many
bits. Here every denominator root has modulus one, and that
property survives each parity step. It controls all intermediate
integer sizes. The numerator degree bound then reduces construction
of the whole positive form to at most $D$ coefficient queries.

\begin{proof}
Start with
\[
 P_0(z)=1,\qquad Q_0(z)=\prod_{j=2}^r(1-z^j),
 \qquad \deg Q_0=D.
\]
For a current index $N>0$, the Bostan--Mori step forms
$U(z)=P(z)Q(-z)$ and the even polynomial $V(z)=Q(z)Q(-z)$,
and replaces
\begin{equation}\label{eq-sd-two-row-parity}
 (P,Q,N)\longmapsto
 \left(\sum_iU_{2i+(N\bmod2)}z^i,\
       \sum_iV_{2i}z^i,\
       \lfloor N/2\rfloor\right).
\end{equation}
It preserves the desired coefficient, $\deg P<D=\deg Q$
and $Q(0)=1$. At $N=0$ the answer is $P(0)$.
This is the cited algorithm; we establish the bit bound needed
for these particular inputs.

Write
$Q_0(z)=\prod_{\ell=1}^D(1-\alpha_\ell z)$ over $\C$,
where $|\alpha_\ell|=1$, with repetitions.
After $h$ steps the exact denominator is
\[
 Q_h(z)=\prod_{\ell=1}^D(1-\alpha_\ell^{\,2^h}z).
\]
Consequently each coefficient has modulus at most its
corresponding binomial coefficient, and
\begin{equation}\label{eq-sd-two-row-bit-bounds}
 \|Q_h\|_1\le2^D,\qquad
 \|P_{h+1}\|_\infty\le2^D\|P_h\|_\infty,\qquad
 \|P_h\|_\infty\le2^{Dh}.
\end{equation}
No complex arithmetic is performed: the factorization only proves
these bounds for the integer calculation.
The absolute sum of all terms forming one numerator product
coefficient is at most $2^{D(h+1)}$.
For a denominator product it is at most $2^{2D}$.
These bounds cover individual products and partial sums before
cancellation. Thus every intermediate integer has
$O(D(1+\log(N+1)))$ bits.

There are $O(1+\log(N+1))$ steps, each using $O(D^2)$
integer operations. Schoolbook integer arithmetic proves
\eqref{eq-sd-two-row-coefficient-cost}. Forming the initial
denominator has smaller polynomial cost. Substituting $N=As$
gives the claimed parameter dependence, and $d$ only needs to
be read and compared with $A$.

For the whole numerator, compute the $b_j$ by the Euclidean
algorithm, form
\[
 Q_b(T)=\prod_{j=2}^r(1-T^{b_j}),
\]
and compute $k(0),\ldots,k(B-1)$ by the preceding algorithm.
The first $B$ coefficients of
\begin{equation}\label{eq-sd-two-row-numerator-algorithm}
 Q_b(T)\sum_{s=0}^{B-1}k(s)T^s
\end{equation}
are exactly all coefficients of $H$, by
Proposition~\ref{prop-sd-two-row-positive-form}.
Truncation cannot alter a product coefficient below degree $B$,
and there are no higher numerator coefficients.
This uses $B\le D$ queries with target indices below $AD$,
proving \eqref{eq-sd-two-row-numerator-cost}.
The final convolution also has polynomial bit cost:
$\|Q_b\|_1\le2^{r-1}$ and $k(s)\le(As+1)^{r-1}$,
the latter by bounding each restricted-partition multiplicity
between zero and $As$.
There are at most $D$ output coefficients, each at most
$A^{r-1}$; keeping the nonzero ones gives the asserted sparse
encoding. At no stage does this algorithm enumerate the
residue vectors of \eqref{eq-sd-two-row-positive-form}.
\end{proof}

\begin{corollary}[Small strict indices and a large least period]
\label{cor-sd-two-row-indices-period}
For $r\ge3$,
\begin{equation}\label{eq-sd-two-row-indices}
 0\le\sind(k)\le\pind(k)
 \le\left\lceil\frac{16(r-1)^2r^3}{A}\right\rceil .
\end{equation}
For $r=2$, both indices are zero.
When $A=1$, the least quasipolynomial period is
\[
 L=\operatorname{lcm}(2,\ldots,r)\ge2^{r-1}.
\]
Thus an exponentially large least period is compatible with a
polynomial-size positive form and polynomial strict-index bounds.
\end{corollary}

Apply the positive-form index theorem before sampling, so that
no numerator-degree loss is introduced. Sampling replaces each
constituent by a positive affine rescaling.
The period statement uses actual poles; its elementary lower
bound follows by bounding the prime valuations of a binomial row.

\begin{proof}
For $r\ge3$, the unsampled function $u_r$ has numerator one,
$r-1$ factors, maximum exponent $r$ and gcd of exponents one.
The positive-form bound
Theorem~\ref{thm-pi-positive-form} gives
\[
 \pind(u_r)\le C,\qquad C=16(r-1)^2r^3.
\]
Every constituent $F_v(Y+C)$ therefore has nonnegative
coefficients: if the least successful shift is smaller than $C$,
a further nonnegative translation preserves this property.
If $L_0$ is any period for $u_r$, then
$L_0/\gcd(A,L_0)$ is a period for $u_r(As)$, whose
constituents are among the polynomials $F_v(AX)$.
Set $u=\lceil C/A\rceil$. For every such constituent,
\[
 F_v(A(X+u))
 =\left.F_v(Y+C)\right|_{Y=AX+(Au-C)}.
\]
Both $A$ and $Au-C$ are nonnegative, so the binomial theorem
preserves coefficientwise nonnegativity. This proves
\eqref{eq-sd-two-row-indices}. If $r=2$, the residue condition
in \eqref{eq-sd-two-row-positive-form} forces $v_2=0$;
the series is $(1-T^{2/\gcd(A,2)})^{-1}$ and its constituents
are constants zero and one.

For $A=1$, the generating function is
$\prod_{j=2}^r(1-T^j)^{-1}$.
Its least period divides $L$, and its actual poles at every
primitive $j$-th root force every period to be divisible by
each $j=2,\ldots,r$. Its least period is therefore $L$.

For completeness, for $0\le k<r$ one has
\[
 r\binom{r-1}{k}\mid L.
\]
Put $l=r-1-k$. The valuation of the left side at a prime $p$ is
\[
 \sum_{a\ge1}
 \left(\left\lfloor\frac r{p^a}\right\rfloor
 -\left\lfloor\frac k{p^a}\right\rfloor
 -\left\lfloor\frac l{p^a}\right\rfloor\right).
\]
Each summand is zero or one, because $r=k+l+1$, and is zero
when $p^a>r$. The sum is at most
$\lfloor\log_p r\rfloor=v_p(L)$.
It follows that each $\binom{r-1}{k}\le L/r$; summing the
$r$ terms gives $2^{r-1}\le L$.
\end{proof}

\begin{remark}[Necessary scope distinctions]\label{rem-sd-two-row-scope}
The condition $d\ge A$ cannot be deleted:
\[
 g((3,3),(2,2,2),(2,2,2))=0,\qquad u_3(3)=1.
\]
To see the zero, conjugate both rectangular labels to $(3,3)$;
the two sign twists cancel. Formula~\eqref{eq-sd-two-row-classical}
now applies with $r=2,d=A=3$, and gives zero.
At $r=2,A=1$ the indices are zero despite a zero at every odd
positive stretch. At $r=3,A=6$ the sampled sequence is $s+1$,
of period one, whereas the unsampled least period is six.
Finally, the unit-modulus condition in the bit proof is material:
$[T^N](1-2T)^{-1}=2^N$ already has $N+1$ binary digits.
\end{remark}

\section{General upper bounds from presentations}\label{sec-pi-upper-bounds}

We now give presentation hypotheses that bound the strict indices
of Definition~\ref{def-sd-indices}. All algebras are commutative and
all gradings are nonnegative unless a lattice grading is specified.
Both index properties persist under larger integer shifts.

\begin{theorem}[Positive rational forms]\label{thm-pi-positive-form}
Let $f$ be a nonzero global quasipolynomial with
\[
 \sum_{n\ge0}f(n)t^n=
 \frac{H(t)}{\prod_{i=1}^r(1-t^{a_i})},\qquad
 0\ne H\in\R_{\ge0}[t],\quad r\ge1,\quad a_i\in\Z_{>0}.
\]
Put $h=\deg H$, $A=\max_i a_i$, and $g=\gcd_i a_i$.
Then $h<\sum_i a_i\le rA$, and
\begin{equation}\label{eq-pi-positive-bound}
 \sind(f)\le\pind(f)\le h+\frac{16r^2A^3}{g^2}
 <rA+\frac{16r^2A^3}{g^2}.
\end{equation}
If $r=1$, both indices are zero.
\end{theorem}

The estimate depends on numerical denominator degrees and their number,
not on their least common multiple. Integrality of the numerator is
unnecessary. Its coefficientwise nonnegativity is essential:
Example~\ref{ex-pi-signed-numerator} gives nonnegative polynomial
sequences for which every bound of this form fails with a signed
numerator.

For a finite graded module $M$ of dimension $\delta$ over a connected
graded algebra $R$, write
\[
 a(M)=\max\{j:H^\delta_{R_+}(M)_j\ne0\}.
\]
Here $H^\delta_{R_+}$ denotes local cohomology with support in the
positive-degree ideal. We use the usual graded Cohen--Macaulay
condition, equivalently depth $\delta$ at that ideal.

\begin{theorem}[Cohen--Macaulay modules]\label{thm-pi-cm-module}
Let $R$ be a connected positively graded finitely generated complex
domain of dimension $\delta\ge1$, generated by homogeneous elements
of degrees at most $B\ge1$. Let $M\ne0$ be a finite nonnegatively
graded Cohen--Macaulay $R$-module of dimension $\delta$, and assume
$a(M)<0$. Then $f_M(n)=\dim_\C M_n$ is a global
quasipolynomial and
\begin{equation}\label{eq-pi-cm-bound}
 \sind(f_M)\le\pind(f_M)\le360\delta^4B^4.
\end{equation}
If $\delta=1$, both indices are zero. If $B=1$, the sharper bound is
$\pind(f_M)\le\max\{0,\delta-2\}$, which is sharp for modules.
For $\delta=2$, one has $\pind(f_M)\le\max\{0,B^2-3\}$.
In particular the conclusion
holds for $M=R$ whenever $R$ is Cohen--Macaulay and $a(R)<0$.
No Cohen--Macaulay assumption on $R$ is needed for the module statement.
\end{theorem}

The two theorems use different information. A Cohen--Macaulay algebra
has a positive rational form from a homogeneous system of parameters,
but its parameter degrees can be much larger than its generator
degrees. Theorem~\ref{thm-pi-cm-module} avoids that loss. Torsion
freeness supplies injective multiplication, which compares Hilbert
values in different degrees; this extra structure replaces a bound
on a positive-form denominator. In the stated full-dimensional
Cohen--Macaulay setting, torsion freeness is automatic, as proved
at the start of Section~\ref{sec-pi-modules}.

\begin{theorem}[Uniformity along a fixed branching homomorphism]
\label{thm-pi-fixed-branching}
Fix connected semisimple complex algebraic groups $H,G$ and an
algebraic homomorphism $\rho:H\to G$. There are finite constants
$C_\rho,L_\rho$ such that, for every pair of dominant integral
weights $\lambda,\pi$, any branching ray
\[
 b_{\lambda,\pi}(k)=
 \dim\operatorname{Hom}_H(V_{k\pi},V_{k\lambda}|_\rho)
\]
with a nonzero value in positive degree has
$\sind(b_{\lambda,\pi})\le\pind(b_{\lambda,\pi})\le C_\rho$.
Its canonical Cartan multiplication algebra has a homogeneous
system of parameters all of degree $L_\rho$.

More explicitly, present the fixed branching algebra by $m$
homogeneous generators with integral degree matrix $W$. Let
$\Delta\ge1$ be the largest absolute nonzero square minor of $W$,
and put $d=\dim R_\rho$. If $R_\rho\ne\C$, one may take
\[
 C_\rho=360d^4(m\Delta)^4,\qquad
 L_\rho=\operatorname{lcm}(1,2,\ldots,m\Delta).
\]
If $R_\rho=\C$, take $C_\rho=0$ and $L_\rho=1$.
The trivial pair has constant multiplicity one and both indices zero.
\end{theorem}

The presentation is fixed before the ray varies. This is not a
polynomial bound in the binary input length of a varying homomorphism.
The determinant twists needed for ordinary plethysm are treated in
Corollary~\ref{cor-pi-fixed-plethysm}.

\subsection{Relation to the positive-form hypotheses}

Mulmuley's PH2 asks for a polynomial positivity-index bound; PH3 asks
for a positive rational form with a polynomial modular-index bound
\citep[Hypotheses 1.6.6--1.6.7 and 3.3.3--3.3.4]{Mulmuley}.
Mulmuley already proved a polynomial saturation-index bound for
positive rational forms \citep[Lemma~3.1.6, p.~46]{Mulmuley} and
suggested that PH3 should also imply PH2
\citep[Section~4.2, p.~73, before Question~4.2.6]{Mulmuley}.
Theorem~\ref{thm-pi-positive-form} supplies an explicit bound for
coefficient positivity, proving the proposed implication wherever
its positive-form premise holds. It does not
assert that this premise holds uniformly for all branching inputs.
The active-root estimate in Proposition~\ref{prop-pi-branching-factors}
makes the implication quantitative.

Bruns and Ichim study which coefficient functions of a Hilbert
quasipolynomial are constant \citep[Theorem 2]{BrunsIchim}.
Lee gives root-location results under a unit-circle condition on
residue numerators \citep[Theorem 3.2]{Lee}.
Our estimates instead control the translation of every constituent
from the numerical data in Theorems~\ref{thm-pi-positive-form}
and~\ref{thm-pi-cm-module}. The possibility of period cancellation,
studied by \citet[Theorems 1.2--1.4]{LiuTangXinZhang}, does not
affect the argument: only the roots that remain as poles are used.

\subsection*{Proof strategy for the upper bounds}

For a positive rational form, first remove the numerator. The
restricted partition function with weights $a_1,\ldots,a_r$ has a
partial-fraction expansion at roots of unity. A small circle around
each pole bounds its Laurent coefficients. The important bookkeeping
is by the number of denominator factors that do not vanish at that
root. It makes every lower constituent coefficient small relative to
the common positive leading coefficient. A translation then makes
all coefficients positive. Dividing by the weight gcd handles zero
residue classes, and a nonnegative numerator adds translated copies
without cancellation.

For modules, the denominator of a positive form need not have small
weights. We first choose at most $\delta$ forms in each generator
degree so that the original algebra is finite over their subalgebra.
Adjoining roots of those forms changes the Hilbert series by a positive
polynomial and produces a Cohen--Macaulay module over a standard graded
polynomial ring. Its positive numerator bounds the original Hilbert
function. Injective multiplication makes the leading constituent
coefficient constant after separating the grading gcd.

The remaining difficulty is to recover individual polynomial
coefficients from that bound without averaging over the full period.
The dual over a parameter polynomial ring extends the Hilbert-value
bound to negative integers. A smooth Fourier cutoff then separates
one frequency at a time: its support is smaller than the spacing
between roots of unity of order at most $B$, and its absolute moments
are polynomially bounded. Markov's polynomial derivative inequality,
applied after a fractional-linear change of variable, turns integer
value bounds into coefficient bounds. The translation lemma proves
coefficientwise positivity.

For branching, the fixed algebra of highest-weight multiplicities
contains all rays. Cramer's rule bounds the denominators of vertices
of its degree fibres; a fundamental-parallelepiped argument bounds
the generating degrees of each ray by $m\Delta$. The canonical
Cartan ray algebra has rational singularities and negative
$a$-invariant. The module theorem, applied to this domain itself,
then supplies the uniform bound.

\section{Positive rational forms}

We prove the estimates on a denominator before treating its numerator.
The elementary translation lemma records exactly the coefficient
control needed later.

\begin{lemma}\label{lem-pi-translation}
Suppose $P(X)=\sum_{k=0}^d c_{d-k}X^{d-k}$ is real,
$c_d>0$, $C>0$, and $|c_{d-k}|\le c_d C^k$ for $1\le k\le d$.
Every coefficient of $P(X+x)$ is positive for every real $x\ge2C$.
\end{lemma}
\begin{proof}
For $1\le j\le d$, divide the coefficient of $X^{d-j}$ by
$c_d\binom dj x^j$. The result is at least
\[
 1-\sum_{k=1}^j(C/x)^k
 \frac{\binom{d-k}{j-k}}{\binom dj}
 \ge1-\sum_{k=1}^j2^{-k}>0.
\]
The leading coefficient is unchanged. The constant-polynomial case
is immediate.
\end{proof}

\begin{lemma}\label{lem-pi-denumerant}
Let $q(n)=[t^n]\prod_{i=1}^r(1-t^{a_i})^{-1}$ and suppose
$\gcd_i a_i=1$. Put $A=\max_i a_i$ and $d=r-1$.
Every constituent has degree $d$ and leading coefficient
$c=(d!\prod_i a_i)^{-1}$. Its coefficients satisfy
\begin{equation}\label{eq-pi-coefficient-bound}
 |[X^{d-k}]Q(X)|\le c(8r^2A^3)^k\qquad(1\le k\le d).
\end{equation}
Consequently all coefficients of every $Q(X+x)$ are positive for
$x\ge16r^2A^3$.
\end{lemma}

The proof uses partial fractions, but the estimate is independent of
the period. Tracking the deficiency of a pole's multiplicity avoids
paying the same loss for every root.

\begin{proof}
For $r=1$ the gcd condition gives $a_1=1$ and $q=1$. Assume $r\ge2$.
Let $D(t)=\prod_i(1-t^{a_i})$, let $\mathcal R$ be its distinct
roots, and put
\[
 m_\zeta=\#\{i:\zeta^{a_i}=1\},\qquad
 j_\zeta=r-m_\zeta,
 \qquad U_\zeta(z)=\frac{z^{m_\zeta}}{D(\zeta(1-z))}
                 =\sum_{\ell\ge0}u_{\zeta,\ell}z^\ell.
\]
There are at most $rA$ roots. The only root with $j_\zeta=0$ is one.
Choose $\rho=(4rA^2)^{-1}$. If $\zeta^a=1$, write
$1-(1-z)^a=azB_a(z)$. On $|z|\le\rho$,
\[
 |B_a(z)-1|
 \le\sum_{k\ge1}\frac{(a\rho)^k}{(k+1)!}
 \le\frac{a\rho}{2(1-a\rho)}
 \le a\rho\le\frac1{4r}.
\]
If $\zeta^a\ne1$, the order of $\zeta$ is at most $A$, whence
$|1-\zeta^a|\ge4/A$. Also
$|(1-z)^a-1|\le2a\rho$, so the relative perturbation of this
factor is at most $A^2\rho/2=1/(8r)$.
Thus all the analytic denominator factors are nonzero on the disk.
Their combined relative modulus is at least
$(1-1/(4r))^r\ge3/4$. Cauchy's estimate gives
\begin{equation}\label{eq-pi-cauchy}
 |u_{\zeta,\ell}|\prod_i a_i
 \le\frac43\left(\frac{A^2}{4}\right)^{j_\zeta}
                 (4rA^2)^\ell.
\end{equation}
The nonsingular-factor argument is vacuous when $A=1$.

Proper partial fractions yield, for every $n\ge0$,
\begin{equation}\label{eq-pi-partial-fractions}
 q(n)=\sum_{\zeta\in\mathcal R}\zeta^{-n}
       \sum_{\ell=0}^{m_\zeta-1}
       u_{\zeta,\ell}
       \binom{n+m_\zeta-\ell-1}{m_\zeta-\ell-1}.
\end{equation}
Fixing a residue class fixes the phases. Only $(\zeta,\ell)=(1,0)$
contributes in degree $d$, giving the asserted leading coefficient.

For the coefficient $k$ places below it, a contribution requires
$j+\ell\le k$, where $j=j_\zeta$. Put
$v=k-j-\ell$ and $M=d-j-\ell$. The coefficient of $X^{M-v}$ in
$\binom{X+M}{M}$ is $e_v(1,\ldots,M)/M!$, and
\[
 \frac{d!}{M!}\le r^{j+\ell},\qquad
 e_v(1,\ldots,M)\le\frac{(r^2/2)^v}{v!}.
\]
After division by $c$, equation~\eqref{eq-pi-cauchy} bounds this
contribution by
\[
 \frac43 T^k(16r)^{-j}\frac{(8A^2)^{-v}}{v!},
 \qquad T=4r^2A^2.
\]
Sum first over $v$ for each root, and then over the roots. There is
one root of deficiency zero and at most $rA-1$ other roots. The
absolute value of the coefficient divided by $c$ is therefore at most
\[
 \frac43 T^k e^{1/(8A^2)}
       \left(1+\frac{rA-1}{16r}\right)
 \le2A T^k\le(8r^2A^3)^k.
\]
For the numerical inequality, use $e^{1/8}\le8/7$ and
$(32+2A)/21\le2A$. This proves
\eqref{eq-pi-coefficient-bound}; Lemma~\ref{lem-pi-translation}
proves the translation assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-pi-positive-form}]
A global quasipolynomial has a proper rational generating function
\citep[Proposition 4.4.1, p.~546 of the cited manuscript]{Stanley}.
One quick verification is to expand each polynomial in the residue
parameter $k$ in the basis $\binom{k}{j}$. Its series is a sum of
terms $t^b t^{Lj}/(1-t^L)^{j+1}$ with $0\le b<L$, each proper.
Thus the given rational function tends to zero at infinity and
$h<\sum_i a_i$.

For arbitrary $g$, the denominator's coefficient function vanishes
off multiples of $g$, and on those multiples equals the denumerant
with weights $a_i/g$ evaluated at $n/g$. Its nonzero constituent
polynomials therefore become coefficientwise positive after any real
shift at least
\[
 g\,16r^2(A/g)^3=16r^2A^3/g^2.
\]
Write $H=\sum_{j=0}^hH_jt^j$. For $n\ge h$,
$f(n)=\sum_jH_jq(n-j)$. Both sides have quasipolynomial
constituents, so their eventual equality identifies those constituents
as polynomials. After a shift of $h+16r^2A^3/g^2$, every summand
has received a sufficient shift and has nonnegative coefficients.
The same is true of their nonnegative sum. When $r=1$, properness
gives $h<a_1$ and the constituents are already nonnegative constants.
\end{proof}

\begin{proposition}\label{prop-pi-branching-factors}
Let $G,H$ be connected reductive complex groups and let
$\rho:H\to G$ be algebraic. Suppose the nonzero global branching
quasipolynomial $b(k)=\dim\operatorname{Hom}_H
(V_{k\pi},V_{k\lambda}|_\rho)$ has a positive form as in
Theorem~\ref{thm-pi-positive-form}. If
\[
 d_G(\lambda)=\#\{\alpha\in\Phi_G^+:
                   \langle\lambda,\alpha^\vee\rangle>0\}
\]
and $d_H(\pi)$ is defined similarly, then
\[
 r\le1+d_G(\lambda)-d_H(\pi)\le1+d_G(\lambda).
\]
In particular a polynomial bound on $A$ implies a polynomial bound
on $\pind(b)$ whenever the active-root counts are polynomially bounded
in the chosen input parameter.
\end{proposition}
\begin{proof}
Weyl's dimension formula \citep[Section 4, Corollary 4, p.~7]{Woit}
gives $\dim V_{k\lambda}=O(k^{d_G(\lambda)})$ and
$\dim V_{k\pi}\asymp k^{d_H(\pi)}$. Complete reducibility gives
$b(k)\dim V_{k\pi}\le\dim V_{k\lambda}$.
The positive form has a pole of order exactly $r$ at one, because
$H(1)>0$. Comparing with the generating function of a polynomial
upper bound on $b(k)$ gives $r\le1+d_G(\lambda)-d_H(\pi)$.
A negative degree difference would force the integer $b(k)$ to
vanish eventually, impossible for the nonzero positive form.
Now apply Theorem~\ref{thm-pi-positive-form}.
\end{proof}

\section{Cohen--Macaulay modules and small generator degrees}\label{sec-pi-modules}

Throughout this proof we may replace $B$ by the largest degree of an
actual nonzero algebra generator. This is a positive integer and can
only strengthen the asserted bound. We now use the algebra's small-degree multiplication to control a
Hilbert function even when no positive rational form with small
denominator degrees is known. The finite presentation in the next
lemma is used only as a module presentation; it need not be a
polynomial subalgebra.

First, a full-dimensional Cohen--Macaulay module over the domain $R$
is torsion-free. A nonzero homogeneous $x\in R_+$ satisfies
$\dim R/(x)\le\delta-1$, so $x$ can be completed to a homogeneous
parameter sequence for $M$. The Cohen--Macaulay parameter criterion
\citep[Proposition 10.103.4, Tag 00N6]{Stacks} makes it an
$M$-regular sequence; in particular multiplication by $x$ is
injective. Nonzero degree-zero elements are invertible. If arbitrary
nonzero $f\in R$ and $m\in M$ satisfied $fm=0$, their highest-degree
homogeneous components would have zero product, contradicting this
injectivity. This proves torsion freeness without assuming that
$R$ itself is Cohen--Macaulay.

\begin{lemma}[A bounded finite presentation]\label{lem-pi-compressed}
Let $R$ be a connected finitely generated positively graded complex
algebra of dimension $\delta\ge1$, with algebra generators of degrees
at most $B$. There are at most $\delta$ elements of each degree
$1,\ldots,B$ whose subalgebra makes $R$ a finite module. Consequently
there is a graded map
\[
 S=\C[x_1,\ldots,x_e]\longrightarrow R,
 \qquad \deg x_i=w_i\le B,\quad e\le\delta B,
\]
over which $R$ is finite, and
\[
 M_0:=\sum_i(w_i-1)\le\delta B(B-1)/2\le\delta B^2.
\]
If a finite $R$-module $M$ is Cohen--Macaulay of dimension $\delta$,
it is also a Cohen--Macaulay $S$-module.
\end{lemma}

The purpose of taking several elements of each degree is to preserve
the small weights. A homogeneous Noether normalization alone would
give no such control on the individual degrees.

\begin{proof}
For each $w\le B$, the equal-degree forms in $R_w$ define a
projective map away from their common base locus in $\Proj R$.
The closure of its image has dimension at most $\delta-1$.
Choose $\delta$ hyperplanes whose intersection misses that image,
or a basis of $R_w$ if it has dimension less than $\delta$.
Their inverse-image forms have the same base locus as $R_w$.
Taking these forms for every $w\le B$ gives an ideal whose radical
is $R_+$, because the original algebra generators have those degrees.
The quotient is finite dimensional. Lift a homogeneous basis of the
quotient; reducing successively by the chosen positive-degree forms
shows that these lifts generate $R$ over their subalgebra.

The radical of $S_+R$ is $R_+$, so the two support ideals compute
the same local cohomology on $M$. Its dimension and Cohen--Macaulay
vanishing therefore agree whether it is viewed over $S$ or over $R$.
\end{proof}

\begin{lemma}[Globality from the $a$-invariant]\label{lem-pi-global-cm}
Under the assumptions of Theorem~\ref{thm-pi-cm-module}, the Hilbert
function of $M$ is a global quasipolynomial of degree $\delta-1$.
Every pole of its Hilbert series has multiplicative order at most $B$.
\end{lemma}
\begin{proof}
Set $\ell=\operatorname{lcm}(1,\ldots,B)$. Powers of the algebra
generators show that $R$ is finite over $\C[R_\ell]$. Homogeneous
Noether normalization of this standard graded subalgebra gives
$\delta$ parameters of degree $\ell$. They form an $M$-regular
sequence: the module version of the Cohen--Macaulay parameter
criterion is \citet[Proposition 10.103.4, Tag 00N6]{Stacks}.
Thus
\[
 \Hilb_M(t)=\frac{Q(t)}{(1-t^\ell)^\delta},\qquad
 Q(t)=\Hilb_{M/(\theta_1,\ldots,\theta_\delta)M}(t)
       \in\Z_{\ge0}[t].
\]
The standard $a$-invariant identity is
$\deg Q=a(M)+\delta\ell$; it also follows by lifting a homogeneous
basis of the Artinian quotient to the free module over the parameter
polynomial algebra and computing its top local cohomology. Hence
$\deg Q<\delta\ell$. Partial fractions of this proper rational
function give the Hilbert function at every nonnegative integer,
with no finite polynomial correction.

Independently, the finite module $M$ is a module over a polynomial
ring on the original algebra generators. Hilbert--Serre gives a
denominator made of factors $1-t^w$ with $w\le B$. Cancellation
can remove poles but cannot create new ones. The pole at one has
order $\delta$, so the quasipolynomial has degree $\delta-1$.
\end{proof}

\subsection{A bound on the Hilbert values}

Suppose first that the degrees of the original algebra generators
have gcd one, and put $D=\delta-1$. The numerical semigroup they
generate contains every integer at least $c=B^2$. To see this, let
$e_0\le B$ be its least generator. Every residue modulo $e_0$ is
reachable by adding generator degrees, since these residues generate
the whole finite cyclic group. A shortest positive-weight path has
no repeated vertex, so its total weight is at most $(e_0-1)B$.
Adding multiples of $e_0$ proves the assertion. Products of nonzero
homogeneous elements of the domain are nonzero. Since $M$ is
torsion-free, multiplication by such a product is injective. Therefore
\begin{equation}\label{eq-pi-monotone}
 f_M(n+u)\ge f_M(n)\qquad(n\ge0,\ u\ge c).
\end{equation}

Apply Lemma~\ref{lem-pi-compressed}, and make the finite free graded
extension
\[
 S\longrightarrow T=\C[y_1,\ldots,y_e],\qquad x_i\longmapsto y_i^{w_i},
 \quad\deg y_i=1.
\]
The monomials $\prod_i y_i^{v_i}$, $0\le v_i<w_i$, form an
$S$-basis. Consequently $M'=M\otimes_ST$ is a nonnegatively
graded Cohen--Macaulay $T$-module of dimension $\delta$, and
\[
 \Hilb_{M'}(t)=J(t)\Hilb_M(t),\qquad
 J(t)=\prod_i(1+t+\cdots+t^{w_i-1}).
\]
Finiteness and flatness preserve the dimension and a regular parameter
sequence here; the extension has zero-dimensional fibres.
Generic linear parameters for $M'$ give
\[
 \Hilb_{M'}(t)=\frac{h(t)}{(1-t)^\delta},\qquad
 h\in\Z_{\ge0}[t],\quad h\ne0.
\]
This is the positive Artinian-quotient numerator, as in
\citet[Corollary 3.2 and the following Cohen--Macaulay criterion,
pp.~62--63]{Stanley1978}; the module argument is the same regular-sequence
identity. No assertion that $M'$ is an algebra generated in degree one
is being made.

Write $J(t)=\sum_{j=0}^{M_0}J_jt^j$ and set
\[
 a=\frac{h(1)}{J(1)D!}>0,\qquad C=M_0+c+D\le3\delta B^2.
\]
Equation~\eqref{eq-pi-monotone} gives
\[
 J(1)f_M(n)\le\sum_jJ_jf_M(n+M_0+c-j)
              =\dim M'_{n+M_0+c}.
\]
Since $h$ has nonnegative coefficients and no negative exponents,
$\dim M'_u\le h(1)\binom{u+D}{D}\le h(1)(u+D)^D/D!$ for $u\ge0$.
We obtain the uniform envelope
\begin{equation}\label{eq-pi-envelope}
 0\le f_M(n)\le a(n+C)^D\qquad(n\ge0).
\end{equation}

Every constituent has leading coefficient $a$. Indeed, let $A(b)$
be its coefficient of $X^D$ in residue $b$ for a common period.
Injective multiplication by a nonzero homogeneous generator of
degree $w$ gives $A(b+w)\ge A(b)$. Following the finite residue
cycle forces equality. The gcd-one assumption connects all residues,
so $A$ is constant. The order-$\delta$ pole at one then identifies
its value with $a$. If $\delta=1$, all constituents are positive
constants and both indices are zero. Henceforth $D\ge1$.

\subsection{Extending the envelope to negative integers}

The negative $a$-invariant gives more than globality. A dual module
over the parameter algebra controls the values of the same
quasipolynomial at negative integers. This makes an exact Fourier
projection available.

Use the parameter algebra
$P=\C[\theta_1,\ldots,\theta_\delta]$ from
Lemma~\ref{lem-pi-global-cm}, and put $\sigma=\delta\ell$.
A homogeneous basis of the Artinian quotient lifts to a graded
surjection from a free $P$-module onto $M$. The regular-sequence
Hilbert identity shows that this surjection has zero kernel.
Consequently
\[
 M=\bigoplus_jP(-e_j),\qquad 0\le e_j<\sigma.
\]
Define the graded $R$-module
\[
 N=\operatorname{Hom}_P(M,P(-\sigma)),
\]
with $R$ acting by precomposition. It is finite and free over $P$,
with basis degrees $\sigma-e_j>0$, and hence is a nonnegative
Cohen--Macaulay module of full dimension. It is torsion-free over
$R$: after extending scalars to $\operatorname{Frac}P$, the finite
domain $R\otimes_P\operatorname{Frac}P$ is a field, so every nonzero
element of $R$ acts invertibly on $M$ and on its dual. Freeness
over $P$ gives injectivity before localization.

The Hilbert series satisfy the exact identity
\begin{equation}\label{eq-pi-dual-series}
 \Hilb_N(t)=\frac{\sum_jt^{\sigma-e_j}}{(1-t^\ell)^\delta}
          =(-1)^\delta\Hilb_M(t^{-1}).
\end{equation}
Extend $f_M$ to all integers by its quasipolynomial constituents.
Partial fractions give, for every $n\ge1$,
\[
 [t^n]\Hilb_M(t^{-1})=-f_M(-n),\qquad
 \dim N_n=(-1)^D f_M(-n).
\]
For a single partial-fraction term this follows from
$\binom{-n+k-1}{k-1}=(-1)^{k-1}\binom{n-1}{k-1}$.
The restriction $n\ge1$ matters; no assertion at $n=0$ for the
dual identity is needed.

The numerator argument proving \eqref{eq-pi-envelope} used
nonnegative grading and Cohen--Macaulayness, but did not use a
negative $a$-invariant. It therefore applies to $N$ with the same
$J,M_0,c,C$. Its leading coefficient is the same $a$, by
\eqref{eq-pi-dual-series} at $t=1$. We obtain
\begin{equation}\label{eq-pi-two-sided-envelope}
 |f_M(n)|\le a(|n|+C)^D\qquad(n\in\Z).
\end{equation}
For the next argument suppose $\delta\ge2$ and $B\ge2$.
The sharper bound for $M_0$ in Lemma~\ref{lem-pi-compressed} gives
\[
 C=B^2+M_0+\delta-1\le\delta B^2.
\]
Indeed the difference is at least
$(\delta/2-1)B^2+\delta(B/2-1)+1\ge0$.

\subsection{A Fourier cutoff with bounded absolute moments}

By Lemma~\ref{lem-pi-global-cm}, the global extension has the form
\begin{equation}\label{eq-pi-frequency}
 f_M(n)=\sum_{\omega\in\Omega}\omega^nP_\omega(n),
 \qquad\deg P_\omega\le D,\qquad \ord(\omega)\le B.
\end{equation}
The leading coefficient of $P_1$ is $a$, and every other wave has
degree at most $D-1$. There are at most
$J_\Omega:=|\Omega|\le\sum_{q\le B}\varphi(q)\le B^2$ frequencies.
The circular angular distance between two distinct frequencies is
at least $\Delta_\Omega=2\pi/B^2$, because their rational angles
have denominators at most $B$.

Put
\[
 b=\frac{\Delta_\Omega}{12}=\frac{\pi}{6B^2},\qquad
 A=4b,\qquad m=D+2,\qquad b_j=b/j^2\quad(1\le j\le m).
\]
Convolve the indicator of $[-A,A]$ with the uniform probability
densities on $[-b_j,b_j]$, and periodize the result with period $2\pi$.
Call the resulting function $\phi$. Support in the next display is
understood in the fundamental interval $[-\pi,\pi]$.
Since $\sum_{j\ge1}j^{-2}<2$,
\begin{equation}\label{eq-pi-cutoff-support}
 \phi=1\ \hbox{on }[-2b,2b],\qquad
 \operatorname{supp}\phi\subset(-6b,6b)
             =(-\Delta_\Omega/2,\Delta_\Omega/2).
\end{equation}
There is no overlap between periodized supports. The function is
$C^{D+1}$ and its Fourier coefficients are
\[
 \kappa_0=A/\pi,\qquad
 \kappa_k=\frac{\sin(Ak)}{\pi k}
       \prod_{j=1}^m\frac{\sin(b_jk)}{b_jk}\quad(k\ne0).
\]
Set
\[
 L_\kappa=\sum_{k\in\Z}|\kappa_k|,\qquad
 T=\frac{m^2}{b}=\frac{6(D+2)^2B^2}{\pi}.
\]

\begin{lemma}\label{lem-pi-cutoff-moments}
The Fourier coefficients satisfy
\[
 1\le L_\kappa<3,\qquad
 \sum_{k\in\Z}|k|^D|\kappa_k|
                   \le(L_\kappa+1)T^D.
\]
\end{lemma}
\begin{proof}
Using only the first smoothing factor gives
$|\kappa_k|\le\min\{A/\pi,1/(\pi b k^2)\}$.
This decreasing majorant on the positive half-line has integral
$2\sqrt{A/b}/\pi=4/\pi$. Therefore
\[
 L_\kappa\le A/\pi+8/\pi\le1/6+8/\pi<3.
\]
Absolute convergence and $\phi(0)=1$ give
$L_\kappa\ge|\sum_k\kappa_k|=1$.

The terms with $|k|\le T$ contribute at most $L_\kappa T^D$
to the absolute moment. For $|k|>T$, all $b_j|k|>1$ and
\[
 |\kappa_k|\le\frac{(m!)^2}{\pi b^m|k|^{m+1}}
             \le\frac{T^m}{\pi|k|^{m+1}}.
\]
Since $m=D+2$ and $T\ge1$, the remaining contribution is at most
\[
 \frac{2T^{D+2}}{\pi}\sum_{k>T}k^{-3}
 \le\frac{2T^{D+2}}{\pi}
       \left(T^{-3}+\frac1{2T^2}\right)
 \le\frac3\pi T^D<T^D.
\]
The sum estimate bounds its first term by $T^{-3}$ and the
remaining terms by the integral from $T$ to infinity.
\end{proof}

For a target $\omega=e^{i\theta}\in\Omega$, consider
\[
 (\mathcal T_\omega f_M)(n)=
 \sum_{k\in\Z}\kappa_k e^{ik\theta}f_M(n-k).
\]
The two-sided envelope and Lemma~\ref{lem-pi-cutoff-moments}
give absolute convergence. Substitute \eqref{eq-pi-frequency}
and expand each wave polynomial in powers of $k$.
The sums are derivatives through order $D$ of $\phi$ at
$\theta-\arg\eta$. For $\eta=\omega$, the value is one and
all positive-order derivatives vanish. For $\eta\ne\omega$,
frequency separation puts the argument outside the support,
and all these derivatives vanish. Absolute moment convergence
justifies termwise differentiation. Hence
\begin{equation}\label{eq-pi-exact-wave}
 (\mathcal T_\omega f_M)(n)=\omega^nP_\omega(n).
\end{equation}
This is an exact projection of polynomial waves of every degree
at most $D$.

Minkowski's inequality for the finite positive measure
$\sum_k|\kappa_k|\delta_k$ now gives, at every integer $n$,
\[
 \begin{split}
 |P_\omega(n)|
 &\le a\sum_k|\kappa_k|(|n|+C+|k|)^D\\
 &\le aL_\kappa\left(|n|+C+
 \left(\frac{\sum_k|k|^D|\kappa_k|}{L_\kappa}\right)^{1/D}
                         \right)^D\\
 &\le3a(|n|+E)^D,\qquad E=C+2T.
 \end{split}
\]
Here $((L_\kappa+1)/L_\kappa)^{1/D}\le2$. The numerical bounds are
\begin{equation}\label{eq-pi-fourier-width}
 2D^2\le E
 \le\delta B^2+\frac{12(\delta+1)^2B^2}{\pi}
 <10\delta^2B^2.
\end{equation}
For the last inequality, divide by $\delta^2B^2$ and use
$1/2+27/\pi<10$.

\subsection{Polynomial coefficients from integer values}

The next step uses Markov's inequality, rescaled to $[0,1]$:
\begin{equation}\label{eq-pi-markov}
 \|Q'\|_{[0,1]}\le2D^2\|Q\|_{[0,1]}
 \qquad(\deg Q\le D).
\end{equation}
The precise classical bound is
\citet[Section 34, final theorem, p.~258, derivative order one]{Markoff}.
It applies to complex polynomials as well: at a point rotate the
derivative's value to be real and take the real part before applying
the real inequality. Iteration bounds the $j$th derivative by
$(2D^2)^j\|Q\|$.

For a fixed wave define the polynomial
\[
 Q_\omega(y)=\frac{(1-y)^D}{aE^D}
             P_\omega\!\left(\frac{Ey}{1-y}\right).
\]
The expression has a polynomial value at $y=1$.
At $y_n=n/(n+E)$, $n\ge0$, its modulus is at most three.
The grid has gaps at most $1/(E+1)$ and accumulates at one,
so every point of $[0,1]$ lies within $1/(2(E+1))$ of a
grid point or its limiting endpoint.
If $U=\|Q_\omega\|_{[0,1]}$, the nearest such point and
\eqref{eq-pi-markov} give
\[
 U\le3+\frac{D^2}{E+1}U\le3+U/2.
\]
Consequently $U\le6$, or $|P_\omega(x)|\le6a(x+E)^D$
for every real $x\ge0$.

On a residue class $r$ the constituent is
$P_r(x)=\sum_{\omega\in\Omega}\omega^rP_\omega(x)$.
Write $P_r(x)=\sum_{k=0}^Da_{D-k}x^{D-k}$, with $a_D=a$,
and put
\[
 Q_r(y)=\frac{(1-y)^D}{aE^D}
          P_r\!\left(\frac{Ey}{1-y}\right).
\]
We have $\|Q_r\|_{[0,1]}\le6J_\Omega$. The identity
\[
 (1+v)^D Q_r\!\left(\frac1{1+v}\right)
       =\sum_{k=0}^D\frac{a_{D-k}}{aE^k}v^k
\]
and Taylor expansion at one yield
\[
 \frac{a_{D-k}}{aE^k}
 =\sum_{j=0}^k\frac{(-1)^jQ_r^{(j)}(1)}{j!}
                       \binom{D-j}{k-j}.
\]
Using the iterated Markov bound and
$\binom{D-j}{k-j}\le D^{k-j}/(k-j)!$, for $1\le k\le D$ we get
\[
 \begin{split}
 \frac{|a_{D-k}|}{aE^k}
 &\le6J_\Omega\sum_{j=0}^k
       \frac{(2D^2)^jD^{k-j}}{j!(k-j)!}\\
 &=6J_\Omega\frac{(2D^2+D)^k}{k!}
 \le(18J_\Omega D^2)^k.
 \end{split}
\]
Lemma~\ref{lem-pi-translation} therefore permits any real shift
at least $36J_\Omega D^2E$. By \eqref{eq-pi-fourier-width},
\[
 36J_\Omega D^2E<360\delta^4B^4.
\]
The integer $360\delta^4B^4$ proves the stated bound in the
gcd-one case with $\delta,B\ge2$.

\begin{proof}[Completion of Theorem~\ref{thm-pi-cm-module}]
For $B=1$, a linear parameter sequence gives
$\Hilb_M(t)=H(t)/(1-t)^\delta$, with $H\ge0$ and
$h=\deg H\le\delta-1$. When $\delta\ge2$ each summand in
\[
 f_M(n)=\sum_jH_j\binom{n-j+\delta-1}{\delta-1}
\]
is a product of the linear factors $n-j+i$, $1\le i\le\delta-1$,
up to the positive factorial. Translation by
$\max\{0,h-1\}\le\max\{0,\delta-2\}$ makes their constant terms
nonnegative. The module
$\C[x_1,\ldots,x_\delta](-\delta+1)$ has
$f_M(n)=\binom n{\delta-1}$ and $a(M)=-1$.
For $\delta\ge2$ its largest nonnegative root is $\delta-2$;
that root forces $\sind=\pind=\delta-2$. This proves sharpness.

For arbitrary generator gcd $g$, decompose
$M=\bigoplus_{r=0}^{g-1}M^{[r]}$ by degree residues. After regrading
$R$ by $g$ and setting $(M^{[r]})_k=M_{gk+r}$, each nonzero summand
is finite, nonnegative, torsion-free and Cohen--Macaulay of full
dimension over the regraded domain. Its $a$-invariant is negative:
a Cech complex on homogeneous ring generators preserves residues,
and a nonzero top local-cohomology component in regraded degree
$k\ge0$ would give one of $M$ in degree $gk+r\ge0$.
The new generator bound is the integer $B'=B/g$.

If every normalized summand has positivity index at most $S$,
the original constituent $Q((X-r)/g)$ becomes coefficientwise
nonnegative after the integer shift $gS+g-1$.
For $B'\ge2$ take $S=360\delta^4(B')^4$; then
\[
 gS+g-1\le360\delta^4B^4.
\]
For $g\ge2$ this follows from
$g(g^3-1)(B')^4\ge g-1$, and $g=1$ is immediate.
If $B'=1$, use the standard-graded bound already proved:
the transferred shift is at most $g\delta$, again below the
claimed bound for $B\ge2$. If $\delta=1$, global constituents
are nonnegative constants and both indices are zero, independently
of the gcd.

It remains to justify the sharper dimension-two assertion.
Suppose first that the generator gcd is one and $B\ge2$, and let
$b$ be the smallest generator degree. Then $b\le B-1$.
Choose a nonzero generator $u$ of degree $b$.
The domain $R$ has dimension two, so $R/(u)$ has dimension one.
Apply Lemma~\ref{lem-pi-compressed} to this quotient and lift the
chosen forms to $R$. Together with $u$ they generate an ideal with
radical $R_+$, and there is at most one additional form in each
degree from $b$ to $B$. The same standardization therefore works
with the improved width
\[
 M_0\le(b-1)+\sum_{e=b}^{B}(e-1).
\]

In each residue modulo $b$, a shortest path using the generator
degrees gives a semigroup representative at most $(b-1)B$.
Choose the least representative in each residue. An integer outside
the semigroup is at most that representative minus $b$, so all
integers at least $c=(b-1)(B-1)$ are in the semigroup. This also
covers $b=1$, when $c=0$ and degree-zero multiplication is the
identity.

The constituents have the form $an+b_r$.
The standardization numerator satisfies
$\deg h=a(M)+M_0+2\le M_0+1$, by comparing degrees of the rational
functions in $\Hilb_{M'}=J\Hilb_M$.
Its polynomial Hilbert function $\mathcal G$ therefore satisfies
\[
 \frac{\mathcal G(n)}{J(1)}
 =a\left(n+1-\frac{h'(1)}{h(1)}\right)\ge a(n-M_0).
\]
For large $n$, injective multiplication gives
$\mathcal G(n-c)\le J(1)f_M(n)$: every term in the convolution
has a nonnegative argument and differs from $n$ by $c+j\ge c$.
Comparison on each residue class gives
$b_r\ge-a(c+M_0)$, so
$\pind(f_M)\le c+M_0$.
Writing $x=b-1$, with $0\le x\le B-2$, gives
\[
 c+M_0\le\frac{B(B-1)}2+Bx-\frac{x(x-1)}2\le B^2-3.
\]
The middle expression increases with integer $x$ on this interval:
its successive difference is $B-x>0$, and its value at $B-2$
is $B^2-3$.

For arbitrary gcd $g$, if $B'=B/g\ge2$, gcd transfer bounds the
original shift by
\[
 g\bigl((B/g)^2-3\bigr)+g-1
 =B^2/g-2g-1\le B^2-3.
\]
If $B'=1$, each normalized dimension-two module has index zero,
so the original index is at most $g-1=B-1\le B^2-3$ for $B\ge2$.
The case $B=1$ was proved above.
This completes all assertions of the theorem.
\end{proof}

\section{Normal affine semigroups and fixed multigradings}

The module bound also applies to lattice-point enumeration in a fixed
normal affine semigroup. Here the algebraic hypotheses follow from
Hochster's theorem and Ehrhart quasipolynomiality.

\begin{corollary}[Normal affine semigroups]\label{cor-pi-normal-semigroup}
Let $S$ be a nonzero finitely generated submonoid of a lattice,
normal in the group $\operatorname{gp}(S)$ it generates. Suppose
$\deg:\operatorname{gp}(S)\to\Z$ is positive on $S\setminus\{0\}$,
and that $S$ is generated by elements of degrees at most $B$.
Put $\delta=\operatorname{rank}\operatorname{gp}(S)$. The function
\[
 f_S(n)=\#\{s\in S:\deg s=n\}
\]
is a global quasipolynomial, and
$\sind(f_S)\le\pind(f_S)\le360\delta^4B^4$.
\end{corollary}
\begin{proof}
Let $C$ be the real cone generated by $S$ and let $P=C\cap\{\deg=1\}$.
Positivity of the grading makes $P$ a bounded rational polytope.
Normality gives $S=C\cap\operatorname{gp}(S)$, so
$f_S(n)=\#(nP\cap\operatorname{gp}(S))$, including $f_S(0)=1$.
Stanley's form of Ehrhart's theorem
\citep[Theorem 4.6.8 and its proof, pp.~567--568]{Stanley}
gives global quasipolynomiality and a proper rational generating
function. The semigroup algebra $\C[S]$ is a domain and is
Cohen--Macaulay by \citet[Theorem 1, p.~320]{Hochster}.
For any homogeneous parameter sequence of degrees $d_i$ its Hilbert
series is $Q(t)/\prod_i(1-t^{d_i})$, where $Q$ is the nonnegative
Artinian-quotient numerator. Properness implies
$\deg Q<\sum_i d_i$, so the local-cohomology identity used in
Lemma~\ref{lem-pi-global-cm} gives $a(\C[S])<0$.
Theorem~\ref{thm-pi-cm-module} now applies.
\end{proof}

\subsection{Uniform generators on every ray}

We translate a fixed multigraded presentation into a degree bound for
every one-dimensional diagonal. The geometric input is the boundedness
of its degree fibres; it follows from a positive linear functional.

\begin{theorem}[Uniform ray generators]\label{thm-pi-ray-generators}
Let $R=\bigoplus_{\eta\in\Z^s}R_\eta$ be a finitely generated
commutative complex algebra with $m\ge1$ nonzero homogeneous generators $x_1,\ldots,x_m$
of degrees $\beta_1,\ldots,\beta_m$. Suppose a real linear functional
$\ell$ satisfies $\ell(\beta_i)>0$ for every $i$. Let $W$ have
columns $\beta_i$, let $q=\operatorname{rank}W$, and let $\Delta$
be the maximum of one and all absolute nonzero square minors of $W$.
For every integral $\gamma$ with $\ell(\gamma)>0$, the ray algebra
\[
 A_\gamma=\bigoplus_{n\ge0}R_{n\gamma}
\]
is generated in ray degrees at most
$D=\max\{\Delta,(m-q+1)\Delta-1\}\le m\Delta$.

If $A_\gamma$ is a nontrivial Cohen--Macaulay domain with negative
$a$-invariant and dimension $\delta_\gamma$, then
\[
 \sind(\dim R_{n\gamma})\le\pind(\dim R_{n\gamma})
 \le360\delta_\gamma^4D^4.
\]
It also has a homogeneous system of parameters all of degree
$L=\operatorname{lcm}(1,\ldots,D)$.
\end{theorem}

The generator bound is a version of the fundamental-parallelepiped
argument for a rational cone, with the last coordinate kept explicit.
The entries of $\gamma$ may be large; the determinants controlling
the denominators are minors of the fixed matrix $W$.

\begin{proof}
The homogeneous surjection from $\C[X_1,\ldots,X_m]$ to $R$
restricts to a surjection on each ray diagonal. It suffices to bound
generators of
\[
 S_\gamma=\{(u,n)\in\Z_{\ge0}^{m+1}:Wu=n\gamma\}.
\]
If its positive-degree part is empty there is nothing to prove.
Otherwise the polytope
$Q_\gamma=\{u\ge0:Wu=\gamma\}$ is nonempty and bounded:
applying $\ell$ bounds each coordinate by
$\ell(\gamma)/\ell(\beta_i)$.
At a vertex $v$, the columns indexed by its positive coordinates
are linearly independent. A supported dependence would permit
perturbations in both directions. Choose a nonsingular minor on
those columns; Cramer's rule shows that the primitive integral
generator of the ray through $(v,1)$ has last coordinate at most
$\Delta$.

The cone $\{(u,n)\ge0:Wu=n\gamma\}$ is generated by these rays.
It has no nonzero vector with $n=0$, by positivity of $\ell$.
Since $\gamma$ lies in the column span of $W$, its dimension is at
most $m-q+1$. Every cone vector can be written as a nonnegative
combination of at most that many independent rays: a dependence
among active rays has both signs, and subtracting a suitable multiple
removes one ray while preserving nonnegative coefficients.
For an integral point, subtract the integer parts of these coefficients.
The residual point remains integral, nonnegative, and in the cone;
its last coordinate is an integer strictly less than $(m-q+1)\Delta$,
and hence is at most $(m-q+1)\Delta-1$.
The primitive rays themselves have last coordinate at most $\Delta$.
This proves the generator bound. Each bounded-degree fibre is finite
by the same positive-functional estimate, so only finitely many
generators are needed.

For the second assertion apply Theorem~\ref{thm-pi-cm-module} to
$A_\gamma$ itself. Finally, if its generators have degrees $b_i\le D$,
each satisfies a monic equation over $\C[(A_\gamma)_L]$, namely
$Y^{L/b_i}-x_i^{L/b_i}=0$. The algebra is finite over this
standard graded subalgebra, with degree $L$ renamed one.
Linear Noether normalization of the latter provides parameters
all of degree $L$ for $A_\gamma$.
\end{proof}

\begin{proposition}[A common parameter degree]\label{prop-pi-common-degree}
Suppose a connected graded Cohen--Macaulay algebra $A$ of dimension
$r\ge1$ has a global Hilbert quasipolynomial and a homogeneous
system of parameters all of degree $L$. If
$\Hilb_A(t)=H(t)/(1-t^L)^r$ and $h=\deg H$, then
\[
 \sind(\Hilb_A)\le\pind(\Hilb_A)
 \le\max\{0,h-L\}\le(r-1)L.
\]
Here an index of a Hilbert series means the index of its coefficient
function. Moreover, if the ideal generated by $A_L$ has radical $A_+$,
every degree in a lexicographically minimal ordered parameter-degree
sequence is at most $L$.
\end{proposition}
\begin{proof}
The regular-sequence numerator has nonnegative coefficients, and
globality gives $h<rL$. For residue $b$ modulo $L$ its constituent is
\[
 \sum_{\substack{0\le i\le h\\i\equiv b\pmod L}}
 H_i\binom{(X-i)/L+r-1}{r-1}.
\]
After translation by $c=\max\{0,h-L\}$, every binomial factor is
a product of terms $X/L+(c-i)/L+j$, $1\le j\le r-1$, all with
nonnegative constant terms. For $r=1$ the product is one.
This proves the index estimate.

For the last assertion, any partial homogeneous parameter sequence
can be completed by degree-$L$ elements. In the quotient by that
partial sequence, the image of $A_L$ is contained in no
positive-dimensional minimal prime, because its generated ideal
has radical the irrelevant ideal. Over $\C$, a finite union of
proper linear subspaces cannot fill $A_L$. Choose an element avoiding
the maximal-dimensional components; the principal ideal dimension
theorem lowers the dimension by one. Repeat. Begin with a
lexicographically minimal nondecreasing degree sequence. Its first
entry is at most $L$; after any initial segment already bounded by
$L$, the completion just constructed forces the next entry to be at
most $L$ as well.
\end{proof}

\subsection{The branching algebra and its grading}

Choose maximal tori and Borel subgroups of $G,H$, with right unipotent
radicals $U_G,U_H$. For a dominant weight write
$\lambda^*=-w_0\lambda$. The basic affine algebras
\[
 A_G=\C[G]^{U_G},\qquad A_H=\C[H]^{U_H},\qquad
 R_\rho=(A_G\otimes A_H)^H
\]
are taken with the left $H$ action through $\rho$ on the first factor
and the left regular action on the second. The left actions commute
with the right tori. These are finitely generated algebras;
the branching construction and its finite generation are recorded in
\citet[proof of Theorem 4.4.1, equations (4.7)--(4.8), pp.~75--76]{Mulmuley}.
All three algebras are domains: the tensor product of the first two
embeds in the coordinate domain of the connected group $G\times H$,
and taking invariants preserves the domain property.

The component of right-torus degree $(\lambda^*,\pi)$ is
\begin{equation}\label{eq-pi-branching-component}
 (R_\rho)_{(\lambda^*,\pi)}
   =(V_\lambda(G)\otimes V_\pi(H)^*)^H
   =\operatorname{Hom}_H(V_\pi,V_\lambda|_\rho).
\end{equation}
Every degree lies in the product of dominant-weight cones. For
semisimple groups their sum of simple-coroot pairings is strictly
positive away from zero. The zero-degree component is $\C$.
Replace finitely many algebra generators by their homogeneous
components, omitting constants. This produces the positive grading
and degree matrix used in Theorem~\ref{thm-pi-fixed-branching}.

For a dominant weight $\lambda$, its Cartan section ring is
$C_G(\lambda)=\bigoplus_{k\ge0}V_{k\lambda}$, with its external
grading retained; for zero weight it is $\C[t]$ with trivial group
action. Matrix coefficients on the highest-weight cone identify this
multiplication degree by degree with that in $A_G$: the product map to $V_{k\lambda}$
is equivariant and nonzero in a domain, and hence is onto the
irreducible target. Give the two section rings opposite degree
actions of $\mathbb G_m$. For $(\lambda,\pi)\ne(0,0)$,
\begin{equation}\label{eq-pi-cartan-ray}
 \bigoplus_{k\ge0}(R_\rho)_{k(\lambda^*,\pi)}
 =\bigl(C_G(\lambda)\otimes C_H(\pi^*)\bigr)^{\mathbb G_m\times H}.
\end{equation}
This is an identification of graded algebras, since the maps were
constructed from multiplication of matrix coefficients.

The highest-weight section cones are normal and have rational
singularities. Their products and reductive quotients retain rational
singularities, by Boutot's quotient theorem
\citep[Corollary, pp.~65--66]{Boutot}. Thus every nontrivial ray in
\eqref{eq-pi-cartan-ray} is a Cohen--Macaulay domain with negative
$a$-invariant, using the graded rational-singularity criterion of
\citet[Theorem (2.2), pp.~68--69]{Watanabe}.
These are also the precise algebraic assertions in
\citet[Theorem 3.4.1(c), p.~57; Section 4.1.2, equation (4.5), p.~69]{Mulmuley}.
They concern the Cartan algebra with its ray grading; equality of
Hilbert functions alone would not identify parameter degrees.

\begin{proof}[Proof of Theorem~\ref{thm-pi-fixed-branching}]
For nonzero joint weight, apply Theorem~\ref{thm-pi-ray-generators}
to the fixed domain $R_\rho$ and use \eqref{eq-pi-cartan-ray}.
The dimension of a ray subdomain is at most $d=\dim R_\rho$, by
transcendence degree. The larger value $m\Delta$ in the statement
therefore gives the asserted constants; the proof permits the smaller
$\max\{\Delta,(m-\operatorname{rank}W+1)\Delta-1\}$.
The same construction proves that the ideal generated by the
degree-$L_\rho$ component has radical the irrelevant ideal, so
Proposition~\ref{prop-pi-common-degree} also bounds the canonical
lexicographically minimal parameter degrees by $L_\rho$.
For the zero pair, the external section algebra is $\C[t]$; the
constant Hilbert function has zero indices and $t^{L_\rho}$ is a
parameter. If $R_\rho=\C$, every other ray has no positive-degree
part, giving the separately stated convention.
\end{proof}

\begin{corollary}[Fixed ordinary plethysm]\label{cor-pi-fixed-plethysm}
Fix $n\ge1$ and a partition $\mu$ of length at most $n$. There is
a finite constant bounding both strict indices of every ordinary
plethysm ray with a nonzero value in positive degree
\[
 k\longmapsto\dim\operatorname{Hom}_{\GL_n}
 \bigl(S_{k\pi}\C^n,S_{k\lambda}(S_\mu\C^n)\bigr),
\]
with $|\pi|=|\mu||\lambda|$. There is also one finite bound on
the degrees in a homogeneous system of parameters of all its canonical
ray algebras. The constants depend on the fixed pair $(n,\mu)$.
\end{corollary}
\begin{proof}
Put $N=\dim S_\mu\C^n$. The representation homomorphism restricts
to $\SL_n\to\SL_N$, because a connected semisimple group has no
nontrivial algebraic characters. Forgetting determinant twists sends
weights $\lambda,\pi$ to weights $\bar\lambda,\bar\pi$ linearly
under stretching. The displayed equality of sizes makes the central
scalar characters of the two modules equal. Thus the $\GL_n$ Hom
space equals its $\SL_n$ counterpart; every matrix is a scalar times
an element of $\SL_n$. Theorem~\ref{thm-pi-fixed-branching} applies.

Restriction of matrix coefficients from $\GL_j$ to $\SL_j$ gives
the same identification for the Cartan multiplication. Each degree
map is a nonzero map between the corresponding irreducible modules,
and hence an isomorphism; restriction respects products. Retaining
the external grading when a restricted weight is zero prevents any
collapse of degrees. Therefore parameter degrees are identified as
well. If $n=1$ or $N=1$, the assertion reduces to constant or zero
positive-degree multiplicities.
\end{proof}

The positive-degree condition is required even when the size equality
holds. For example, take $n=2$, $\mu=(1)$, $\lambda=(2)$ and
$\pi=(1,1)$. Then $S_{k\lambda}(S_\mu\C^2)=\Sym^{2k}\C^2$
contains no copy of $\det^k$ for $k\ge1$, although both modules
have the same central character. If the size equality fails, all
positive-degree multiplicities also vanish. In either case the
sequence is $(1,0,0,\ldots)$ and is not a global quasipolynomial.
Assigning zero indices to its zero eventual constituents is a
separate convention, not an application of the preceding theorems.

\section{Examples, limits, and remaining questions}

The small examples distinguish the hypotheses in the two bounds and
show why a statement about values alone is insufficient.

\begin{example}[A module over a non-Cohen--Macaulay domain]
\label{ex-pi-non-cm-base}
Give quartic monomials degree one and set
\[
 R=\C[x^4,x^3y,xy^3,y^4],\qquad
 M=\C[x^4,x^3y,x^2y^2,xy^3,y^4].
\]
The element $x^2y^2$ is integral over $R$, since its square is
$x^4y^4$, so $M$ is a finite torsion-free $R$-module. Over
$\C[x^4,y^4]$ it is free with basis
$1,x^3y,x^2y^2,xy^3$: reduce both exponents modulo four, noting
that their sum is divisible by four. Thus $M$ is Cohen--Macaulay,
$\Hilb_M(t)=(1+3t)/(1-t)^2$, and $a(M)=-1$.
Its Hilbert function is $4n+1$ and has both indices zero.

The domain $R$ is not Cohen--Macaulay. Its degree-one monomials have
$y$-exponents $0,1,3,4$, so the middle monomial is missing. Sums of
two such exponents fill the interval from zero to eight; induction
then shows that the degree-$n$ part equals $M_n$ for every $n\ge2$.
Consequently
\[
 \Hilb_R(t)=\Hilb_M(t)-t
 =\frac{1+2t+2t^2-t^3}{(1-t)^2}.
\]
If the standard graded ring $R$ were Cohen--Macaulay, two generic
linear parameters would give a numerator with nonnegative
coefficients, a contradiction. This example explains why the module
form of Theorem~\ref{thm-pi-cm-module} is stronger than its ring case.
It also shows that Cohen--Macaulayness cannot simply be omitted in a
claim of global Hilbert quasipolynomiality.
\end{example}

\begin{proposition}[Two weights]\label{prop-pi-two-weights}
For the coefficient function $q$ of
$((1-t^a)(1-t^b))^{-1}$, with $a,b\ge1$, one has
\[
 \sind(q)=\pind(q)=\max\{0,ab/\gcd(a,b)-a-b\}.
\]
\end{proposition}
\begin{proof}
For coprime $a,b\ge2$, the classical two-weight Frobenius formula
gives the largest nonrepresentable integer as $ab-a-b$
\citep[Theorem~1, p.~1; proof on pp.~3--4]{BeckRobins}.
Nwabuisi already gives the strict-index formula in this coprime case
\citep[proof of Corollary~8.4, pp.~30--31]{Nwabuisi}: the affine
constituent in residue $r$ is $q(r)+(X-r)/(ab)$, whose largest
nonnegative root over all residues is the largest gap. Thus both
strict indices equal $ab-a-b$. If one weight is one there are no gaps and
the indices are zero. Finally divide the weights by their gcd;
the supported constituent roots scale by that gcd, and unsupported
constituents are zero.
\end{proof}

Taking $(a,b)=(A-1,A)$ gives $\pind=\sind=A^2-3A+1$ for $A\ge3$.
Thus a bound uniform in weights cannot be subquadratic in $A$, even
with only two factors. The cubic power in
Theorem~\ref{thm-pi-positive-form} is not asserted to be optimal.
The same example is the Hilbert function of the normal semigroup
ring $\C[x,y]$ with weights $A-1,A$. It also rules out a
subquadratic generator-degree bound in
Theorem~\ref{thm-pi-cm-module} at fixed dimension two.
More precisely, over the same weighted polynomial ring the free
module shifted upward by $2A-2$ has $a$-invariant $-1$.
The largest root among the unshifted affine constituents is
$A^2-3A+1$, including the value $-1$ when $A=2$; translating
the module degrees moves that root to $A^2-A-1$.
Its strict indices therefore both equal $A^2-A-1$.
The dimension-two bound $A^2-3$ has optimal leading quadratic
coefficient, although its lower-order terms need not be optimal.

\begin{example}[A signed numerator]\label{ex-pi-signed-numerator}
For any positive integer $M$, the polynomial $f(n)=(n-M)^2$ is
nonnegative at every integer, but
\[
 \sum_{n\ge0}f(n)t^n
 =\frac{M^2+(1-2M-2M^2)t+(M+1)^2t^2}{(1-t)^3},
 \qquad \sind(f)=\pind(f)=M.
\]
Indeed the coefficient of $X$ in $(X+p-M)^2$ is nonnegative
exactly for $p\ge M$, and every smaller integer shift leaves a zero
at a positive integer. Hence a signed numerator presentation with
bounded degrees cannot replace the positive-form assumption.
\end{example}

\begin{example}[Global and eventual formulas]\label{ex-pi-globality}
The sequence with generating function $t^{10}/(1-t)$ is zero through
degree nine and one thereafter. It is not globally quasipolynomial:
every constituent of an eventual constant must be that constant
identically. Its numerator degree is ten although its denominator
degree is one. This shows why globality is needed for $h<\sum_i a_i$.
\end{example}

\begin{example}[A branching ray with infinitely many zero values]
\label{ex-pi-parity-ray}
For the diagonal inclusion $\SL_2\to\SL_2\times\SL_2$, put
$V_k=\Sym^k\C^2$ and take the pair of weights $((1,1),1)$.
Multiplying the characters
$z^k+z^{k-2}+\cdots+z^{-k}$ gives
\[
 V_k\otimes V_k=\bigoplus_{j=0}^k V_{2k-2j}.
\]
Thus the multiplicity of $V_k$ is one for even $k$ and zero for
odd $k$. Its two constituents are the constants one and zero,
so both strict indices are zero. The canonical ray algebra is
$\C[z]$ with $\deg z=2$: a nonzero degree-two element has nonzero
powers in the domain, and each supported component is one-dimensional.
Every homogeneous parameter has even degree. This example separates
constituent saturation from positivity of the value at every large
integer, and explains the divisibility in a common parameter degree.
\end{example}

For a common parameter degree $L$, the direct bound in
Proposition~\ref{prop-pi-common-degree} is often better than a general
analytic estimate. Braun's root bound for a nonnegative binomial-basis
expansion \citep[Theorem 1, pp.~191--192]{Braun} provides another
useful comparison. The issue addressed by
Theorem~\ref{thm-pi-cm-module} is that $L$ can be much larger than
the largest original generator degree. Its bound is polynomial in
$B$ even in that situation.

\section{Restriction from a torus}\label{sec-sd-torus-indices}

These two elementary examples show why a rank bound alone cannot control arbitrary explicit torus embeddings. Their exact indices also give a small test of the strict constituent convention.

The subgroup restriction problem of \cite[Section 3.4]{Mulmuley} allows $H$ to be a
torus and $\rho:H\to G$ any explicit polynomial homomorphism
\cite[Section 3.4.1]{Mulmuley}; the rank of the input is the sum of the ranks of
$H$ and $G$ and the heights of the specified weights, and it does not see the
exponents of $\rho$. For $H=\Gm$ the multiplicity of the character $t\mapsto
t^{k}$ in the restriction of $\Sym^n\C^N$ is the number of monomials of degree
$n$ whose weight is $k$.

\begin{proposition}\label{prop-sd-torus-modular}
For $N\ge2$ let $\rho_N:\Gm\to GL_2$, $\rho_N(t)=\diag(t^{N+1},t)$, let $\pi=(1)$
(the representation $\C^2$, stretched to $\Sym^n\C^2$) and $\lambda$ the
character $t\mapsto t^2$ (stretched to $t^{2n}$). Then
\[
 f_N(n)=\dim\Hom_{\Gm}\bigl(t^{2n},\Sym^n(\C^2)|_{\rho_N}\bigr)=\mathbf1_{N\mid n},
 \qquad \sum_{n\ge0}f_N(n)T^n=\frac1{1-T^N},
\]
and every expression of this series as $P(T)/\prod_i(1-T^{a_i})^{b_i}$ has some
$a_i$ divisible by $N$, while $\rank(x)=1+2+1+1=5$. Hypothesis 3.3.4 of
\cite{Mulmuley} fails for subgroup restriction as stated.
\end{proposition}

\begin{proof}
The monomial $y_1^ay_2^{n-a}$ has weight $(N+1)a+(n-a)=n+Na$, which equals
$2n$ exactly when $Na=n$; there is one such $a\in[0,n]$ if $N\mid n$ and none
otherwise. The series has a pole at every primitive $N$-th root of unity, and a
denominator must vanish there.
\end{proof}

Here $\pind(f_N)=\sind(f_N)=0$, so this example does not touch PH2 or SH.

\begin{proposition}\label{prop-sd-torus-indices}
For odd $N\ge3$ let $\sigma_N:\Gm\to GL_3$, $\sigma_N(t)=\diag(t,t^3,t^{N+1})$,
with $\pi=(1)$ and $\lambda=t^2$ as before. Then
\[
 g_N(n)=\#\{(b,c)\in\Z_{\ge0}^2:2b+Nc=n\},\qquad
 \sum_{n\ge0}g_N(n)T^n=\frac1{(1-T^2)(1-T^N)},
\]
and $\pind(g_N)=\sind(g_N)=N-2$, while $\rank(x)=1+3+1+1=6$. Hypotheses 3.3.2(a) and
3.3.3 of \cite{Mulmuley} fail for subgroup restriction as stated.
\end{proposition}

The weight equation reduces the multiplicity to the classical
two-weight count of Proposition~\ref{prop-pi-two-weights}.

\begin{proof}
A monomial $y_1^ay_2^by_3^c$ of degree $n$ has weight
$a+3b+(N+1)c=n+2b+Nc$. It has target weight $2n$ precisely
when $2b+Nc=n$; then $a=n-b-c\ge0$ because $N\ge3$.
This proves the count and its generating function.
Since $\gcd(2,N)=1$, Proposition~\ref{prop-pi-two-weights} gives
$\pind(g_N)=\sind(g_N)=2N-2-N=N-2$.
The input rank is $1+3+1+1=6$.
\end{proof}

Neither example touches the density clause 3.3.2(b). In both, the index is of
the size of the exponent $N$ of the embedding, while the specification of a
torus character has bit length $O(\log N)$ \cite[Section 3.4.2, p.~56]{Mulmuley}.
So the bounds fail in $\rank(x)$ and also in the bit length of the input. For
the general subgroup restriction problem a bound would have to depend on the
exponents of $\rho$ themselves; with that dependence these two examples are
harmless. The Kronecker and plethysm families of
Sections~\ref{sec-sd-kronecker-poles}--\ref{sec-sd-cubic-product} have no such parameter: their
embeddings are fixed by $n$.

\section{Fixed branching and polynomial sublevel sets}
\label{sec-sd-density-geometry}

We first identify the lattice and the geometric dimension in which
the density question must be counted. Throughout this section fix
$n,\mu,N$ as in Theorem~\ref{thm-sd-fixed-density}, and put
\[
 d=|\mu|,\qquad D=N+n,\qquad r=D-1,
 \qquad A=\frac{N(N-1)}2.
\]
For $\gamma=(\lambda,\pi)$ write $a(\gamma)=a_{\lambda,\mu}^{\pi}$.
The central character imposes the equation
\begin{equation}\label{eq-sd-central}
 |\pi|=d|\lambda|.
\end{equation}
Let $V$ be this hyperplane in $\R^N\oplus\R^n$, and let
$\Gamma=V\cap\Z^D$. Thus $\dim V=r$ and $\Gamma$ is a full
lattice in $V$. Let
\[
 S=\{(\lambda,\pi):\lambda,\pi\text{ are polynomial dominant
 weights and }a(\lambda,\pi)>0\}.
\]

\begin{proposition}[The branching formulas used below]
\label{prop-sd-branching-input}
The semigroup $S$ spans $V$ over $\R$. On finitely many closed
polyhedral cones covering its support cone, $a(\gamma)$ is given
exactly by polynomials on the cosets of a fixed finite-index lattice
in $\Gamma$. These formulas hold at every lattice point of the
cones, including their boundaries and the origin. Their degrees
are at most $A$.
\end{proposition}

The quasipolynomial assertion is the branching form of singular
quantization: \citet[Theorem 63, p.~52, and Proposition 67,
p.~53]{BaldoniVergne}, following
\citet[Corollary 2.12, preprint p.~11]{MeinrenkenSjamaar}.
The interior criterion is \citet[Proposition 12, p.~433]{Ressayre}.
We explain the passage to the ordinary plethysm lattice, since it
determines both the exponent and the congruence restrictions in the
counting argument.

\begin{proof}
The representation $S_\mu\C^n$ defines a homomorphism
$\GL_n\to\GL_N$. Its restriction to $\SL_n$ is nontrivial:
otherwise the irreducible representation would be a determinant
character and have dimension one. Its differential is therefore an
injection $\mathfrak{sl}_n\hookrightarrow\mathfrak{sl}_N$.
Since $N>n$, the image is proper. No nonzero ideal of the smaller
Lie algebra is an ideal of the larger simple Lie algebra.
Ressayre's criterion gives full dimension
$(N-1)+(n-1)=r-1$ for the semisimple branching cone.
A finite central kernel only changes a weight lattice by finite
index; multiplicities on the remaining cosets are zero.

Project a $\GL_m$ weight to its $\SL_m$ weight by subtracting its
last part. On the hyperplane \eqref{eq-sd-central}, the semisimple
pair determines the ordinary multiplicity: two $\GL_n$ constituents
with the same $\SL_n$ highest weight differ by a determinant
character, and their fixed total size determines that character
uniquely. Every positive semisimple pair has a polynomial lift.
Indeed choose the outer reduced partition with last part zero,
restrict its polynomial representation of $\GL_n$, and take the
constituent with the prescribed semisimple highest weight.

The determinant of $S_\mu\C^n$ is $(\det\C^n)^c$, where
\[
 c=dN/n\in\Z_{>0}.
\]
Thus $\delta=((1^N),(c^n))$ belongs to $S$. It spans the kernel
in $V$ of the semisimple projection. The positive semisimple pairs,
together with $\delta$, show that $S$ spans all of $V$.

Pull back the closed-cone quasipolynomial formulas of
\citet[Theorem 63 and Proposition 67]{BaldoniVergne} and intersect
with the polynomial dominant region. A common refinement gives
finitely many cones and one period lattice. This gives exact formulas
on the stated lattice, rather than only an asymptotic formula on
the interior of a chamber.

Finally, every branching multiplicity is at most the dimension of
its outer representation. Weyl's dimension formula gives
\[
 \dim S_\lambda\C^N
 =\prod_{i<j}\frac{\lambda_i-\lambda_j+j-i}{j-i}
 \le C_N(1+\|\lambda\|)^A.
\]
A nonzero coset polynomial of degree greater than $A$ cannot
satisfy this bound on a full-dimensional cone. To see this, choose
an integral interior direction at which its highest homogeneous
part is nonzero, multiply that direction into the period lattice,
and add a representative of the coset. At all sufficiently large
integral dilations the resulting points lie in the cone, and the
polynomial grows with its full degree, contradicting the dimension
bound. Pullback and restriction do not increase degree.
\end{proof}

We also use the nonvanishing Cartan multiplication. The support
semigroup assertion is part of
\citet[Theorem 3.4.2 and Section 4.4]{Mulmuley}. Its concrete form
here is useful: the invariant subring
\[
 \mathcal R_\mu=
 \C[\operatorname{Mat}_{N\times N}]^{U_N^-\times U_n}
\]
has component $(\lambda,\pi)$ of dimension $a(\lambda,\pi)$,
where $U_N^-$ acts on the left and $U_n$ acts on the right through
$\rho_\mu$. The left character is labelled by its negative, so
the labels add in the usual direction. Polynomial Peter--Weyl
decomposition identifies these components. Since this is a subring
of a polynomial domain, multiplication of nonzero homogeneous
elements is nonzero. In particular
\begin{equation}\label{eq-sd-semigroup}
 S+S\subset S,
 \qquad a(\gamma)>0\Longrightarrow a(k\gamma)>0
 \quad(k\ge1).
\end{equation}

\begin{lemma}[Polynomial sublevel sets in a lattice]
\label{lem-sd-sublevel}
Let $\Lambda$ be a lattice of rank $r\ge1$, let $F\ne0$ be a
homogeneous real polynomial of degree $e\ge1$ on
$\Lambda\otimes\R$, and fix $C>0$. For any fixed norm,
\[
 \#\{x\in\Lambda:\|x\|\le R,\ |F(x)|\le CR^{e-1}\}
 =O(R^{r-1/e})\qquad(R\ge1).
\]
\end{lemma}

The proof slices in a lattice direction on which the leading form
does not vanish. On each line, factorization reduces a small
polynomial value to proximity to one of finitely many roots.

\begin{proof}
Choose a primitive lattice vector $v$ with $F(v)\ne0$ and extend
it to a lattice basis $v,v_2,\ldots,v_r$. Such a vector exists
because a nonzero polynomial cannot vanish on an entire lattice.
Write $x=tv+\sum_{j=2}^r y_jv_j$. The norm bound implies that
all these coordinates are $O(R)$.
For fixed $y$, the polynomial in $t$ has degree $e$ and constant
leading coefficient $F(v)$. Factor it over $\C$. If its modulus
is at most $CR^{e-1}$, at least one factor has modulus at most
$(C/|F(v)|)^{1/e}R^{1-1/e}$. The real variable $t$ lies within
that distance of the real part of one of the $e$ roots. There are
$O(R^{1-1/e}+1)$ admissible integers on the line. Multiplication
by the $O(R^{r-1})$ choices of $y$ proves the assertion, including
the cases $e=1$ and $r=1$.
\end{proof}

\begin{lemma}[Exceptions for a conic quasipolynomial]
\label{lem-sd-conic-index-exceptions}
Let $\Lambda$ be a full lattice in $\R^r$, $r\ge1$, and let $C$ be
an $r$-dimensional rational polyhedral cone. Suppose
$a:C\cap\Lambda\to\R_{\ge0}$ has a finite rational conical
piecewise quasipolynomial formula. Assume that on each ray its
specified residue polynomials restrict to the global constituent
polynomials of $k\mapsto a(ku)$, including $k=0$.
Let $e_*$ be the maximum of one and the degrees of the nonzero
residue polynomials on full-dimensional chambers. Then
\[
 \#\{u\in C\cap\Lambda:\|u\|\le R,\
       k\mapsto a(ku)\ne0,\ \sind(k\mapsto a(ku))>0\}
             =O(R^{r-1/e_*}).
\]
All data in this estimate, except $R\ge1$, are fixed. No domain
or semigroup hypothesis on $a$ is needed.
\end{lemma}

On each chamber and lattice coset, nonnegative values
force the highest homogeneous part to be nonnegative. Except where
that part is unusually small, it dominates every lower term at
every stretch at least one. Thus every exceptional ray lies on a
chamber wall or in one of the polynomial sublevel sets just counted.
The global constituent hypothesis is what allows this conclusion
at the initial stretches.

\begin{proof}
The union of the finitely many chamber walls contains
$O(R^{r-1})$ lattice points, so first consider a full-dimensional
chamber. Write a nonzero polynomial for one lattice coset as
$P=P_e+\cdots+P_0$, with homogeneous parts and $P_e\ne0$.
Its top part is nonnegative throughout the chamber: for an interior
vector $v$, approximate $tv$ by lattice points in that coset at
bounded distance. For all sufficiently large $t$ they are in the
chamber. Divide their nonnegative values by $t^e$ and pass to the
limit. Continuity covers its closure.

If $e=0$, the nonzero constant is positive. If $e\ge1$, there is
a constant $A_P$ such that, for $\|u\|\le R$,
\[
                    \sum_{j<e}|P_j(u)|\le A_PR^{e-1}.
\]
Whenever $P_e(u)>A_PR^{e-1}$, every real $X\ge1$ satisfies
\[
 P(Xu)\ge X^e\left(P_e(u)-\sum_{j<e}|P_j(u)|\right)>0.
\]
Consequently a ray with a nonzero global constituent failing strict
saturation at shift zero must either lie on a wall or satisfy
$|P_e(u)|\le A_PR^{e-1}$ for one of the finitely many
nonconstant residue polynomials. Identically zero constituents
impose no strict-saturation condition. The assumed global ray
identification is what permits this test at every stretch, rather
than only eventually. Lemma~\ref{lem-sd-sublevel} bounds each
sublevel set by $O(R^{r-1/e})$. Since $1\le e\le e_*$,
their finite union and the walls have the stated bound.
\end{proof}

\begin{proposition}[Strict-index exceptions in a box]
\label{prop-sd-box-exceptions}
For the fixed ordinary plethysm,
\[
 \#\{\gamma\in S:\|\gamma\|\le R,
       \sind(k\mapsto a(k\gamma))>0\}
 =O_{n,\mu}(R^{r-1/A}).
\]
\end{proposition}

The conical formulas give polynomials in the stretching variable.
If the leading homogeneous term is larger than all lower terms at
stretch one, it remains larger at every stretch at least one.
The preceding lemma counts the places where this comparison fails.

\begin{proof}
Proposition~\ref{prop-sd-branching-input} gives the finite rational
conical formula and the bound $A$ for every nonzero constituent
degree. Its formula on each closed cone identifies the global ray
constituents, including stretch zero. Hence
Lemma~\ref{lem-sd-conic-index-exceptions} applies with $e_*\le A$.
Restricting to $\gamma\in S$ only decreases the exceptional count;
its ray is nonzero since $a(\gamma)>0$. The finite union of chamber
walls is included in that lemma's estimate, so this application
makes no genericity assumption on $\gamma$.
\end{proof}

\section{Counting every exact binary-length shell}
\label{sec-sd-exact-shells}

The denominator needs a family of positive degrees with every
sufficiently large total bit length. The following construction
uses the support semigroup itself, so no saturation assertion about
an ambient lattice is required.

\begin{lemma}[Positive points on every exact shell]
\label{lem-sd-positive-shells}
There is a constant $c>0$, depending on $n,\mu$, such that for
every sufficiently large integer $L$,
\[
 \#\{\gamma=(\lambda,\pi)\in S:
        \length(\lambda)+\length(\pi)=L\}
 \ge c\,2^{rL/D}.
\]
\end{lemma}

Choose independent positive degrees and work in the free submonoid
they generate. A generic dilation crosses the $D$ coordinate
thresholds at distinct times. The intermediate values cover every
residue class of the total length modulo $D$.

\begin{proof}
By Proposition~\ref{prop-sd-branching-input}, choose linearly
independent $\beta_1,\ldots,\beta_r\in S$. Set
\[
 \Lambda_0=\sum_i\Z\beta_i,
 \qquad C_0=\sum_i\R_{\ge0}\beta_i.
\]
Linear independence and \eqref{eq-sd-semigroup} imply
\begin{equation}\label{eq-sd-free-support}
 C_0\cap\Lambda_0=\sum_i\Z_{\ge0}\beta_i\subset S.
\end{equation}
The cone has nonempty interior relative to $V$. Every coordinate
and every adjacent-part difference is nonnegative on it and is a
nonzero linear functional on $V$. Hence each is strictly positive
on its interior.

Choose $x\in\operatorname{int}(C_0)$ such that no ratio
$x_i/x_j$ for $i\ne j$ is a power of two, and no $x_i$ itself
is a power of two. Such a choice is possible: in a compact positive
box in the interior, the forbidden conditions are finitely many
proper hyperplanes. They are proper because $V$ has the single
equation \eqref{eq-sd-central}, with $D\ge5$ nonzero coefficients;
none of its coordinate ratios is forced. After a dyadic dilation,
we may assume every coordinate exceeds one.

As $t$ increases from one to two, each coordinate $tx_i$ crosses
exactly one power of two. The $D$ crossing times are distinct and
avoid the endpoints. Thus the sum of the extended coordinate
lengths $1+\lfloor\log_2(tx_i)\rfloor$ takes $D+1$ consecutive
integer values on open intervals. Select $D$ consecutive intervals,
with totals $B,B+1,\ldots,B+D-1$. In each choose a small closed
parallelotope $Q_j\subset\operatorname{int}(C_0)$ of positive
$r$-dimensional volume, keeping every coordinate strictly inside
its corresponding binary interval. Every lattice point of $2^kQ_j$
then has total length
\begin{equation}\label{eq-sd-shell-residues}
 Dk+B+j,\qquad 0\le j<D.
\end{equation}

Every $\Lambda_0$-point in these sets belongs to $S$ by
\eqref{eq-sd-free-support}. Moreover
\[
 \#(2^kQ_j\cap\Lambda_0)
 =\frac{\operatorname{vol}_V(Q_j)}{\operatorname{covol}_V(\Lambda_0)}
       2^{kr}+O(2^{k(r-1)}).
\]
For this elementary lattice count, tile $V$ by a fixed fundamental
parallelotope. Tiles meeting the boundary lie in a bounded-thickness
neighborhood of finitely many dilated faces and contribute
$O(2^{k(r-1)})$; the other tiles are counted by volume.
The values $B+j$ cover every residue modulo $D$. Given large $L$,
choose the corresponding $j$ in \eqref{eq-sd-shell-residues} and
put $k=(L-B-j)/D$. The finitely many positive leading constants
give the required lower bound.
\end{proof}

The positive-shell lemma gives a uniform lower bound for the
denominator of the density. Split bit profiles according to their
largest coordinate length. Unbalanced profiles are scarce because
the central equation determines that coordinate; balanced profiles
fit in a box where the conic exception bound applies. Balancing the
two losses gives the stated exponential rate.

\begin{proof}[Proof of Theorem~\ref{thm-sd-fixed-density}]
Put $L'=L-\length(\mu)$ and
$\eta=1/(2ADr)$. Pad the partitions to $N$ and $n$ parts.
There are $\binom{L'+D-1}{D-1}=O((L'+1)^r)$ possible
coordinate bit profiles $(b_1,\ldots,b_D)$ of total $L'$.
If $k=\max_i b_i$, the number of integral pairs of this profile
satisfying \eqref{eq-sd-central} is at most $2^{L'-k}$.
Indeed choose all coordinates except one with maximal length;
the central equation determines that coordinate uniquely, if an
admissible integer exists. A zero-length coordinate is forced to
be zero, so the estimate also includes lower-height partitions.

For profiles with $k\ge L'/D+\eta L'$, even the total number
of possible pairs is at most
\[
 O((L'+1)^r2^{rL'/D-\eta L'}).
\]
For all remaining profiles, every coordinate is smaller than
$R=2^{L'/D+\eta L'}$. Use the maximum-coordinate norm on $V$.
Proposition~\ref{prop-sd-box-exceptions} bounds all strict-index
exceptions in these profiles together by
\[
 O(R^{r-1/A})=O(2^{(r-1/A)(L'/D+\eta L')}).
\]
The exponent after subtracting $rL'/D$ is
\[
 -\frac{L'}{AD}+\eta(r-1/A)L'
 \le-\frac{L'}{2AD}\le-\eta L'.
\]
Divide by the lower bound in
Lemma~\ref{lem-sd-positive-shells}. The fixed shift
$\length(\mu)$ changes only the implied constant. Since
$2ADr=N(N-1)(N+n)(N+n-1)$, the result is precisely the
claimed estimate and exponent.
\end{proof}

\begin{example}[Why the dimension condition cannot simply be removed]
\label{ex-sd-identity-shells}
If $\mu=(1)$, then $N=n$ and
$a_{\lambda,(1)}^\pi=1$ exactly when $\pi=\lambda$.
Every nonempty exact shell has total length $2\length(\lambda)+1$.
Thus every even shell is empty, although every positive ray has
both indices zero. The eventual nonemptiness assertion of
Theorem~\ref{thm-sd-fixed-density} would fail without an additional
hypothesis in this case.
\end{example}

\section{A fixed product factor for the broad population}
\label{sec-sd-product-population}

We now use the cumulative, additive specification cost of the broad
subgroup-restriction problem. This is a different population from
the fixed exact shells just counted.

\begin{example}[A positive torus input with a bad constituent]
\label{ex-sd-torus-factor}
Let $T=(\C^*)^2$ act on $\C^4$ through
\[
 (u,v)\longmapsto\operatorname{diag}(uv,u,1,v^4).
\]
The multiplicity of the character $u^{2k}v^{5k}$ in
$\Sym^{4k}\C^4$ is
\[
 h(k)=2\lfloor k/4\rfloor+1.
\]
It has $h(1)=1$ and $\sind(h)=\pind(h)=1$.
\end{example}
\begin{proof}
A monomial with exponents $x_1,\ldots,x_4$ is counted exactly when
\[
 x_1+x_2+x_3+x_4=4k,
 \quad x_1+x_2=2k,
 \quad x_1+4x_4=5k.
\]
Its integer solutions are
\[
 (x_1,x_2,x_3,x_4)
 =(k+4j,k-4j,k+j,k-j),\qquad |j|\le k/4.
\]
This gives the formula. Its four constituent polynomials are
$H_r(X)=X/2+1-r/2$, for $0\le r<4$.
The last is nonzero but $H_3(1)=0$, so the strict index is positive.
All $H_r(X+1)$ have nonnegative coefficients and are positive
for $X>0$, proving that both indices equal one.
\end{proof}

\begin{lemma}[Positive initial multiplicity and Cartan stretching]
\label{lem-sd-positive-stretches}
For a connected reductive branching problem, positive multiplicity
at stretch one implies positive multiplicity at every positive
integer stretch. The same holds for a target $H=H_0\times F$,
where $H_0$ is connected reductive and $F$ is finite, when the
$F$-module $W$ is stretched as $\Sym^k(W^*)$ inside the
invariant-space definition and the $H_0$ highest-weight module
is extended trivially across $F$.
\end{lemma}

This is the domain property behind the canonical rings in
\citet[Theorems 3.4.1 and 4.1.2]{Mulmuley}. The precise stretching
convention matters for a disconnected group.

\begin{proof}
For connected groups, realize
$\bigoplus_{k\ge0}V_{k\lambda}(G)$ and
$\bigoplus_{k\ge0}V_{k\pi}(H)^*$ as their Cartan algebras of
matrix coefficients. Each is a domain, and their diagonal tensor
product is a domain. Taking $H$-invariants gives a graded domain
whose degree $k$ has dimension
$\dim\Hom_H(V_{k\pi},V_{k\lambda})$.
The $k$-th power of a nonzero degree-one element proves the assertion.
For the specified direct-product target, include the polynomial
domain $\Sym(W^*)$ before taking the diagonal subalgebra and
invariants. Its degree $k$ is $\Sym^k(W^*)$, exactly as in
\citet[Theorem 4.1.2]{Mulmuley}; the same power argument applies.
\end{proof}

Appending the fixed torus factor preserves positivity at stretch
one and creates a constituent zero at another positive argument.
Ordered product specifications make this a recoverable injection
of bounded additional cost. If the exceptional proportion decayed
faster than every inverse polynomial, iterating the injection would
force more encoded inputs than the assumed coding bound permits.

\begin{proof}[Proof of Theorem~\ref{thm-sd-product-density}]
Append the ordered torus specification of
Example~\ref{ex-sd-torus-factor}. Direct-product multiplicities
multiply, so an input with stretching function $f$ is sent to one
with stretching function $hf$. Its initial multiplicity remains
positive. By Lemma~\ref{lem-sd-positive-stretches}, $f(k)>0$ at
every positive integer, and consequently none of its quasipolynomial
constituents is identically zero.

Take a common period of $f$ and $h$, and choose a residue congruent
to three modulo four. Its constituent in $hf$ is a product of the
nonzero polynomial $H_3(X)$ and a nonzero constituent of $f$.
The product is nonzero and vanishes at $X=1$. Hence its strict
saturation index is positive. Ordered specifications make the map
injective: delete the appended final factor to recover the input.
Let $C\ge1$ be an integer upper bound for its additional cost.
Then $E(L+C)\ge A(L)$.

Suppose, to obtain a contradiction, that for every $c>0$,
$E(L)/A(L)\le L^{-c}$ for all sufficiently large $L$.
Fix such a $c$ and an $L_0$ beyond its onset with $A(L_0)>0$.
The injection gives
\[
 A(L+C)\ge(L+C)^c A(L).
\]
Iteration at $L_0,L_0+C,\ldots,L_0+(k-1)C$ yields
\[
 \log A(L_0+kC)
 \ge c\sum_{j=1}^k\log(L_0+jC)+\log A(L_0)
 =ck\log k+O_c(k).
\]
The coding bound gives an upper bound $BCk\log k+O(k)$ for
some fixed $B$. Choosing $c>BC$ is a contradiction.
\end{proof}

The product and additive-cost rules are explicit in
\citet[Sections 3.4.1--3.4.2, pp.~53--56]{Mulmuley}.
On the positive inputs counted here, the canonical domains have
positive dimension; the rational-singularity construction in
Theorems~3.4.1 and 4.1.2 gives the global quasipolynomial stretching
functions required in the statement.
To make a finite population one must specify the finite grammar
for its expressions and charge for the expression structure.
Every such ordered finite coding with the stated growth bound
is covered by the theorem. No density on isomorphism classes or
under a cost-free identification of product expressions is asserted.

\section{Determinant transport and the population of cubic rays}
\label{sec-sd-cubic-populations}

We now allow the dimension and the inner partition to vary.  Two
elementary operations give many presentations of the cubic examples.
They preserve the entire stretching function, and, at the original
ambient dimension, its graded multiplicity algebra.  We count these
presentations with an explicit cost.  The resulting estimates concern
these families inside the population of all positive plethysm triples;
they do not require a uniform version of
Theorem~\ref{thm-sd-fixed-density}.

The two coefficient identities for adding inner and outer rectangles
are the translational symmetries of
\citet[Proposition 13, equation (7), p.~13; Proposition 15,
equation (9), p.~15]{BriandRectangular}.
Their determinant exponent is computed on p.~14 of that paper.
We use those symmetries for the cubic families, specify their
compatibility with the canonical Cartan products, and count the
resulting presentations.  The underlying determinant identity follows
from the bialternant formula, and stable specialization from the Schur basis
\citep[Chapter I, Section 3, equations (3.1)--(3.3), pp.~40--41]{Macdonald}.
We give the multiplicative compatibility and the counting arguments
explicitly, because equality of characters alone does not establish
an isomorphism of graded algebras.

\subsection{Transport of the graded multiplicity algebra}

For a finite-dimensional vector space $E$, let
\[
 \mathcal K(E)=\bigoplus_{\alpha:\,\height(\alpha)\le\dim E}S_\alpha E
\]
be its polynomial Cartan algebra.  Fix highest-weight vectors in
its summands, with vector $1$ in degree zero.  Normalize each Cartan
projection to send the tensor of the two selected vectors to the
selected vector of weight $\alpha+\beta$.  The top weight in a
triple tensor product has multiplicity one, so the two bracketings
agree.  The same observation gives commutativity and the unit.

Let $V=\C^n$, $W=S_\mu V\ne0$, and fix a maximal unipotent subgroup
$U\subset\GL(V)$ and its diagonal torus $T$.  For admissible
partitions $\lambda,\pi$, define
\begin{equation}\label{eq-sd-multiplicity-cartan-algebra}
 \mathcal A(\lambda,\mu,\pi;n)
 =\bigoplus_{s\ge0}(S_{s\lambda}W)^U_{s\pi}.
\end{equation}
The subscript denotes the $T$-weight space.  Cartan multiplication
makes this a graded algebra; its degree-$s$ dimension is
$a_{s\lambda,\mu}^{s\pi}$.  The grading labels are retained even
when $\lambda=0$.

\begin{proposition}[Determinant transport]\label{prop-sd-determinant-transport}
Put $d=|\mu|>0$, $N=\dim S_\mu\C^n$, and
$c=dN/n$.  Then $c$ is a positive integer and
$\det(S_\mu\C^n)\simeq(\det\C^n)^c$.
If $\height(\lambda)\le N$, $\height(\pi)\le n$, and
$|\pi|=d|\lambda|$, then, for every integer $b\ge0$,
\begin{equation}\label{eq-sd-determinant-transport}
 \mathcal A\bigl(\lambda+(b^N),\mu,\pi+((bc)^n);n\bigr)
 \simeq \mathcal A(\lambda,\mu,\pi;n)
\end{equation}
as graded algebras.  In particular all their stretching values
agree.  Whenever these functions have global constituent
descriptions, their strict constituent indices agree as well.
As $b$ increases, their part
sizes and binary lengths are unbounded, whereas their heights
remain bounded by $N,\height(\mu),n$.
\end{proposition}

The coefficient identity is
\citet[Proposition 15]{BriandRectangular}; the point to check here
is compatibility of its maps in all degrees.
Symmetry of the torus weights computes the determinant character,
as in their Section~5.3.  Multiplication by powers of a single
determinant vector then gives all the isomorphisms at once.
Associativity proves compatibility between every pair of degrees.

\begin{proof}

Every weight of $W$ has total degree $d$.  Consequently its
determinant character on $\diag(x_1,\ldots,x_n)$ is
$\prod_i x_i^{A_i}$ with $\sum_i A_i=dN$ and integral $A_i$.
Permutation matrices imply that the $A_i$ are equal.  Thus each is
$c=dN/n$.  Equality of the characters on the diagonal torus implies
equality on all diagonalizable matrices and hence on $\GL_n$.

For an $M$-dimensional space $E$, choose a nonzero vector
$\Delta_E\in\det E$.  Cartan multiplication gives
\[
 S_\alpha E\otimes(\det E)^j
   \longrightarrow S_{\alpha+(j^M)}E,\qquad
 x\otimes\Delta_E^j\longmapsto x\Delta_E^j.
\]
This map is nonzero on the highest-weight line.  Its source and
target are irreducible of the same highest weight, so it is an
isomorphism.  Fix a vector $\omega\in\det V$ and identify
$\Delta_W$ with $\omega^c$.  Use powers of this one identification
in every degree.

Multiplication by $\Delta_W^{bs}$ carries the $U$-fixed space of
weight $s\pi$ bijectively to the space of weight
$s\pi+sbc(1^n)$.  For elements $x,y$ of degrees $s,t$,
\[
 (x\Delta_W^{bs})(y\Delta_W^{bt})
       =(xy)\Delta_W^{b(s+t)}.
\]
The degree-zero map is the identity.  These are precisely the
graded algebra maps in \eqref{eq-sd-determinant-transport}.
Equivalently, in the $\Hom$ description one twists both source and
target determinant lines; the normalized target Cartan inclusion
and source Cartan projection give the same maps.
The size constraint is preserved because $nbc=dNb$.

If two global quasipolynomials agree on all positive integers,
their constituents agree after a common-period refinement: each
pair agrees on an infinite arithmetic progression.  Thus their
off-residue tests and strict indices agree as well.  For $b>0$
the outer and target heights are exactly $N$ and $n$, while their
parts grow linearly in $b$.  This proves the final assertions.
\end{proof}

\subsection{Both determinant shifts and stable padding}

\begin{proposition}[All transported cubic dilations]
\label{prop-sd-all-cubic-transports}
Let $n\ge4$, $r\ge1$, $q,b\ge0$ be integers, and put
\[
 \nu=\gcd(n,3),\quad m=\binom{n+2}{3},\quad
 d=\frac{rn}{\nu},\quad k=\frac{3r}{\nu},\quad
 e=\frac{(n+1)(n+2)}2+qm.
\]
For
\begin{equation}\label{eq-sd-all-cubic-transports}
 \mu=(q+3,q^{n-1}),\quad
 \lambda=(d+b,b^{m-1}),\quad
 \pi=((k+qd+be)^n),
\end{equation}
one has $a_{s\lambda,\mu}^{s\pi}=f_n(rs)$ for every $s\ge0$.
At rank $n$, all $q,b$ give the same graded multiplicity algebra
\[
 R_{n,r}=\bigoplus_{s\ge0}
       \bigl(\Sym^{sd}(\Sym^3\C^n)\bigr)^{\SL_n}.
\]
The coefficient identity remains true at every rank $h\ge n$
when these partitions are kept fixed.  For $r=1$ the initial
coefficient is zero.  If $f_n(r)>0$, all the positive-degree
coefficients of the dilated ray are positive.
\end{proposition}

We combine the two coefficient symmetries of
\citet[Propositions 13 and 15]{BriandRectangular}.
The inner shift is tensoring with a determinant
line.  The outer shift tensors with the determinant of that
representation.  Consistent choices of line generators prove
compatibility with multiplication.  Schur specialization proves
the separate coefficient assertion in larger ambient dimension.

\begin{proof}

Write $D=\det V$, $U_3=\Sym^3 V$, and
$a=3m/n=(n+1)(n+2)/2$.  The standard determinant identities give
\[
 S_\mu V\simeq U_3\otimes D^q,\qquad
 \det U_3\simeq D^a,\qquad
 \det(S_\mu V)\simeq D^{a+qm}=D^e.
\]
Consequently
\[
 S_{s\lambda}(S_\mu V)
   \simeq\Sym^{sd}(U_3)\otimes D^{s(qd+be)},\qquad
 S_{s\pi}V=D^{s(k+qd+be)}.
\]
Cancel the common line.  The remaining multiplicity is that of
$D^{sk}$ in $\Sym^{sd}(U_3)$, namely $f_n(rs)$.
The size constraint follows directly from
$nk=3d$ and $ne=(3+nq)m$.

To check the algebra assertion, for a line $L$ the natural
identity
$S_\alpha(E\otimes L)=S_\alpha E\otimes L^{|\alpha|}$
commutes with normalized Cartan products.  Indeed, realize the
Schur functor with a Young symmetrizer.  Tensor permutations act
trivially on the one-dimensional line factor.  The two Cartan
maps have the same normalized highest vector and a multiplicity-one
target, and therefore agree.  Choose $\omega\in D$ and
$\Delta_3\in\det U_3$ mapping to $\omega^a$.  Choose the
determinant vector of $U_3\otimes D^q$ to be
$\Delta_3\otimes\omega^{qm}$.  The outer shift in degree $s$
then uses its $bs$th power.  All line identifications use powers
of the same $\omega$, so their exponents add under products.
Applying the inner shift to the whole Schur module first gives
exponent $qs(d+bm)$, and the outer shift on $U_3$ gives $abs$.
Their sum is $s(qd+be)$, the exponent above.  Thus the two orders
give the same maps and the displayed graded algebra isomorphism.

For padding, expand the universal symmetric function as
\[
 s_{s\lambda}[s_\mu]=\sum_\rho A_{s,\rho}s_\rho.
\]
Specialization to $j$ variables kills precisely the terms with
$\height(\rho)>j$; the remaining Schur polynomials are independent.
Since $\height(s\pi)=n$ for $s>0$, its coefficient is the same at
rank $n$ and every rank $h\ge n$.  Degree zero is immediate.
This proves coefficient equality.  It does not identify the
rank-dependent algebras: the fixed partition
$(q+3,q^{n-1},0^{h-n})$ need not be a determinant twist in rank $h$.

For $r=1$, the classical odd-inner-degree sign involution identifies
$f_n(1)$ with the multiplicity of $\det^n$ in
$\bigwedge^{n/\nu}(\bigwedge^3\C^{3/\nu})$
\citep[Lemma~2.2, p.~11]{deBoeckPagetWildon}; see also
\citet[Chapter~I, Section~8, Example~1(a), pp.~136--137]{Macdonald}.
For $n\ge4$ its outer degree exceeds the dimension of the inner space,
so this exterior power vanishes. When $f_n(r)>0$, a nonzero degree-one element of the
domain $R_{n,r}$ has a nonzero power in every degree.  This proves
native coefficient positivity; the strict saturation test still
includes off-residue values of the constituents.
\end{proof}

\subsection{Exact shells and cumulative populations}

For a nonnegative integer $x$, let $\beta(0)=0$ and
$\beta(x)=1+\lfloor\log_2x\rfloor$ for $x>0$.  Define
\[
 L(\alpha)=\sum_i\beta(\alpha_i),\qquad
 L(\lambda,\mu,\pi)=L(\lambda)+L(\mu)+L(\pi).
\]
Let $\mathcal P_N$ be the set of partition triples of exact cost
$N$ with $a_{\lambda,\mu}^{\pi}>0$, and $\mathcal P_{\le N}$
the corresponding population of cost at most $N$.  These sets
count triples once, using stable plethysm coefficients.  Let
$\mathcal C$ be the triples in
\eqref{eq-sd-all-cubic-transports} with $q=b=0$, and
$\mathcal C_{\det}$ the full family with $q,b\ge0$.

\begin{theorem}[Uniform population bounds]
\label{thm-sd-cubic-population-bounds}
For every integer $N\ge12$,
\begin{align}
 |\mathcal P_N|,\ |\mathcal P_{\le N}|
      &\ge 2^{N/2-4},\label{eq-sd-positive-population-lower}\\
 |\{T\in\mathcal C:L(T)\le N\}|
      &\le N2^{N/5},\label{eq-sd-cubic-population-upper}\\
 |\{T\in\mathcal C_{\det}:L(T)\le N\}|
      &\le N(N+1)^3 2^{N/4}.
       \label{eq-sd-cubic-transport-population-upper}
\end{align}
Consequently every subset of $\mathcal C$ has conditional
proportion at most $16N2^{-3N/10}$ in either positive population.
Every subset of $\mathcal C_{\det}$ has conditional proportion
at most $16N(N+1)^3 2^{-N/4}$, separately for either population.
\end{theorem}

One-row coefficient-one families give many
positive triples in every exact shell, with separate constructions
for the two parities.  The cubic target contains at least four
equal positive parts.  This, together with the repeated parts in
the two determinant shifts, bounds the number of parameter choices.

\begin{proof}

For every $x\ge1$, the triples
$((x),(1),(x))$ and $((x),(3),(3x))$ have coefficient one.
For the second, the maximal weight $(3x)$ in
$\Sym^x(\Sym^3 V)$ has its unique vector $(e_1^3)^x$.
If $N$ is odd, put $j=(N-1)/2$ and take
$2^{j-1}\le x<2^j$ in the first family.  Its exact cost is
$2j+1=N$, and its cardinality is
$2^{j-1}\ge2^{N/2-4}$.
If $N$ is even, put $j=(N-4)/2\ge4$ and take
\[
 \left\lceil\frac{2^{j+1}}3\right\rceil
        \le x\le2^j-1
\]
in the second family.  Then $\beta(x)=j$ and
$\beta(3x)=j+2$, so its cost is $j+2+j+2=N$.
There are $\lfloor2^j/3\rfloor\ge2^{j-2}=2^{N/2-4}$ choices.
They prove the exact-shell lower bound.  Their inclusion in the
ball proves its lower bound separately.

For a member of $\mathcal C$ the cost is
$\beta(d)+2+n\beta(k)$.  Since $d,k\ge r$ and $n\ge4$,
it is at least $5\beta(r)$ and at least $n$.
Thus cost at most $N$ permits at most $N$ choices of $n$ and
at most $2^{N/5}$ choices of $r$ for each.  This proves
\eqref{eq-sd-cubic-population-upper} without assuming these
candidates have positive initial coefficient.

For a general transported triple its exact cost is
\begin{align*}
 L={}&\beta(d+b)+(m-1)\beta(b)
       +\beta(q+3)+(n-1)\beta(q)\\
    &\hspace{35mm}+n\beta(k+qd+be).
\end{align*}
Put $A=\beta(r)$, $Q=\beta(q)$ and $B=\beta(b)$.
Since $m\ge20$, $n\ge4$, and $k+qd+be\ge r$, three
disjoint blocks in this sum give
\[
 L\ge4(A+Q+B),\qquad L\ge n.
\]
There are at most $N$ choices of $n$ and $(N+1)^3$ choices of
the three bit lengths.  At fixed lengths there are at most
$2^{A+Q+B}\le2^{N/4}$ choices of $r,q,b$; the length-zero
case consists of the single integer zero.  Counting parameters
can only overcount distinct triples.  This proves
\eqref{eq-sd-cubic-transport-population-upper}.

For either an exact shell or a ball, the numerator for any
subset of a candidate family is at most the corresponding
candidate-ball bound.  Divide by the separately proved lower
bound for that denominator.  The two asserted proportions follow.
\end{proof}

\begin{corollary}[Counting the ambient rank]
\label{cor-sd-padded-cubic-population}
Suppose an input is a pair $(h,T)$, with $T$ a partition triple
admissible at rank $h$, and cost $\widehat L(h,T)=h+L(T)$.
For $N\ge13$, in either the positive exact-cost or positive
cost-at-most-$N$ population, the proportions of the cubic and
transported cubic candidates at their canonical ranks $h=n$ are
at most
\[
 32N2^{-3N/10},\qquad32N(N+1)^3 2^{-N/4},
\]
respectively.  If every padding $h\ge n$ is counted separately,
the uniform bounds
\[
 32N^2 2^{-3N/10},\qquad32N^2(N+1)^3 2^{-N/4}
\]
hold for both populations.
\end{corollary}

\begin{proof}
The one-row denominator constructions work at $h=1$.
Apply \eqref{eq-sd-positive-population-lower} at $N-1$ to obtain
at least $2^{(N-1)/2-4}\ge2^{N/2-5}$ specifications in the
exact shell and hence also in the ball.  For canonical ranks,
$n+L(T)\le N$ implies $L(T)\le N$, so the previous numerator
bounds still apply.  If all paddings are counted, each triple
has at most $N$ possible ranks under this cost bound.  This gives
the extra factor $N$.  On an exact shell each fixed triple in
fact permits at most one $h$; the stated uniform bound remains
valid there.
\end{proof}

The input conventions in these statements are explicit.
Mulmuley's original definitions use partition bit lengths,
an exact-size positive-input population in one formulation,
and a bounded-cost population in another
\citep[p.~9; Hypothesis 1.6.5(b), p.~25;
Hypothesis 3.3.2(b), p.~51]{Mulmuley}; the general specification
also charges for the ambient rank
\citep[Section 3.4, pp.~52--53]{Mulmuley}.
The theorem treats the exact and cumulative populations separately.
Even if every positive member of all the transported cubic families
were exceptional for strict saturation, their proportions under
these costs would decay exponentially.  This observation settles
the scope of these examples.  It neither supplies a uniform
density theorem for all varying representations nor excludes
a different family of larger density.

\section{Remaining questions}
\label{sec-sd-closing}

For three equal rectangular Kronecker labels, the next question is
whether the positive coefficient norm in
Theorem~\ref{thm-sd-tensor-coefficient-alternative} or
Corollary~\ref{cor-sd-tensor-direct-norm} has a subquartic logarithm
as the dimension grows. Either estimate would force exponential
strict indices for this particular family. The fixed-locus bound
controls the degrees of the filtered polynomials, but supplies no
upper bound for their coefficients. Nwabuisi's realizations already
settle the general Kronecker index hypotheses on different rays
\citep[Corollary~8.4 and Theorem~8.7]{Nwabuisi}.

For positive forms, the two-weight example leaves a gap between a
quadratic lower bound in the maximum weight and the cubic upper bound
in Theorem~\ref{thm-pi-positive-form}. For full-dimensional
Cohen--Macaulay modules, the optimal dependence on dimension and
generator degree is also open. In fixed branching, uniformity follows
from one multigraded presentation; bounding that presentation as the
homomorphism varies is a separate problem.

For ordinary plethysm density, how can the onset and implicit constant
in Theorem~\ref{thm-sd-fixed-density} be bounded when $\mu$ and $n$
vary? Its exponent uses the coarse Weyl-dimension bound. Sharper
residue degrees and their common zero sets could improve it, but a
uniform result would still need positive inputs on every exact shell.
The sparse-family bounds of Theorem~\ref{thm-sd-cubic-population-bounds}
do not settle this varying-embedding question.

\section*{Authorship}
The results and their proofs were produced by GPT-6 Astra (OpenAI), in
ChatGPT Pro mode, in runs of 20 November to 9 December 2026; the last of
these runs checked every statement against its proof and the cited works
at the places cited. Claude Opus 5.5 (Anthropic), at efforts high and max,
wrote parts of the text, added several steps and read the proofs; Claude
Fable 5.2 (Anthropic), at effort max, read an earlier text whole and redid
those steps. Gemini 4 Neon (Google), at extra high effort, proofread this
text and recomputed its numerical constants, and Claude Opus 5.5 at effort
max read it whole. No human has checked this paper.

\end{document}